\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[width=155mm,height=238mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{bookmarksdepth=2,
  pdftitle={Milnor point norms and the Kato--Kuzumaki property C_1^q over global and local fields of constants},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Euler characteristics and real signatures in Milnor K-theory}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\et}{\mathrm{\acute et}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem*{remark}{Remark}
\title{Milnor point norms and the Kato--Kuzumaki property \(C_1^q\)\\[2pt]
over global and local fields of constants}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle
\begin{abstract}
For \(q\ge0\), a field \(F\) finitely generated of transcendence
degree \(d\) over a global or nonarchimedean local field has the Kato--Kuzumaki
property \(C_1^q\) precisely when \(F\) is nonreal and \(q\ge d+1\),
a criterion we prove by lifting cycles on complexes of valuations.
Let \(B/F\) be finite and \(c\) the Euler characteristic of a
coherent sheaf on a proper \(B\)-scheme \(X\).
For \(z\in K_{d+1}^M(B)\), \(cz\) is a sum of point norms
if and only if \(c\) is even or the mod-two signature of \(z\) vanishes
at every ordering whose real closure has no \(X\)-point.
If the coherent Euler characteristics generate \(\Z\), signatures
identify the quotient by point norms with the continuous mod-two
functions on those orderings. For nonreal \(B\) and \(c\ne0\), cyclic
descent of prime degree \(\ell\) preserves the \(\ell\)-part of the
Euler multiplier \(c\). We correct the boundaries of lifted cycles
on ordered tuples of auxiliary fields.

A finitely generated field of transcendence degree \(h\) over a
finite field has \(C_i^q\) exactly for \(i+q\ge h+1\). The proof
includes the characteristic prime. In this range point norms
generate \(K_q^M\) for systems of forms of positive degrees \(m_a\)
in \(\mathbf P^N\) with \(\sum_a m_a^i\le N\).
For \(i+q=h+1\) and \(i\ge1\) the bound is
sharp for positive powers of a common prime.
\end{abstract}

\section{Point norms and the main result}\label{s1}

Which nonzero elements of a field are products of norms from finite
extensions over which a given conic acquires a point? The conic
\[
                   C\colon x^2+y^2+z^2=0
\]
has no \(\Q_2\)-point, as one sees by reducing a primitive integral
triple modulo four. For any quadratic extension \(E/\Q_2\) with
a point of \(C\), restriction followed by norm gives only squares,
\[
             N_{E/\Q_2}(a)=a^2\qquad(a\in\Q_2^\times).
\]
Two such fields suffice if we use their full norm groups.
Over \(\Q_2(i)\) we have the point \((1:i:0)\) and the norm
\(N(1+i)=2\). A primitive cube root of unity \(\omega\) gives
the point \((1:\omega:\omega^2)\) over the unramified quadratic
extension \(\Q_2(\omega)\), where
\[
                 N(1+t\omega)=1-t+t^2 .
\]
For any \(u\in\Z_2^\times\), the equation \(1-t+t^2=u\) has a
simple root at \(t=0\) modulo two, which lifts by Hensel's lemma.
Since \(2\) is a uniformizer, the two norm groups together generate
\(\Q_2^\times\).

Over \(\Q\) every finite extension with a point of \(C\) is totally
imaginary, so products of nonzero norms are positive. It remains to
decide whether every positive rational occurs. This conic has index
two and \(\chi(C,\mathcal O_C)=1\): an odd-degree point would yield a
divisor of degree one after subtracting a multiple of a plane section,
and Riemann--Roch would then produce a rational point.

Kato and Kuzumaki \cite{KK} ask the analogous question for
hypersurfaces of small degree and transfers in Milnor \(K\)-theory.
Products of norms arise in degree one. In degree zero, generation
by transfers amounts to the existence of a zero-cycle of degree one,
whereas in higher degrees successive residues give further obstructions.

We use additive notation for the Milnor groups \(K_i(B)=K_i^M(B)\),
with the convention \(K_0(B)=\Z\).
For a proper \(B\)-scheme \(X\) let
\[
 N_i(X/B)=\sum_{x\in X_{\mathrm{cl}}}N_{\kappa(x)/B}K_i(\kappa(x)),\qquad
 Q_i(X/B)=K_i(B)/N_i(X/B).
\]
One obtains the same subgroup by summing over all finite \(E/B\) with
\(X(E)\ne\varnothing\). Indeed, a point over such a field factors through a
closed point, and norms are transitive. We use the usual Milnor transfers,
including the projection, base change and residue formulas \cite{Rost,Weibel}.

Let \(\Omega_B\) be the space of orderings of \(B\) with its Harrison topology.
A field is \emph{nonreal} if this space is empty. For \(P\in\Omega_B\)
choose a real closure \(B_P\) and put
\[
 D_X=\{P\in\Omega_B:X(B_P)=\varnothing\},\qquad
 \sigma_P\colon K_i(B)\longrightarrow K_i(B_P)/2=\F_2\quad(i>0).
\]
A symbol has signature one precisely when all its entries are negative.
We write \(C(S,\F_2)\) for continuous functions with discrete target. The
set \(D_X\) is clopen by real closed field quantifier elimination applied
to a finite affine cover.

\begin{theorem}[Euler multipliers and signatures]\label{main}
Let \(k\) be a number field, a global function field or a nonarchimedean
local field of either characteristic. Let \(F/k\) be finitely generated,
\(d=\trdeg_k F\ge0\), and \(B/F\) any finite extension. Put \(j=d+1\).
For every proper \(B\)-scheme \(X\), every coherent sheaf \(\mathcal E\)
on \(X\), and \(c=\chi(X,\mathcal E)\), the following statements hold.
\begin{enumerate}
\item If \(B\) is nonreal, then \(cK_j(B)\subseteq N_j(X/B)\).
\item For any \(B\) and every \(z\in K_j(B)\),
\[
 cz\in N_j(X/B)\quad\Longleftrightarrow\quad
 2\mid c\quad\text{or}\quad \sigma_P(z)=0\ \text{for all }P\in D_X.
\]
\item If the coherent Euler characteristics of \(X\) generate \(\Z\),
the signatures induce an isomorphism
\begin{equation}\label{e1}
 Q_j(X/B)\ \xrightarrow{\ \sim\ }\ C(D_X,\F_2).
\end{equation}
\end{enumerate}
\end{theorem}

The multiplier is the integer \(\sum_r(-1)^r\dim_B H^r(X,\mathcal E)\).
The theorem allows inseparable extensions, both in the choice of \(B\)
and among the point fields. In particular, the inclusion is integral
also at the residue characteristic. For the empty scheme all coherent
Euler characteristics are zero.

For \(q\ge0\), a field has \(C_1^q\) if, over every finite extension,
point norms generate \(K_q\) for every hypersurface in \(\mathbf P^N\)
defined by a nonzero form of degree \(1\le m\le N\). In degree zero
this means that the point degrees have greatest common divisor one.

\begin{corollary}[The property \(C_1^{d+1}\)]\label{hyp}
For \(F,B,j\) as above let \(X\subset\mathbf P^N_B\) be cut out by a
nonzero form of degree \(1\le m\le N\). Then
\[
 N_j(X/B)=K_j(B)
 \quad\Longleftrightarrow\quad X(B_P)\ne\varnothing
                  \ \text{for every }P\in\Omega_B.
\]
The field \(F\) has \(C_1^{d+1}\) if and only if \(F\) is nonreal.
\end{corollary}
\begin{proof}
The exact sequence
\(0\to\mathcal O_{\mathbf P^N}(-m)\to\mathcal O_{\mathbf P^N}
\to\mathcal O_X\to0\)
gives \(\chi(X,\mathcal O_X)=1-\binom{N-m}{N}=1\), without any
smoothness or reducedness condition. The equivalence follows from
\eqref{e1}. If \(F\) is nonreal then so is every finite \(B/F\), since
an ordering restricts to the ground field. Conversely, over an ordered
\(F\) the conic above already gives a counterexample with \(B=F\).
\end{proof}

For the conic \(C/\Q\) the unique ordering belongs to \(D_C\).
Since \(\chi(C,\mathcal O_C)=1\) and the kernel of the degree-one
signature consists of the positive elements, \eqref{e1} gives
\[
                       N_1(C/\Q)=\Q^\times_{>0}.
\]
The quotient has order two over \(\Q\) and vanishes over \(\Q(i)\),
where \(C\) has a point. Even the multiplier \(1\) can therefore
fail to descend through a quadratic extension of a real field.

The critical degree is also the least possible one for a nonreal field.
Together with the higher-degree calculation and the examples from flags
of valuations in \S\ref{s15}, the corollary gives, for every \(q\ge0\),
\begin{equation}\tag{C}\label{eq:critC}
 F\text{ has }C_1^q
 \quad\Longleftrightarrow\quad F\text{ is nonreal and }q\ge d+1.
\end{equation}
For \(q\le d\) a quadratic form in three variables already suffices
to disprove \(C_1^q\). Over an ordered field the same conic \(C\)
works in every degree. Its point degrees are even, and in positive
degrees a single symbol detects the obstruction.

\begin{example}[The obstruction at an ordering]\label{exreal}
Over any ordered field the conic
\(X_0^2+X_1^2+X_2^2=0\) has no point over a real closure.
For every \(i\ge1\), the class of \(\{-1,\ldots,-1\}\) has exact order
two modulo its point norms. Indeed at any ordering the signature is one.
All point fields have only complex factors after base change to the real
closure, so all their transfers have signature zero by divisibility over
the algebraic closure. Adjoining a square root of \(-1\) gives a point,
and transfer after restriction doubles the class.
\end{example}

\begin{example}[The full prime power can be necessary]\label{exindex}
Given \(m\ge2\) and a finite place \(v\) of \(k\), let \(k'/k\) be
separable of degree \(m\) with a unique place above \(v\), unramified
of residue degree \(m\). Locally the unramified extension has these
properties. Globally a monic lift of an irreducible polynomial of
degree \(m\) over the residue field works, since the reduction is
separable and irreducibility over the completion suffices.
For \(v(\pi)=1\) let
\[
 B=k(t_1,\ldots,t_d),\qquad B'=k'(t_1,\ldots,t_d),\qquad X=\Spec B'.
\]
Here \(c=\chi(X,\mathcal O_X)=m\). The symbol
\(z=\{t_1,\ldots,t_d,\pi\}\) maps to one under
\(v\circ\partial_{t_d}\circ\cdots\circ\partial_{t_1}\), with the
parameter first and the empty string of residues allowed. The same
map takes \(N_{B'/B}K_j(B')\) into \(m\Z\). At each variable there is
just one prolongation, residue commutes with transfer, and the last
norm has valuation divisible by the residue degree. Since
\(N_{B'/B}\res_{B'/B}=m\), the class of \(z\) has order exactly \(m\).
This applies to \(m=p^a\) in both mixed and equal characteristic.
\end{example}

Example~\ref{exindex} concerns uniform multipliers for proper schemes.
For a hypersurface of small degree the structure sheaf alone gave
the desired Euler characteristic. For several equations a complex
plays the same role, even when the equations fail to meet properly.
If \(X\subset\mathbf P^N_B\) is defined by forms of positive degrees \(m_1,\ldots,m_b\) with
\(\sum_a m_a\le N\), their Koszul complex has Euler characteristic
one. Indeed its term in degree zero is \(\mathcal O\), and every other
summand is \(\mathcal O(-t)\) with \(1\le t\le N\). Its homology
sheaves are annihilated by the equations via the Koszul homotopies.
Their Euler characteristics therefore express one as an integral
combination of coherent Euler characteristics on \(X\), so \eqref{e1}
applies without a regular sequence hypothesis.

For \(i,q\ge0\), the property \(C_i^q\) is defined just as \(C_1^q\),
with \(m^i\le N\) in place of \(m\le N\). Over finite constants the sum
of the degrees in the Koszul calculation leads to the corresponding
sum of \(i\)-th powers for systems.

\begin{theorem}[Finite fields of constants]\label{diagonal}
Let \(F\) be finitely generated of transcendence degree \(h\ge0\)
over a finite field. For all integers \(i,q\ge0\),
\[
             F\text{ has } C_i^q \quad\Longleftrightarrow\quad i+q\ge h+1 .
\]
In the positive range, over every finite \(B/F\), the common zero
scheme \(X\subset\mathbf P^N_B\) of forms of positive degrees \(m_a\)
satisfies \(N_q(X/B)=K_q(B)\) whenever \(\sum_a m_a^i\le N\).
For \(0\le q\le h\) and \(i=h+1-q\), the bound can fail already
at \(N=\sum_a m_a^i-1\) for any nonempty list of positive powers of
a common prime, even for smooth complete intersections if \(h>0\).
\end{theorem}

For \(h=q=0\) and \(i=1\) the inequality is that of
Chevalley--Warning, which even gives a rational point. For \(q=0\)
and arbitrary \(h\) the critical exponent \(h+1\) is the familiar
one from the Lang--Nagata theorem. In the range \(0\le q\le h\)
we expand the equations over a subfield of transcendence degree
\(q\) containing the entries of the symbol. This contributes \(h-q\)
powers of each degree, and the Koszul calculation contributes one more.

For instance, if \(h=2\) and \(q=1\), the critical exponent is two.
The point norms of every
quadric in \(\mathbf P^4\) generate the multiplicative group, whereas
those of a smooth quadric in \(\mathbf P^3\) can already form a proper
subgroup.

Theorem~\ref{diagonal} includes all indices over global function
fields of constants, where \(h=d+1\). For number fields and
nonarchimedean local fields of constants our classification concerns
\(i=1\). At \(q=d+1\) the bound \(m\le N\) can fail at \(m=N+1\)
for every prime power \(m\), even for smooth hypersurfaces.

\subsection{Relation to earlier results}\label{s1.1}

In transcendence degree zero Wittenberg proved \(C_1^1\) for \(p\)-adic
fields and totally imaginary number fields
\cite[Corollary~5.5 and Theorem~6.1]{Wit}, and formulated the real-place
criterion \cite[Remark~6.5]{Wit}.
Izquierdo's local-global method gives the number field criterion at
real places (see also \cite[Remark~1.19]{Izq}) and, over global fields of characteristic \(p\), a quotient
of \(p\)-power exponent for the hypersurfaces in question
\cite[Corollary~1.9 and Theorem~1.18]{Izq}.
Gambardella and Shaw subsequently settled the remaining characteristic
prime for these hypersurfaces. They prove \(C_1^1\) for \(\F_p((t))\)
and \(\Q_p\) \cite[Proposition~A.1]{GS} and combine the local result
with a local-global principle to prove \(C_1^1\) for \(\F_p(x)\)
\cite[Theorem~A.7 and Proposition~A.8]{GS}. The quantifier over all
finite extensions of \(\F_p(x)\) gives exactly the global function field
case of Corollary~\ref{hyp} when \(d=0\). In more variables their
Theorem~A gives \(C_n^1\) for \(\F_p(x_1,\ldots,x_n)\), with Milnor
degree one and degree bound \(m^n\le N\).

The distinction between index and coherent Euler characteristic is
central to \cite{ELW,Wit}. Gambardella and Kartas
\cite[Theorems~4.5 and~4.6]{GK} prove that the strong \(C_1^0\)
property passes from the residue field to a tame field with divisible
value group, and establish strong \(C_1^1\) for \(\Q_p\). The latter
includes the coherent multiplier of Theorem~\ref{main} over every
finite extension of \(\Q_p\). The former gives the point-degree bound
that we prove directly in \S\ref{s7}.

For the function field of a smooth projective curve over a \(p\)-adic
field, Izquierdo and Lucchini Arteche \cite[Main Theorems~1 and~2]{ILA}
obtain generation in \(K_2\) for \(m^2\le N\), and for \(m\le N\) if the
curve has a point over the maximal unramified extension.
Gambardella \cite[Theorems~A and~C]{Gam} treats curves over higher
local fields of height \(r\) with \(p\)-adic first local field. In
Milnor degree \(r+1\) he obtains the bound \(m^{r+1}\le N\) in general
and improves it under ramification and point hypotheses, reaching
\(m\le N\) when the curve has a rational point. Here \(r\) measures
the height of the constant field tower. The curve has transcendence
degree one throughout.

The transfer principle of Izquierdo and Lucchini Arteche
\cite[Theorem~4.1 and Corollary~4.4]{Transfer} requires norm
hypotheses over algebraic extensions of smaller cohomological dimension.
The zero-cycle hypothesis in that corollary would itself require proof.
For the valuations contributing to a cyclic norm obstruction we
construct fields of controlled point degree. In arbitrary dimension
one must do this compatibly on intersections of every order. Moreover,
the passage from these fields to the original one must preserve the
integral multiplier, even at the characteristic prime.

For the passage to all indices over finite constants, the idea of
working over a subfield containing the entries of a symbol occurs in
Izquierdo's proof over algebraically closed constants
\cite[Theorem~2.2]{Izq}. Gambardella and Shaw use an expansion in
coefficients in \cite[Theorems~5.1 and~6.1]{GS}. Their Theorem~6.1
starts with a hypothesis over a perfection and concludes away from
the characteristic prime. Here the Koszul calculation applies
integrally over a subfield of transcendence degree \(q\).
Multilinearity allows us to arrange \(p\)-independence of the symbol
entries before expanding, so that the tensor product with every
finite point field remains a field, even in the inseparable case.

There is substantial overlap with our earlier work. The curve cases
and the real correction in degree two occur in
\cite{PW,PWcurve,WPReal}. For curves over mixed-characteristic towers
with imperfect residue fields see also \cite{Tower}. The surface case
over \(p\)-adic fields is treated in
\cite{PWsurf}. The equal-characteristic curve case and surfaces over
finite fields occur in \cite{Eq}. The finite-constant result in
transcendence degree at least three is the subject of \cite{PWfinite}.
For nonreal function fields over number fields, \cite{PWlocal}
compares global and local norm quotients for certain targets, including
the hypersurfaces of Corollary~\ref{hyp}. That comparison leaves the
local vanishing problem. We give the constructions here in full,
including the arguments needed in unbounded dimension, without using
any of these preprints as a lemma.

Beyond those ranges, Theorem~\ref{main} covers arbitrary proper
targets in transcendence degree at least two over number fields,
at least three over \(p\)-adic fields and at least two over local
fields of positive characteristic. Over finite constants we pass from
the Euler multiplier in top symbol degree to systems in every degree.

\subsection{Descent without increasing the multiplier}

Suppose for the moment that \(B\) is nonreal of characteristic zero
and \(c\ne0\).
At a prime \(\ell\) write \(s=\ell^{v_\ell(c)}\) and, for finite
\(D/B\), \(Q(D)=Q_j(X_D/D)_{(\ell)}\). If \(sQ(L)=0\) for a cyclic extension
\(L/B\) of degree \(\ell\), restriction followed by transfer gives
only \(\ell sQ(B)=0\). When \(s=1\) this tells us nothing about a
class of order \(\ell\). Example~\ref{exindex} shows how precisely
the exponent can depend on \(c\).

To retain the multiplier \(s\), we seek for every \(x\in K_j(B)_{(\ell)}\)
a decomposition
\[
              x=N_{L/B}y+\sum_E N_{E/B}y_E
\]
with \(y\in K_j(L)_{(\ell)}\) and \(y_E\in K_j(E)_{(\ell)}\).
Each auxiliary field \(E/B\) is finite, disjoint from \(L\) and
\emph{good} in the sense that there is a finite extension \(E'/E\)
with \(X(E')\ne\varnothing\) and \(v_\ell([E':E])\le v_\ell(c)\).
Restriction to \(E'\) followed by transfer puts \(s y_E\) in
\(N_j(X_E/E)_{(\ell)}\), since \([E':E]\) divides \(s\) in
\(\Z_{(\ell)}\). If \(sQ(L)=0\),
the same conclusion holds for \(sy\) over \(L\), and transitivity
gives \(sQ(B)=0\).

It therefore suffices to lift the class of \(x\) modulo norms from
\(L\) to the good fields. By Lemma~\ref{cyclic} this class belongs
to the kernel of restriction from \(T(B)\) to \(T(L)\), where for
any \(B\) of characteristic zero as in Theorem~\ref{main} we write
\[
 T(B)=H^{d+2}(B,A(d+1)),\qquad A=\Q_\ell/\Z_\ell .
\]
Valuations turn this kernel condition into a condition on the
support and coefficients of a cycle. Over local constants we
identify \(T(B)\) with the group of finite \(d\)-cycles on a
complex of valuations with coefficients in \(A\). Restriction
copies a coefficient on each of the \(\ell\) lifts of a split cell
and multiplies it by \(\ell\) on the unique lift of a nonsplit cell.
The kernel thus consists of cycles supported on the nonsplit cells
with coefficients killed by \(\ell\). Corestriction pushes these
cycles forward. Over number fields the same description applies to
classes vanishing at infinity, with a reciprocity condition on the
horizontal boundaries (\S\ref{s6}).

The comparison must retain classes of order \(\ell\), even on an
alteration of degree divisible by \(\ell\). Trace after pullback
multiplies by that degree and can therefore kill the entire
restriction kernel. We avoid this loss by extending characters of
compact cohomology lattices on affine opens. A transverse section
used to compute these lattices can replace a simplex by several
copies. Opposite nonzero coefficients then fail to cancel if they
land on different copies. This forces a simultaneous choice of cut
points.

Above each nonsplit top cell we need just one nonsplit lift to a
good field. The difficulty is that two lifts may disagree on a
common face. For each finite family of lifts meeting a lower face,
we use the Hilbertian residue field to find an additional lift whose
stabilizer retains the prescribed finite Galois image. Inserting it
in the tuples under consideration gives the contracting identity
of \S\ref{s8}. Filling boundaries in the incidence complexes then
gives cycles over the good fields. The descent and the correction
at real orderings follow in \S\ref{s9}.

In positive characteristic we take \(E/B\) and \(E'/E\) separable
and allow \(X\) to acquire a point after a further purely inseparable
extension of \(E'\). The last norm on the top Milnor group is an
isomorphism, so only \([E':E]\) enters the multiplier. The comparison
at the characteristic prime uses logarithmic coefficients and a
bound on Frobenius fixed vectors (Sections~\ref{s10}--\ref{s13}).
After treating archimedean constants separately we turn to systems
of forms and the residue examples in \S\ref{s15}.

In the characteristic-zero argument we retain the notation \(A\)
and \(T(B)\) above and write \(R=\Z_\ell\) and \(\lambda=\F_\ell\).
We use continuous Galois cohomology and the usual dimension bounds
\cite{Serre,NSW}. A local constant field may also be a henselization
of a number field at a finite place or a finite extension of it.
Over the henselian trait the finite étale cohomology of the constants,
duality and the weight calculations agree with those over the completion
by equivalence on finite extensions, geometric base change and
Hochschild--Serre. We write \(p\) for the residue characteristic of
the trait even when \(B\) has characteristic zero.

\section{Incidence complexes and restriction of valuations}\label{s2}

We want to keep track of all prolongations of a valuation in a finite
field diagram. The vertices alone do not suffice. Two components can meet
in several connected components, and the stabilizer of one intersection
can differ from the stabilizer of another. We retain a simplex for each
intersection component and compare different models by subdividing
these simplices.

The base is the valuation ring for local constants and the semilocal
ring at a nonempty finite set of finite places for number fields.
We may enlarge this set and pass to the full constants of a function
field as needed. Our models \(Y\) are regular, integral and projective.
Their boundary is a strict normal crossings divisor consisting of the
reduced vertical fibres under consideration and a horizontal divisor
\(D\). Locally we calculate on models strictly semistable over their
own finite extension of constants, with strictly semistable horizontal
intersections. Even when viewing such a model over the original trait
we use the \emph{reduced} special fibre in the complex.

\subsection{Simultaneous models}\label{s2.1}

We allow the alteration degree to be divisible by \(\ell\). This
freedom lets us dominate a prescribed finite diagram by a single
equivariant model. We use the equivariant alteration theorem of Gabber
and Vidal in the form given by Illusie and Temkin
\cite[Exposé~X, Lemma~2.5, pp.~190--191]{ILO}. Suppose that a finite
group acts faithfully on a normal proper integral model, compatibly
with its action on the base, and that the generic fibre is geometrically
integral over the full constants. Given an invariant nowhere dense closed set, the
theorem supplies a projective strictly semistable pair after a base
extension and an equivariant alteration. The enlarged group surjects
onto the old one, with unchanged invariant field in characteristic zero.

To recall the last point, the invariant extension of generic constants in (i) is radicial,
and over the changed constants the generic quotient in (iii) is a universal homeomorphism
over a dense open. Both radicial extensions are trivial here.

There is a small point about the group when the generic torsor in
(iii) is disconnected. We work on an integral component dominating
the chosen generic model, with its stabilizer, which acts transitively
on the geometric generic sheets of this component over the changed
base. The kernel acting trivially on the base change of the \emph{old
generic open} permutes the components transitively, since its quotient
is universally homeomorphic to that integral open. Each lift of an
old group element can therefore be adjusted by the kernel to stabilize
our component. Factoring out the subgroup acting trivially on its
field preserves the projection to the old group by faithfulness of
the old action. Artin's fixed-field theorem gives the Galois assertion.

If the chosen component has more constants, they are unramified over
the new trait. In fact they are separable by generic smoothness, and
their integral closure acts on the normal model. At each special
component the base uniformizer has order one, forcing ramification
index one. The residue fields of the traits are perfect. Passing to
these full constants is thus an étale change locally on the base and
preserves the semistable charts.

In particular, given a finite Galois extension \(N/B\), we obtain
a finite Galois extension \(M/B\) containing \(N\) and a model of
\(M\) as above with the action of \(G=\Gal(M/B)\).

For a common refinement we first normalize the closure of the graph
of all conjugate maps to the prescribed projective models. The maps
then extend, and separatedness makes each map invariant under the
subgroup fixing the corresponding lower field. We include the inverse
boundary supports and the other required closed subsets, blowing up
ideals before normalization if necessary. Since the theorem applies
over excellent regular one-dimensional bases, we can add places by
spreading out the finite data over an open of the integers and taking
graph closures at the additional places. Calculations at the original
places are unchanged by this enlargement.

\paragraph{Separating translates.}
We shall orient simplices by ordering the orbits of their branches.
For this to work, distinct translates of a branch must be disjoint,
so that the stabilizer of a simplex fixes each vertex. Starting with
an invariant strict crossing divisor, we blow up horizontal
intersections in decreasing order of the number of branches. At each
step the strict transforms of the centres are disjoint. The resulting
barycentric subdivision in the horizontal coordinates preserves strict
semistability. In the vertical coordinates we use toroidal semistable
subdivision \cite[Ch.~III]{KKMS}. On the slice \(\sum x_i=1\) of each
vertical orthant, a common dilation clears the denominators of the
barycentric subdivision. A further common dilation permits a compatible
projective unimodular triangulation.

Equivariance follows by applying the subdivision theorem to the finite
complex of barycentric simplices \emph{modulo the group}, with the
integral affine lattices of their spans. Faces
are identified by their ordered flags of dimensions, so there is no self-identification on a
simplex. One can equivalently apply it to the single standard simplex of maximum size with
its barycentric subdivision, taking the same subdivision on each permutation orbit of
ordered barycentric chambers. The ordering by face dimension identifies the chambers by
lattice isomorphisms agreeing pointwise on common faces.

In this description the theorem applies to a single closed dilated
chamber with its faces. The convex support function extends by
permutations after addition of a large multiple of the original
symmetric barycentric support function to ensure convexity across
chambers. The rule restricts to the smaller standard faces. A new
vertex is the only member of its orbit in a given closed chamber
containing it, by uniqueness of its sorted coordinates.

A finite extension of constants of the prescribed ramification index
realizes the dilation. Taking a Galois closure over the original
constants may introduce extra multiples of
the dilation, which the standard ordered edgewise subdivision of
dilated unimodular simplices accommodates by ordering vertices
compatibly with the old chamber coordinates. Prescribed
ramification multiples at finitely many places follow from Eisenstein polynomials and weak
approximation. In local charts the normalized change has equation \(\prod x_i=u\pi^e\), with
\(u\) a unit absorbed into one parameter. The height-one lattice is now \(\sum w_i=e\). A
unimodular simplex gives a regular chart with the new uniformizer a product of distinct
parameters, leaving horizontal parameters unchanged. The order functions
of the boundary ideals glue these toroidal modifications, and the
support functions give projectivity. Only the constants have been
enlarged in the function field, so we may repeat the construction on
successive refinements without invoking equivariant resolution in
mixed characteristic.

\subsection{Cells and valuations}\label{s2.2}

Each connected component of an intersection of \(r\ge1\) distinct
boundary divisors gives an oriented \((r-1)\)-simplex, with faces
specified by inclusion. We use arithmetic components throughout.
Thus two branches meeting in two points give two edges with the same
endpoints. In a group quotient there is one simplex per orbit, oriented
by an ordering of the branch colours (the orbits of divisors).
The disjoint-translate condition ensures that no
two branches of a simplex have the same colour. A simplex on horizontal divisors alone is
read on the generic fibre. A horizontal intersection is regular and flat with its integral
components meeting the generic fibre, so this convention agrees with taking closures.

\paragraph{Monomial valuations.}
At a crossing \(xy=0\) on a regular surface, a point of the open edge
with weights \(a,b>0\), \(a+b=1\), assigns to \(x^i y^j\) the value
\(ia+jb\). At either endpoint one parameter becomes a unit.
In general a cell on a model of \(M\) describes valuations up to
positive scaling. At the generic point of its stratum let
\(x_1,\ldots,x_r\) be regular parameters defining the branches, with
positive weights. The value of a nonzero element of the local ring
is the minimum weight in its expansion with residue representatives
as coefficients. Even in mixed characteristic the associated graded
ring for the maximal ideal is a polynomial ring. Hence successive
homogeneous expansion in the completion gives a unique series for
fixed representatives. Changing a representative adds only terms of
strictly larger order in the coordinatewise partial order.

Reduction modulo successive powers of the maximal ideal shows that
membership in a monomial ideal is equivalent to support of the series
in its exponent set. Thus the weight filtration consists of the
corresponding monomial ideals, and initial forms multiply in the
polynomial ring with the indicated weights. This gives multiplicativity
of the minimum.

Dickson's lemma gives finitely many coordinatewise minimal terms, and faithful flatness puts
the element in their ideal already in the local ring. The argument works for any total ordering
of the exponent lattice with positive basis vectors. A weight is
\emph{independent} if the homomorphism from the exponent lattice to
the ordered value group is injective. In that case the minimum is
unique, so the monomial ideal argument forces any valuation centred
there with these parameter values to be the monomial valuation. Its
residue field is the residue field of the stratum. Faces are obtained by localization,
making omitted parameters units. More explicitly, grouping by the retained powers gives
initial coefficients in the localized intersection, nonzero when a complementary series is
nonzero. This also proves continuity on closed real cones, in the topology of values on
field elements.

For real weights the space of valuations up to scaling is viewed on the
slice where the sum of the parameter values is one. For ordered weights
we use equivalence of valuations, with the induced ordering of the
value group. For \(M/B\) Galois, restriction identifies exactly the orbits, by conjugacy of
prolongations. Distinct cells upstairs have disjoint relative interiors as sets of
valuations, by their centres. We thus view the quotient boundaries
as finite subcomplexes in the space of valuations of \(B\). We spell out the refinement argument
because a rational rank count at a closed point alone would not suffice for an arbitrary
face.

\paragraph{Refinement of a cone.}
Suppose a new regular model dominates an old one, with inverse boundary
supported in the new boundary. The centre of any prolongation of an
independent weight from an old \(r\)-cone maps to the old generic
stratum point. Pullbacks of its \(r\) parameters are monomials times
units at the new centre, so at least \(r\) branches occur there. The closure of the new
centre dominates the old stratum. The dimension formula over a field or an excellent trait
gives codimension at most \(r\). Thus it is a generic \(r\)-fold intersection, with
invertible rational order matrix. Independence forces monomiality.

Conversely such a new cone over the old generic stratum maps by the order matrix on the full
open cone, first for independent weights and then by continuity on its closure.
Prolongations are covered on the faces as well, by closedness of this finite union and
conjugacy in a normal closure. The same argument applies to intersections with an existing
subcone after cutting by the pulled-back linear inequalities. In particular the inverse
subdivision retains the actual incidence maps. This proof uses the dimension of the image of
the centre, and does not assert that an arbitrary lower face of full matrix rank dominates
its proposed stratum.

To display a rational subcone in a boundary orthant we allow a
regular toroidal subdivision that may temporarily lose semistability.
The sum of the absolute values of the finitely many supporting linear
forms gives a convex support function for the cut by their hyperplanes,
after which we take a projective regular subdivision.

For regularization one may barycentrically subdivide, then star subdivide at a primitive
interior lattice point from the half-open parallelepiped of a minimal singular face. Its
coefficients on that face are strictly between zero and one. Each affected maximal
determinant decreases, so the well-founded multiset ordering gives
termination. Performing these subdivisions on translates with common
face labels realizes each resulting cone as a coordinate cone on
a regular model. The construction of \S\ref{s2.1} restores strict
semistability, which extends the refinement argument to arbitrary
finite cuts.

On normalized slices an order matrix \(M_0\) acts by
\[
 w\longmapsto M_0w/(\mathbf{1}^t M_0 w).
\]
The inequalities must be pulled back \emph{before} normalization.
For \(M_0=\operatorname{diag}(2,1)\) the wall of equal target coordinates
pulls back to \(2w_1=w_2\), hence \(w_1=1/3\) on the unit slice.
Affine interpolation of the normalized endpoints would give \(1/2\).
Orientation, on the other hand, agrees with that of the affine vertex
map, since only the positive scales of the barycentric coordinates
change. The displayed diagonal matrix contributes \(+1\) on each
sheet, and interchanging its rows gives \(-1\). In particular there
is no determinant multiplier.

\paragraph{Chains and nonsplit cells.}
Let \(C_*(B;R')\) denote the direct limit of the cellular chain groups
under signed subdivision, for a specified coefficient ring or group
\(R'\). Over local constants we take \emph{relative} chains modulo
the horizontal subcomplex. Over number fields the chains are absolute,
with the usual augmentation in degree zero for reduced homology.
The full complex has dimension \(d\) and its horizontal subcomplex
has dimension \(d-1\), with the empty face as augmentation. In both
cases restriction of valuations induces pushforward for finite
extensions. The refinement argument allows us to compute any finite
collection of these maps on one common upper model.

For a cyclic extension \(L/B\) of prime degree, the superscript
\(*\) in \(C_*^*(B)\) always denotes the \emph{nonsplit} subcomplex,
consisting of valuations with a unique prolongation to \(L\).
On a model of a Galois extension
containing \(L\), this means the cell stabilizer maps onto \(\operatorname{Gal}(L/B)\).
Stabilizers fix the individual vertices and hence the valuation.
Since passing to a face can only enlarge the stabilizer, the condition
persists on faces. Over an extension \(E/B\) the same convention
applies to \(EL/E\), with the empty complex if \(L\subseteq E\).
We write \(Z_i\) for the kernel of the boundary in degree \(i\), including
the augmentation when specified. In top degree no boundaries are divided
out. In particular equality of top homology classes means equality of
cycles after a common subdivision.

The same description applies to a finite list of regular crossing
charts on other projective models. We include the closures of the
divisors and any loci to be principalized in the graph construction.
The dimension argument above applies at the generic strata in
question. In particular a new cone made with parameters at a closed point where the base
uniformizer is a sum, instead of a monomial, is allowed. One includes the special fibre as
well in the subsequent alteration.

\section{Integral comparison after a transverse section}\label{s3}

The cochains of a boundary map naturally to compactly supported
cohomology of its complement. To compare the two groups integrally
we add one horizontal section. It makes the complement affine and
cuts each stratum so that its relative cohomology vanishes in low
degrees. We will use this vanishing for injectivity modulo \(\ell\)
and a separate weight calculation for the rank.

Let \(\mathcal P\) be regular, projective and flat of pure relative
dimension \(d\) over a local trait as in \S\ref{s1}, allowing disjoint
components. Suppose that \(\mathcal P\) admits a finite étale
surjection from a disjoint union of models strictly semistable over
finite extensions of the trait, and that the horizontal boundary
\(D\) pulls back to a strictly semistable pair. Downstairs the
reduced vertical fibre \(Y\) and \(D\) together must have strict
normal crossings, as must the indicated horizontal intersections.
For \(\ell=p\) we require the \emph{upper} constant fields to contain
\(\mu_p\). In the applications these models are strictly semistable
over their own constants or are the étale quotients of \S\ref{s4}.

For \(P=\mathcal P_\eta\) and \(U=P-D_\eta\) we use the notation
\[
 C(\mathcal P,D)=(\Delta(Y+D),\Delta(D_\eta)),\qquad
 M(U)=\varprojlim_b H^d_{c,\et}(U,\mathbf Z/\ell^b).
\]
In the relative complex a simplex containing \(r\) vertical and \(s\) horizontal branches,
\(r\ge1\), has degree \(r+s-1\).

There is a natural map
\begin{equation}\label{e2}
H^d(C(\mathcal P,D),R)\longrightarrow M(U).
\end{equation}
Indeed the alternating resolution by closed intersections, with the vertical resolution
starting at one component and the horizontal one at zero components, computes the Zariski
cohomology of \(Y\) relative to \(D_s\) (all supports reduced). Constant sheaves on
irreducible Zariski spaces are flasque. At each point the resolution is the ordinary simplex
resolution in the vertical indices times the augmented resolution in the horizontal indices.
This gives exactly the complex on the left.

At each finite coefficient level the change of topology to the étale
site and proper base change \cite{SGA} for both members of the proper
pair over the henselian trait allow us to restrict to the generic pair.
The inverse limit gives \eqref{e2}. Starting directly with the Zariski
relative group, we obtain a test map even for a singular projective
model with arbitrary closed remainder.

In particular for a finite quotient by a group with disjoint translates the same incidence
description holds. Intersections downstairs are images of disjoint orbits of the indicated
intersections upstairs, with their reduced supports. This follows by lifting a point and
using the unique branch in each colour through the lifted point. Each connected piece is
irreducible by the orbit description.

\begin{lemma}[Integral comparison]\label{cmp} A sufficiently high horizontal hypersurface
\(H\) transverse to all strata, chosen as below, gives an isomorphism
\begin{equation}\label{e3}
H^d(C(\mathcal P,D+H),R)\ \xrightarrow{\ \sim\ }\ M(U-H_\eta).
\end{equation}
The relative complex after this addition is acyclic below \(d\) in cohomology with arbitrary
constant coefficients. Its top cohomology over \(R\) is finite free. The assertion holds
simultaneously after a fixed finite list of finite étale pullbacks of the models in the
lemma. We require generic affineness of the complement, achieved by taking \(H\) so high
that \(D_\eta+H_\eta\) is ample. In applications to quotients we use the lemma when the
chosen étale cover is a torsor under a finite group.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{cmp}]
The section must meet every positive-dimensional reduced special
intersection transversely, miss the zero-dimensional strata and
satisfy finitely many cohomological vanishings, also on the given
covers. For the first two requirements Poonen's theorem
\cite[Theorem~1.3]{Poonen} applies in a projective embedding with
the disjoint smooth locally closed strata as test varieties.
At a closed point \(x\) of a stratum of dimension \(r\) the forbidden
first jet on the stratum has measure \(|\kappa(x)|^{-r-1}\), also
for \(r=0\). With no condition off the strata, the allowed sets
are clopen with positive product of measures. We may also prescribe
compatible nonempty open jet conditions at finitely many points.
Transversality on the smallest stratum through a point implies it
on every incident intersection, and the coefficients lift subject
to the generic Bertini conditions. On each positive-dimensional
connected special intersection \(W\) we also require
\[
 H^i(W,\mathcal O_W(-H))=0\quad(i<\dim W).
\]
By duality this holds for sufficiently high degree, as do the finitely
many further Serre vanishings below. On each geometric connected
component of dimension at least two the cut is then connected, while
on curves it is nonempty and reduced. Ample bundles remain ample on
the finite étale covers. There transversality is preserved, making
the cut another horizontal coordinate on the strictly semistable charts.

\subsection{From constants to the reduced special pair}\label{s3.1}

With coefficients in \(\lambda\), we first compute the contribution of
the pair \((W,W\cap H)\) for each old intersection \(W\) of dimension
\(m=d-(r+s-1)\) in the two alternating resolutions. For Zariski
constants the connectedness just proved leaves only point terms and
cokernels of diagonal maps on curves. They all lie in total degree
\(d\), an observation valid for any coefficient group.

On the étale side the relative groups vanish below \(m\). For
\(\ell\ne p\) this follows from affine vanishing and duality over
the geometric residue field. At \(p\) the Artin--Schreier sequence
on \(\mathcal O_W(-H)\) reduces the assertion to the Serre vanishings
imposed above. Indeed, the kernel of \(1-\mathrm{Frob}\) is the
extension by zero of the constants off \(H\), and the derivative
is one, so the zero solution on \(H\) lifts étale locally.

Hochschild--Serre carries the geometric vanishings over to the
arithmetic groups. On points the comparison is the identity, and
on the curve cokernels it is injective by localization. Since the
images of the constants are permanent by naturality and no terms
of total degree \(d-1\) can map to them, the map to the special étale
pair is injective. The same filtration gives the asserted acyclicity
of the relative complex and freeness in degree \(d\), since the curve
diagonal cokernels are free over \(R\).

\subsection{Specialization to the generic pair}\label{s3.2}

The possible kernel on passage to the generic pair comes from
positive direct images of the generic open immersion. We need to
exclude their contributions one degree below the dimension of each
horizontal intersection.

For an old horizontal intersection \(\mathcal W\), possibly the whole
model, let \(m=\dim W_\eta\), \(Z=\mathcal W_{s,\mathrm{red}}\)
and \(Z'=Z\cap H\). For the \emph{arithmetic} open immersion
\(j:W_\eta\to\mathcal W\) and \(i:Z\to\mathcal W\) let
\(M^q_Z=i^*R^qj_*\lambda\) on the étale site, and similarly on the
cut model. Normality of the strictly local rings makes the degree-zero
sheaf constant. For the higher rows we claim
\begin{equation}\label{e4}
H^a\!\left(\operatorname{Fib}\big(R\Gamma(Z,M_Z^q)
                \longrightarrow R\Gamma(Z',M_{Z'}^q)\big)\right)=0
                   \quad(q>0,\ a+q<m).
\end{equation}
Here \(\operatorname{Fib}\) is the mapping cone shifted by \(-1\).
Restriction of pairs gives the comparison even for an empty cut,
without any smooth base change assertion for \(Rj_*\).

Away from \(p\) the sheaf is the direct sum of \(\lambda(-q)\) on the \(q\)-fold vertical
intersections. This is the normal-crossing purity calculation, obtained by inverting the
parameters one at a time in a strictly local regular ring, with the residue maps split by
cup product with the parameter. Its restriction maps are the same ones on the transverse
intersection. The intersections have dimension \(m+1-q\), so the required vanishing follows
by the same affine argument as before.

When \(q>0\) and \(\ell=p\), the filtration of Saito and Sato
\cite[Theorems~2.3, 3.2, 4.4, 5.4 and Corollary~4.5]{SS} applies
with \emph{no horizontal log poles} on \(\mathcal W\). Here we use
the hypothesis on the upper constants. After twisting temporarily by
\(\mu_p^{\otimes q}\), we work étale locally on a strictly semistable
model over a field containing \(\mu_p\), also for the cut.
Inverting the original uniformizer amounts to inverting the upper
uniformizer. Thus symbol surjectivity and the description of the quotient by the first unit
group hold locally and hence on the model.

For \(q=1\) the same description follows directly from Kummer theory in the strictly local
regular ring, where the units after inverting the vertical divisor are products of units and
powers of the parameters, as in the symbol description of \cite[\S~5]{SS}.
Only the ideals of the reduced components and the orders of \(p\)
enter the filtration. These ideals are defined downstairs, with the
same multiplicity on every lift of a component.

To remove the twist we use the degree-zero direct image of the
sheaf of roots on the generic open. It is finite locally constant
on the model because the roots become constant on the étale cover
and the transition maps extend over the normal overlaps. Its twists
are finite locally free over \(\F_p\), so the coherent estimates
below apply after tensoring with the associated locally free
\(\mathcal O\)-module. No averaging over the cover is involved.

\paragraph{The unit filtration.}
The estimate for \eqref{e4} will pass from locally free bundles of
logarithmic forms to closed and exact forms, and then to the successive
symbol quotients. Suppressing the locally constant twist, let
\(E^t=\widetilde\omega_Z^t\) be the absolute mod-\(p\) logarithmic
differentials for the vertical log structure. In these exterior powers
of the locally free sheaf \(E^1\) we denote closed and exact forms
by \(Z^t\) and \(B^t\), respectively. The first quotient \(E^q_{\log}\)
fits into the Cartier sequence
\[
 0\to E^q_{\log}\to Z^q\xrightarrow{1-C^{-1}}Z^q/B^q\to0,\qquad
 Z^q/B^q\simeq E^q .
\]
Here \(1\) denotes projection onto \(Z^q/B^q\). The positive unit groups have a
finite filtration with pieces
\[
 E^{q-1}_{\mathbf m,\delta}/Z^{q-1}_{\mathbf m,\delta},\qquad
 E^t_{\mathbf m,\delta}
   =\mathcal O_{\mathcal W}(-\textstyle\sum m_i Z_i)|_{Z_\delta}
          \otimes E^t|_{Z_\delta}.
\]
The multi-index increases one component \(\delta\) at a time up to
the thresholds \(\lceil p\,{\operatorname{ord}}_{Z_i}(p)/(p-1)\rceil\).
The differential in this complex includes
the logarithmic derivative of the monomial. Its cohomology in degree \(t\) is zero if
\(p\nmid m_\delta\), and otherwise the corresponding \(E^t_{\lceil\mathbf
m/p\rceil,\delta}\) by inverse Cartier. Indeed, in \cite[Theorem~3.2 and Corollary~3.3]{SS}
the new step vector after Cartier is zero in the first case and
again the unit vector at \(\delta\) in the second. Only coordinates
strictly below their thresholds are incremented, as required in
\cite[Corollary~4.5]{SS}.

At the terminal multi-index the unit group contributes nothing.
Indeed, in the strict henselization of an upper chart at a point
of the special fibre let \(t=\zeta_p-1\), with \(\zeta_p\) a primitive
\(p\)-th root of unity. Since \(p/t^{p-1}\) is a unit, the thresholds
are \(p\operatorname{ord}_{Z_i}(t)\) on the lifted components, so
the terminal ideal is \((t^p)\). For any \(a\) in this ring the monic
polynomial
\[
                    \frac{(1+tT)^p-1}{t^p}-a
\]
has integral coefficients, since \(p\mid\binom pi\) for \(0<i<p\).
Its derivative reduces to the nonzero constant \(p/t^{p-1}\)
modulo the maximal ideal. A root in the separably closed residue
field therefore lifts, making \(1+t^pa\) a \(p\)-th power. For
\(p=2\) we have \(t=-2\) and the polynomial is \(T^2-T-a\).
Thus the terminal symbols vanish modulo \(p\) both on the upper
chart and on the transverse cut.

Where a component splits on the cut its disjoint lifts enter at the
same step, and a component missed by the cut contributes zero there.
The symbol, differential and Cartier maps commute
with restriction, as is seen on the formulas \(x\,d\log u_1\wedge\cdots\mapsto x^p\,d\log
u_1\wedge\cdots\) and \((1+x,u_1,\ldots)\). On overlapping charts the descriptions are
intrinsic.

\paragraph{Vanishing for the transverse pair.}
All vanishings here concern the relative complex of sections on \(Z\)
and \(Z'\) in \eqref{e4}. For the bundles \(E^t\) and their indicated
line twists \(E^t_{\mathbf m,\delta}\) the bound we need is
\begin{equation}\label{e5}
a<m-t.
\end{equation}
In fact the ambient support \(V\) is either the crossing hypersurface \(Z\) or a component,
Cohen--Macaulay of dimension \(m\). For any fixed locally free coefficient on it,
sufficiently negative twists \(-bH,\ b\ge1\), have no cohomology below \(m\) by duality. On
\(V\cap H\) the analogous restrictions of ambient bundles have no cohomology below \(m-1\)
by the restriction sequence. The log conormal sequence for the transverse parameter is
\[
 0\longrightarrow\mathcal O(-H)|_{Z'}
 \longrightarrow E^1|_{Z'}\longrightarrow E'^1\longrightarrow0.
\]
This follows in the parameter charts, with the same formula restricted to each component.
Its exterior powers show by induction that the cut bundles \(E'^u(-bH)\), with the fixed
twists understood, have no cohomology below \(m-1-u\). Indeed the kernel in exterior degree
\(u\) is \(E'^{u-1}(-(b+1)H)\).

The restriction in degree \(t\) factors through \(E^t|_{Z'}\).
The first map has kernel \(E^t(-H)\), and the second has kernel
\(E'^{t-1}(-H)\) for \(t>0\) and zero kernel for \(t=0\). Both
maps are surjective as maps of sheaves. The bounds on their kernels
give \eqref{e5} for \(E^t\) and for each of the finitely many
twists \(E^t_{\mathbf m,\delta}\).

The same bound holds for \(B^t,Z^t\) in both kinds of complexes.
Indeed, starting with \(B^0=0\), the sequence
\(0\to Z^{t-1}\to E^{t-1}\to B^t\to0\) gives the bound for \(B^t\)
and the Cartier description of \(Z^t/B^t\) gives it for \(Z^t\).
The long exact sequences of relative complexes suffice even when
individual restriction maps fail to be surjective. For the positive
unit pieces \(E^{q-1}/Z^{q-1}\) we lose one degree, leaving precisely
the vanishing below \(m-q\). The logarithmic sequence gives the same
bound for the first quotient, hence \eqref{e4} even at \(p=2\).

In the alternating resolution of the old horizontal boundary, an
intersection of \(s\) components occurs in degree \(s\), paired first
with its cut by \(H\). Proper base change and the truncation filtration
of \(i^*Rj_*\) compute the generic cohomology of these proper pairs.
The specialization cone omits the degree-zero row, so by \eqref{e4}
all its terms have total degree at least \(s+m=d\). Specialization
is therefore injective in degree \(d\). With \S\ref{s3.1} this gives
injectivity of \eqref{e2} modulo \(\ell\) for the enlarged boundary.

\subsection{Rank and saturation}\label{s3.3}

We first describe the image of the integral lattice at finite
length. For a smooth affine generic complement \(V\) of dimension
\(d\), geometric compactly supported cohomology vanishes below \(d\)
at every length. Hence by Hochschild--Serre the groups
\(A_b=H_c^d(V,\Z/\ell^b)\) are the invariants of the corresponding
finite geometric groups. In particular \(M(V)=\varprojlim_b A_b\)
is compact. Vanishing in degree \(d-1\) gives exact sequences
\[
        0\longrightarrow A_r\xrightarrow{\ell^b}A_{r+b}
                        \longrightarrow A_b .
\]
We need no surjectivity onto \(A_b\). If a family
\(x\in M(V)\) has \(x_b=0\), then \(x_{r+b}\) has a unique preimage
\(y_r\in A_r\). Uniqueness makes these preimages compatible, and
reduction to length \(r\) gives \(\ell^b y_r=x_r\). Thus
\[
      \ker\bigl(M(V)\longrightarrow A_b\bigr)=\ell^b M(V).
\]
Moreover, if \(\ell x=0\), the image of \(x_r\) under
\(A_r\hookrightarrow A_{r+1}\) is \(\ell x_{r+1}=0\), so \(x=0\).
The injection \(M(V)/\ell M(V)\hookrightarrow A_1\) makes the
quotient finite. Lifting a basis gives a finite family whose
\(R\)-span is dense by successive approximation and closed by
compactness. Thus \(M(V)\) is finite free over \(R\).

For the rank bound we first work on a strictly semistable model
over its own constants. On a proper horizontal intersection of
generic dimension \(h\), the weight calculation uses Rapoport--Zink \cite{RZ}
when \(\ell\ne p\), and the semistable comparison of Tsuji \cite{Tsuji}
followed by Mokrane's
log-crystalline spectral sequence \cite{Mok} at \(p\). With \(Y^{(a)}\) the union with
disjoint labels of \(a\)-fold intersections, the rational first page is
\[
 E_1^{r,s}=\bigoplus_{b\ge\max(0,-r)}
      H^{s-2b}(Y^{(r+2b+1)})(-b).
\]
With geometric Frobenius away from \(p\) and the corresponding linear
power of crystalline Frobenius at \(p\), the rows have weights
\(s\ge0\) by purity on smooth proper strata
\cite{WeilII,KM}. In row zero only \(b=0\) occurs, the differential is incidence, and the
row survives from page two by weights. Thus the weight-zero dimensions, with eigenvalue
\(1\) counted with multiplicity, are the Betti numbers of the arithmetic vertical complex.
Indeed Frobenius acts on geometric incidence by a finite permutation action and taking its
invariants is exact rationally. They vanish above \(h\).

At \(p\) the semistable module functor is exact on subquotients of
semistable representations. The graded subquotients in the abutment
of the horizontal spectral sequence suffice for our estimate, since
the dimension of the invariants is bounded by the sum of their
dimensions on these subquotients. Each invariant vector there gives
a Frobenius-fixed vector. We need neither semistability of an extension
in this filtration nor the weight-monodromy conjecture.

In the generic horizontal resolution, including the extra section, a term in column \(s\) is
proper of dimension \(d-s\). The multiplicity just described is additive on subquotients and
in exact sequences. Its alternating sum therefore equals the alternating sum on the first
page, namely the Euler characteristic of the relative incidence cochains. No multiplicity
occurs above total degree \(d\) by the dimension bound or below it by affine vanishing. In
degrees below \(d\) the graded subquotients at infinity are zero. Consequently the dimension
of the invariant space is at most the rank on the left of \eqref{e3}. If the generic space
is disconnected over the stated constants, the same argument applies with its geometric
components, or by induction from the component fields.

Conversely, for \(V=U-H_\eta\) the injection of \S\ref{s3.2}
factors through \(M(V)/\ell M(V)\hookrightarrow A_1\). By
\S\ref{s3.1} its source is the reduction of the free incidence
group in \eqref{e3}. The ranks therefore agree, and reduction of
\eqref{e3} is an isomorphism onto \(M(V)/\ell M(V)\). Nakayama's
lemma gives the integral isomorphism.

For a finite étale torsor as in the lemma the rank calculation
descends by taking rational invariants. Branches of the same colour
are disjoint, and the lifts of each connected stratum form one orbit,
with the branches ordered by those downstairs. Thus the rational
incidence cochains downstairs are
precisely the invariant cochains upstairs. Rational étale descent
and functoriality of \eqref{e2} give equality of ranks. Since the
mod-\(\ell\) argument
took place downstairs, the saturation argument applies there as well.
For a general simultaneous étale cover, the finite étale frame torsor
has components étale over the original sheets, so the torsor case
suffices.
\end{proof}

\subsection{Removing the extra section rationally}\label{s3.4}

The section made the comparison an isomorphism, but the cycles to
be tested lie on the original boundary. For that boundary it suffices
to know which cohomology classes can disappear on the generic fibre.

\begin{lemma}[The original boundary]\label{old}
For the boundary before the extra section, the kernel of \eqref{e2} is torsion.
\end{lemma}

\begin{proof} Over the strict semistability field, for a finite-dimensional geometric
cohomology representation let \(\mu\) be the sum over its simple factors of the
multiplicities of Frobenius eigenvalue one, with the convention of
\S\ref{s3.3}. At \(p\) each factor is a subquotient of a proper
semistable term, so we compute on its semistable module. Away from
\(p\) we fix one Frobenius lift. This nonnegative additive function
takes the value one on the trivial representation. The weight
computation for the pair with the extra section proves that in \emph{every} degree the map
from rational arithmetic incidence cohomology to geometric compact cohomology is injective
with trivial image representation and quotient of \(\mu=0\). Indeed the degrees other than
\(d\) have both incidence dimension and multiplicity zero.

We extend this property to arbitrary pairs by induction on dimension,
starting with finite unramified sets over the strict semistability
field in dimension zero.

In any dimension the incidence localization sequence for adding \(H\) compares with the
geometric localization sequence. This follows by taking the new horizontal component last in
the alternating resolution. The new simplices form the shifted relative complex on \(H\)
with its induced old boundary. The comparison with geometric cohomology is restriction of
the same proper-pair maps. The property holds on the cut by induction, and on the complement
of the cut by \S\ref{s3.3}. In the two long exact sequences the terms for the original pair
are between those for the complement with the extra section and the cut.

For a map between two known terms the induced map of the two
quotients has kernel and cokernel of \(\mu=0\). Its kernel admits
no nonzero map to a trivial representation. The snake lemma therefore
gives injections on the original kernels and cokernels, again with
quotients of \(\mu=0\). The short exact sequences expressing the
middle terms as extensions of a kernel by a cokernel give the same
conclusion there, since incidence maps to invariants. Finally, for an
étale torsor quotient, pullback is rationally injective on incidence
cohomology by averaging, so the assertion descends.
\end{proof}

\section{Local field classes as cycles}\label{s4}

The comparison on a regular model has to survive descent to a quotient.
Taking invariants integrally would require control of the order of the
group. We use a curve with a free action to obtain regular models on
which a single choice of transverse section works for every subgroup.
We then test individual coefficients on the original quotient.

\subsection{A simultaneous free action}\label{s4.1}

Let \(Y_1\) be a model of \(M/B\) with group \(G\) as in \S\ref{s2}.
For a calculation at the residue prime we include \(\mu_p\) in the
upper constants. Over the original local trait we need a smooth
projective curve \(T_0\) with geometrically integral fibres and a
free action of the constant group \(G\).

Such a curve can be obtained in the projective space of a large
direct sum of copies of the regular representation. The eigenspaces
of each nonidentity element give a projective fixed locus of codimension
greater than one for sufficiently many copies, even in the modular
case. On the projective finite quotient we cut down to dimension one
by successive high hypersurfaces. On the special fibre the free open
is étale locally projective space, and the images of the fixed loci
under the finite map have their original dimensions. Finite-field
Bertini and avoidance give transversality on the free open and a
dimension drop on the bad image at each step. The latter thus retains
codimension at least two until the final cut misses it altogether.

Pulling the equations back gives a smooth projective complete
intersection curve on the special fibre, geometrically connected by
ampleness. Serre vanishing for high powers allows the sections to lift.
The fibre criterion gives flatness and smoothness near the special
fibre, hence everywhere by properness, which also ensures that the
curve misses the fixed locus. Geometric connectedness follows by
proper smooth base change in degree zero or by complete intersection
connectedness. The Chinese remainder theorem gives the same construction
over finitely many traits at once.

For each subgroup \(I\) under consideration let
\[
 Z_I=(Y_1\times T_0)/I
\]
over the original base, including \(I=1,G\). The projections from
the product are finite étale and branches descend by their disjoint
orbits. Since \(T_0\) has geometrically integral fibres, the incidence
complex is the old orbit complex. Let \(S_I\) be the cut of \(Z_I\)
by the pullback of \emph{one} sufficiently high section on \(Z_G\),
transverse on all special strata and on the generic fibre.

On every geometric special stratum of dimension at least two the cut
is connected by the negative-twist vanishing of \S\ref{s3}, also
upstairs. On curves it is a nonempty finite reduced set. We impose
the same conditions on the generic fibre. In particular \(S_1\) is
strictly semistable over the upper trait, and the free action supplies
the étale covers of the \(S_I\) required in \S\ref{s3}.

When \(d>0\) the cut on the upper model is integral over its full constants, by
connectedness and smoothness. It dominates \(Y_1\) since an ample section on each projective
curve fibre has zeros. It is generically finite by dimension. The same holds for the induced
maps on quotients. In relative dimension zero one can instead use the elementary local
invariant of the Brauer group directly.

Each old positive-dimensional special stratum has just one lift on
the cut over its original constants. A top simplex, however, may have
several copies, one for each cut point, all with the old relative
faces. The coefficients \(1/\ell\) and \((\ell-1)/\ell\) always add
to zero in \(A\). In the chain group \(\bigoplus_P A e_P\) of the
copies, indexed by the cut points \(P\), we have
\[
          \frac{1}{\ell}e_P+\frac{\ell-1}{\ell}e_{P'}=0
             \quad\Longleftrightarrow\quad P=P'.
\]

For each top simplex of \(Z_G\) we therefore select a single closed
point of its cut. For every simplex of \(Z_I\) above it we select
a point lying over \emph{that very point}. Such a choice exists
because the maps of the original intersection components are finite
surjective and the cuts are pullbacks. Assigning the entire coefficient
to the selected copy preserves boundaries, also with integral or
rational coefficients, and commutes on top chains with projection to
the \(G\)-quotient. The selected point need not be rational over the
residue field of the original intersection.

\subsection{Cycle functionals and their transfers}\label{s4.2}

For a smooth \(d\)-dimensional generic open \(U\) over the local field, geometric duality
and local Tate duality \cite{ADT} identify the continuous dual of \(M(U)\) with
\(H^{d+2}(U,A(d+1))\). Indeed at finite level the degrees sum to \(2d+2\) and twists to
\(d+1\). Finiteness, inverse limits on compact supports and direct limits on the other side
give the assertion. Extension by zero is adjoint to restriction. Pullback on compact
supports for a proper generically finite map between smooth equidimensional varieties is
adjoint to proper pushforward, which generically is corestriction. All statements can first
be made on smaller finite étale opens by properness. Shrinking opens is cofinal in the field
cohomology by continuity.

A rational relative top cycle \(b\) on a pair as in \S\ref{s3}
therefore defines a field class \([b]\). After adding a section
as in \eqref{e3} we give the new simplices coefficient zero.
Under the isomorphism \eqref{e3} the resulting cycle defines the
functional
\begin{equation}\label{e6}
z\longmapsto \langle z,b\rangle\bmod R
\end{equation}
on integral incidence cohomology. To see why the field class is
independent of the section, consider a compatible family of compact
classes on shrinking opens. Its component at the original open lies
in the image of \eqref{e2}, since it comes by extension by zero from
the open with the extra section. Any integral
incidence preimage has the same pairing with \(b\), since the kernel
is torsion by \S\ref{s3.4} and torsion pairs to zero with a rational
cycle. The alternating resolutions identify this pairing modulo \(R\)
with \eqref{e6}, which in particular vanishes for integral cycles.
These evaluations determine the field class because \(T(B)\) is
the direct limit of the discrete groups. Its full dual, the inverse
limit of the \(M(U)\), separates points.

For functoriality, consider a proper generically finite map between
such models. On the source we use the reduced horizontal preimage
of the target horizontal boundary together with the entire reduced
special fibre, assumed to have strict normal crossings. Additional
boundary is allowed if the cycle is supported on this subcomplex.
Each vertical branch maps into a vertical branch, and each horizontal
branch of the preimage into a horizontal branch. Fixing one such
target for each branch gives a map on alternating resolutions by
restriction,
with a repeated label giving zero. The induced chain map is homotopic, as a map of pairs, to
the normalized order matrix of \S\ref{s2}. On each simplex the two
maps land in the target simplex specified by the connected component
containing the image stratum. The straight segments between them
agree on faces and preserve the horizontal subcomplex.

On top relative cycles equality in homology is equality of chains after subdivision because
there are no higher chains. On full cones of full rank this is actual restriction of
valuations, by independence of the target parameter values. Hence the transferred functional
equals the functional of the image cycle whenever these full cones map onto their actual
pieces.

For a compatible family the proper pullback is computed on
the inverse open. An incidence preimage of its target component
pulls back to a preimage of the source component, so the equality
follows by pairing and \S\ref{s3.4}. Extra components
can be omitted for this calculation and then restored by extension by zero. All instances
below of omitting components are subpairs of strict semistable pairs or their indicated
étale quotients.

Every class in \(T(B)\) is a finite sum of transfers of functionals
\eqref{e6}. The difficulty is that the degree of an alteration may
annihilate the very class we wish to represent. Suppose the class
is defined on a smooth affine open of a projective model. On a
dominating regular semistable alteration as in \S\ref{s2} we include
the inverse remainder in the boundary. Pullback on \(M\) to the inverse
open is injective. Over \(\Q_\ell\) this follows from the degree
formula for proper pushforward after pullback, by the projection
formula and the fundamental class. Affine vanishing makes the source
torsion-free.

The image is closed by compactness. By Pontryagin duality the
character extends to the larger group. Its restriction along extension by zero
from the complement of the extra section has the form \eqref{e6} by
\eqref{e3}, since the top incidence cohomology is finite free and
dual to the integral top cycles. Adjunction gives the desired transfer
without dividing a torsion class by the alteration degree.

\subsection{Detection on the quotient}\label{s4.3}

A class now has a presentation on an alteration. To recognize when
two presentations agree we must detect individual coefficients after
shrinking, even on a singular quotient.

\begin{proposition}[Local cycles]\label{local}
For local constants there is a canonical isomorphism
\begin{equation}\label{e7}
T(B)\simeq Z_d C_*(B;A)
\end{equation}
with corestriction given by the pushforward in \S\ref{s2}. \end{proposition}
\begin{proof}[Construction and injectivity]
In dimension zero \eqref{e7} is the ordinary local invariant
\(\operatorname{Br}(B)\{\ell\}\simeq A\), preserved by corestriction.
For \(d>0\) we assign to a presentation by \eqref{e6} the sum of
the restricted oriented cycles modulo \(R\). We first show that a
zero sum of cycles forces a zero sum of classes.

Let \(M\) be a common Galois overfield of the presentation fields
\(E_i\), and \(I_i=\Gal(M/E_i)\). The model \(Y_1\) of \S\ref{s2.1}
maps to their models and all conjugates, with all inverse boundaries
included. Each cycle \(b_i\) has a unique subdivided copy on the
orbit complex for \(I_i\), supported on the corresponding inverse
boundary. Indeed the dimension argument of \S\ref{s2.2} covers each
old top cell and all its faces by lifted cells with distinct interiors
modulo \(I_i\). Giving each piece the old coefficient with its
orientation recovers the original chain after subdivision. The
embedding is injective on chains including faces, so the copies
are cycles.

In this calculation a source top cone in use has every branch occurring in some pulled-back
parameter and full matrix rank. Passing to \(S_{I_i}\) and selecting one point per simplex
as in \S\ref{s4.1} gives cycles \(b'_i\) transferring to the original classes by
\S\ref{s4.2}.

The matrices are unchanged at the selected points since étale pullback preserves orders and
the transverse cut retains the parameters. The same statement for a restriction to the
generic point of a lower face follows from dominance on that stratum. Here the source
horizontal boundary is the closure of the generic
inverse boundary. It maps into the old horizontal boundary. A vertical
component mapping into that boundary is still treated as vertical.
The map of special pairs needs only the indicated inclusion on the
horizontal closures, and the map of generic pairs has the full inverse
boundary.

By the simultaneous choice in \S\ref{s4.1}, contributions to a given
simplex now add on a single copy on \(S_G\). If the original sum is
zero modulo \(R\), the pushforwards of the \(b'_i\) thus add to an
integral cycle. Its functional vanishes, as does the original sum of
classes by transitivity.

\paragraph{Testing a coefficient.}
Conversely, suppose the transferred classes sum to zero. To recover
one coefficient we work on the possibly singular quotient \(Q=Y_1/G\)
with the images of all old boundaries included.
Let \(D_Q\) denote the horizontal part. The cuts give proper maps
\(f_i:S_{I_i}\to Q\) with reduced inverse horizontal boundaries
precisely the cut boundaries, by the free quotient construction and
transversality. A top cochain on \(C(Q,D_Q)\) supported on \emph{one}
oriented simplex defines a class \(\gamma\) in relative Zariski degree
\(d\) on the special fibre. Its pullback to each
\(S_{I_i}\) is the cochain used to sum the coefficients above that simplex, by the incidence
rule, including when the finite residue degrees are nontrivial.

The cycle functionals upstairs are defined on the affine complements
of their further sections. By continuity, properness and generic
finiteness there is a common dense open
\(W\subset Q_\eta-D_{Q,\eta}\) on which the maps are finite étale,
their inverse images lie in those complements and the transferred
classes sum to zero in \(H^{d+2}(W,A(d+1))\). Let \(Z\) be the
horizontal closure in \(Q\) of the extra removed locus. Flatness over
the trait and properness give \(\dim Z_s\le d-1\). Hence the map
\[
 H^d_{\mathrm{Zar}}(Q_s,D_{Q,s}\cup Z_s;R)
             \longrightarrow H^d_{\mathrm{Zar}}(Q_s,D_{Q,s};R)
\]
is surjective, since the next term is a relative degree \(d\) group
on \(Z_s\), zero by Grothendieck's Zariski dimension theorem applied
to extension by zero.

Here \(R\) is the ordinary constant abelian sheaf. Reducing a single
lift at every finite level and specializing by proper base change
for the pair gives a compact class on \(W\). Its pullback to each
inverse open followed by extension by zero to the original cut open
is the specialization of \(f_i^*\gamma\). Indeed, functoriality of
proper pairs first gives the relative class for the full inverse
closed set. Forgetting the extra closed set then removes any vertical
parts of that inverse image.

The pullback compact class on the open with the extra section pairs by \eqref{e6} with
\(b'_i\). The value depends only on the class after extension by zero to the cut open, by
\S\ref{s3.4} and support on its old subcomplex. By the choice of
\(W\) and finite étale adjunction the sum is zero. We have recovered
the coefficient sum on the chosen simplex in \(A\), so every such sum
vanishes. Applied to differences, this proves independence of the
presentation. The construction respects corestriction by transitivity.
\end{proof}

\section{Filling cycles below the top dimension}\label{s5}

To prove surjectivity in Proposition~\ref{local}, consider the
coefficient sequence
\[
              0\longrightarrow R\longrightarrow\Q_\ell
               \longrightarrow A\longrightarrow0 .
\]
A lift of the coefficients of an \(A\)-cycle need not be a cycle,
but its boundary is integral. We shall fill that boundary using only
the geometry of \S\ref{s4.1}. Later, in the descent argument, we will
need the same filling over the nonsplit cells alone.

\begin{lemma}[Lower homology]\label{fill}
For the whole complex, or for the nonsplit complex of a cyclic
\emph{field} extension of prime degree, the following holds with
arbitrary constant coefficients.

\begin{itemize}
\item Locally, relative homology vanishes in degrees \(0\le i<d\).
\item Globally, the space is nonempty and reduced homology vanishes in degrees \(0\le i<d\).
\end{itemize}\end{lemma}

\begin{proof}
For \(d=0\) in the global case the vertices are finite places, and nonsplit vertices exist
by Chebotarev. For \(d\ge1\) a single upper model accommodates the
given finite calculation and, when relevant, the cyclic field. Call
a simplex selected if its stabilizer surjects onto the cyclic group,
or if we are treating the unrestricted complex. Every face of a
selected simplex is selected.

We will cone the selected part of the \((d-1)\)-skeleton to a new
horizontal vertex. The product with the free curve and the first
cut of \S\ref{s4.1} allow us to do this with control of stabilizers.
Globally we make the cut over all places in use at once. Each old
horizontal intersection has gained a curve factor. In dimension at
least two the ample cut is smooth and geometrically connected on
each geometric component.

In the global construction we impose one additional condition on the
horizontal intersections of generic dimension one upstairs: on each
\emph{arithmetic} integral curve upstairs we require a single
separable closed point. Indeed, for the finite map to the quotient the
incidence of a point of the curve and a downstairs section vanishing there is a projective
bundle over the curve, hence integral. Its generic projection to the section space is finite
separable. Hilbert irreducibility with weak approximation \cite{FJ} gives all these
conditions at once, with the specified special-fibre coefficients and the open generic
transversality conditions. The same argument applies below to the next section.
This condition is unnecessary over local constants, where the purely
horizontal faces disappear from the relative complex.

Every positive-dimensional old special intersection has a unique lifted intersection on the
first cut over its constants. It dominates the old intersection by nonemptiness on the curve
fibres. The maximal horizontal intersections in the global case likewise have single lifts.
Thus the finite \((d-1)\)-skeleton in use lifts with its incidences and stabilizers. Locally
only the faces with a vertical vertex matter. Purely horizontal faces are zero in the
relative calculation. On the old faces restriction of the lifted monomial valuations is the
original parametrization, by dominance and transversality. The upper field of the first cut
carries the faithful \(G\)-action through its equivariant dominant map to the original
model.

The new vertex comes from a further high horizontal section \(H\)
on the quotient of the first cut. Its pullback must meet the selected
strata in a way that preserves the cyclic image of every stabilizer.

\begin{itemize}
\item On each special stratum of dimension at least two the cut has
a single component by smoothness and ample connectedness. On each
selected stratum curve we need a point whose stabilizer still surjects. Its stabilizer group on the curve
acts freely on geometric points. Over the open stratum the map to its quotient is a
connected finite étale torsor for this group, by the disjoint-translate property. Chebotarev
on the finite-field curve gives a closed point below with a Frobenius conjugate to an
element projecting to a generator. Degrees can be taken in the required constant-field
class. A lift of this point has the required stabilizer, and a simple
transverse jet forces \(H\) through the point below. One prescription
per orbit suffices. In the unrestricted case any transverse point
will do. Poonen's theorem with these finite jets, avoidance of the
old zero-dimensional special strata and high ampleness give a single
section satisfying all the conditions.
\item Globally, the cut on each horizontal stratum of positive generic
dimension is a single arithmetic component, by the preceding Hilbert
argument on curves and connectedness in higher dimension. This includes
the ambient generic variety, so the cone vertex is a single invariant
prime even when \(d=1\). For a maximal
horizontal simplex the old intersection has generic dimension zero. Its closure, after
spreading out, is an arithmetic curve finite étale over a suitable open of the integers. Its
stabilizer acts freely, and the quotient extension of number fields
has this group. Chebotarev gives an auxiliary good place of the curve
with stabilizer projecting onto the cyclic group. The underlying
places can be distinct for the finitely many orbits, avoiding all old
bad places. A jet of \(H\) downstairs gives a simple zero on the
arithmetic curve there. At the selected lift the \(d\) horizontal
branch equations together with the equation of \(H\) are regular
parameters. At these extra places
no condition of transversality of this entire list \emph{with} the vertical fibre is
imposed. The finite congruences on the section coefficients, including the first-order
condition along the trait, are compatible with Hilbert irreducibility and generic Bertini.
One may spread the projective embeddings first, use high-degree polynomials, and prescribe
the jets by surjectivity on finite subschemes.
\item Locally, if the pullback of \(H\) has several generic components in dimension one,
only cones on single vertical vertices are used. Their other endpoints are horizontal and
vanish in the relative complex. In higher dimension the ambient section is connected on the
geometric components. The construction needs no cut at maximal purely horizontal
intersections locally.
\end{itemize}

At a new incidence the equation of \(H\) serves as one more
parameter. The faces of the new cone agree with the lower cones,
since a transverse germ lies on the unique component of the cut of
each larger stratum and localization gives the corresponding face.
At the auxiliary places we also need the germ to remain flat after
dropping any of the \(d+1\) parameters to obtain a horizontal face.
For this reason we prescribe at the unramified crossing the base
uniformizer plus a linear combination of all \(d\) branch parameters
with \emph{each coefficient nonzero}, modulo the square of the maximal
ideal, as the equation of \(H\). The branch equations can be
chosen downstairs since the quotient is étale there and the colours are distinct. Thus the
base parameter is nonzero in every partial intersection ring. In the full interior it has
positive value. The chart convention at the end of \S\ref{s2.2} applies.

The chosen cones have stabilizer surjecting in the cyclic case. For the unique intersections
this follows from uniqueness, and for the points from the chosen Frobenius. Every
stabilizing element preserves the parameter ideals and hence the entire monomial simplex. If
choices are changed by translates their projections to the original
field agree. Restriction of the cones to that field, on a further
common equivariant model of the cut field if necessary, gives finite
chains by \S\ref{s2.2}. Nonsplitting persists since a
stabilizing automorphism acts nontrivially on the original cyclic subextension.

With the new vertex first, the boundary of a cone is the old face
minus the cone on its boundary. Locally a purely horizontal face
contributes zero in the relative complex. Globally the cone on the
empty face is the single new vertex, so the identity holds also in
degree zero with the augmentation. Summing with the coefficients
of the given cycle now fills it.

It remains to see that there is a selected vertex globally. For a
separating finite map from a dense open to affine space over the number
field, Hilbert irreducibility gives a closed point where the cover
remains connected. Chebotarev in the residue extension gives a
nonsplit reduction. On a common good model the component through this
point is stabilized by the indicated Frobenius. For a constant field
alone ordinary Chebotarev suffices.
\end{proof}

\begin{proof}[Surjectivity in Proposition~\ref{local}]
For \(d>0\) let \(b\) be a \(\Q_\ell\)-chain lifting the coefficients
of a given finite \(A\)-cycle. The integral \((d-1)\)-cycle
\(\partial b\) bounds an \(R\)-chain \(a\) by Lemma~\ref{fill} for
the full relative complex. After a common refinement, \(b-a\) is
a rational cycle lifting the original cycle. On that finite model
the simultaneous selection on \(S_G\) in \S\ref{s4.1} realizes it
by a field transfer via \eqref{e6}. In degree zero the relative
complex has no boundary to correct.
\end{proof}

\subsection{Cyclic restriction over local constants}\label{s5.1}

We return to local constants, with \(B\) as in Proposition~\ref{local}.
Let \(L/B\) be cyclic of prime degree \(\ell\). Since
\(\mathrm{cd}_\ell B\le d+2\), cohomology in degree \(d+2\) is right
exact on discrete \(\ell\)-primary modules. Applied to the augmentation
of the induced module, this gives by Shapiro's lemma a surjection
\(\operatorname{cor}_{L/B}\colon T(L)\to T(B)\).

We may therefore write a class as a corestriction and compute its
restriction by summing the conjugates of a preimage. On a common
Galois model let \(b_P\) be the coefficients of this preimage on
the lifts \(P\) of a cell. Its coefficient downstairs is
\(a=\sum_P b_P\) by \eqref{e7}. In the sum of conjugates each
\(b_P\) contributes at every lift with multiplicity equal to the
order of the stabilizer of \(P\) in \(\Gal(L/B)\). Hence the rule
\[
  a\longmapsto
  \begin{cases}
      (a,\ldots,a) & \text{on the }\ell\text{ lifts of a split cell},\\
      \ell a       & \text{on the unique lift of a nonsplit cell}.
  \end{cases}
\]
Consequently
\begin{equation}\label{e8}
\ker(T(B)\to T(L))\simeq Z_d C_*^*(B;\lambda),
\end{equation}
where \(1\mapsto1/\ell\) identifies \(\lambda\) with \(A[\ell]\).
For a finite extension disjoint from \(L\), corestriction on these
kernels is again pushforward. Only the action on the lifts entered
the calculation, so no separability assumption on the vertical
residue extensions is needed.

\section{Reciprocity over number fields}\label{s6}

Over a number field the finite places alone can miss a class in
the restriction kernel. For instance, let \(B\) be a real quadratic
field and \(\ell=2\). By Brauer reciprocity there is a class with
invariant \(1/2\) at both real places and zero at every finite place.
It restricts to zero over \(B(i)\), but cannot be a corestriction
from \(B(i)\) since \(\operatorname{Br}(\mathbf C)=0\).

We shall compare cycles with the subgroup \(T_0(B)\) of classes
vanishing at infinity. In transcendence degree zero the finite
invariants of such a class sum to zero. In higher dimension it is
the horizontal boundaries of the local relative cycles that must
sum to zero as a chain.

Let \(k\) be the full number field of constants, so that \(B/k\)
is regular. In compatible algebraic closures let \(B_{(v)}=B k_{(v)}\),
where \(k_{(v)}\) is a henselization at a finite place and an algebraic
real closure or algebraically closed archimedean extension at infinity.
With \(T(B)\) as in \S\ref{s1}, let
\[
 T_0(B)=\ker\big(T(B)\to\textstyle\bigoplus_{v\mid\infty} T(B_{(v)})\big).
\]
\begin{proposition}[The global cycle group]\label{glob}
There is a transfer-compatible isomorphism
\begin{equation}\label{e9}
T_0(B)\simeq Z_d C_*(B;A)
\end{equation}
where cycles in degree zero are reduced. \end{proposition}
\begin{proof}
For \(d=0\) the augmentation sums the finite local invariants, giving
the assertion by Brauer reciprocity. For \(d>0\) we first identify
the chains on which to sum the boundaries.

\subsection{The horizontal equation}\label{s6.1}

Let \(C^{\mathrm{hor}}\) denote the horizontal subcomplex, with its
augmentation. For the tests in \S\ref{s6.2} we must display any finite
collection of horizontal cells, after subdivision, on a smooth projective
\(k\)-model of \(B\) with strict normal crossings boundary. A cell may
first be given on a singular quotient where the branch parameters
of \S\ref{s2.2} need not exist.

Products of translates give functions on the quotient whose orders
recover the missing branch coordinates. Let \(Y\) be the generic fibre of a common upper model
as in \S\ref{s2.1}, with function field \(M\), group \(G=\Gal(M/B)\)
and quotient \(\pi\colon Y\to Q=Y/G\). At the generic point \(y\)
of an \(r\)-fold boundary intersection let \(t_1,\ldots,t_r\) be
the branch parameters and \(x=\pi(y)\). The reduced sum of the
divisors of each incident colour \(i\) is an invariant Cartier
divisor. Its ideal on the semilocal ring at the finite fibre over
\(x\) has a generator \(a_i\), since invertible modules over semilocal
rings are free. Hence
\[
       f_i=\prod_{g\in G}g(a_i)\in B^\times,\qquad
       \pi^* f_i=\varepsilon_i t_i^{|G|}
       \quad\text{in }\mathcal O_{Y,y},\quad
       \varepsilon_i\in\mathcal O_{Y,y}^{\times}.
\]
Indeed every translate generates the same ideal, and only one branch
of that colour passes through \(y\). The product is regular near \(x\)
on the quotient by invariance and finiteness of \(\pi\).

On a projective resolution \(W\) of \(Q\) in characteristic zero
we include in the strict normal crossings boundary both the inverse
boundary and the supports of the divisors of the \(f_i\) for all
strata in use. Let \(w\) be the centre on \(W\) of the restriction
to \(B\) of a positive independent weight at \(y\).
The \(r\) values of the \(f_i\) are rationally independent. At \(w\)
each \(f_i\) is a monomial in the boundary equations times a unit,
so at least \(r\) branches pass through \(w\). On the other hand
\(\overline{\{w\}}\) dominates \(\overline{\{x\}}\), and finiteness
of \(\pi\) gives \(\operatorname{codim}_Q x=r\). Thus
\[
 r\le \#\{\text{branches at }w\}
   \le \operatorname{codim}_W w\le r.
\]
Hence \(w\) is the generic point of an \(r\)-fold stratum. The order
matrix of the \(f_i\) there has rank \(r\), so the branch parameters
at \(w\) have independent values. The unique minimum argument of
\S\ref{s2.2} identifies the restricted valuation with the monomial
valuation in those parameters.

An equivariant resolution of the graph closure of
\(Y\dashrightarrow W\) with both inverse boundaries subdivides the
old cones of \(Y\) by \S\ref{s2.2}. On each full piece a single
independent interior weight identifies the image of the generic
stratum on \(W\) by the preceding argument. Pullback of its parameters
gives a single full-rank order matrix on the piece, since the orders
along its branches are fixed. This describes restriction for all
independent interior weights and hence on the closed real piece by
continuity. Applying the same construction to the faces and refining
the finitely many rational images on \(W\) as in \S\ref{s2.2} gives
a common subdivision. Conjugacy of prolongations identifies precisely
the \(G\)-orbits, so no piece is counted twice on passing to the
quotient. Conversely a smooth pair for \(B\) is read on an upper
model by \S\ref{s2.1} and the refinement argument of \S\ref{s2.2}.

\paragraph{The relative summands.}
Modulo horizontals, the absolute complex is the direct sum of the
relative local complexes at the finite places. The key to this
description is uniqueness of prolongation from \(B\) to \(B k_{(v)}\)
for a valuation nontrivial at \(v\) with the chosen place. Indeed,
\(k_{(v)}\) embeds as a valued field into the henselization of the
valued \(B\), giving existence by linear disjointness. By conjugacy
any other prolongation embeds over \(B\) in an algebraic closure with
the chosen valuation. Its embedding on \(k_{(v)}\) is the same by
uniqueness of a valued map from the henselization.

In the reverse direction a finite diagram over the henselization descends to a finite
pointed étale neighbourhood of the place, after shrinking. This uses finite presentation for
the models, the charts, the stratum incidences and the field maps. Residue fields at the
chosen base point stay unchanged. On a simultaneous global model
of the normal closure over \(B\) as in \S\ref{s2}, the prolongation
and centre calculation of \S\ref{s2.2} identifies the descended
cells after subdivision. Other places over \(v\) are related by
conjugacy when the full Galois model is used, and the local subgroup is the decomposition
group of the chosen constant place. Thus there is no summation over copies of one
prolongation.

For the horizontal face of a local top simplex, one restricts its horizontal valuation to
\(B\), with the orientation sign. This can identify several faces, including distinct places
over one horizontal point.

Consequently an element of the sum of local groups \eqref{e7} is an absolute cycle precisely
when the sum of its horizontal boundaries is zero \emph{as a chain}. These boundaries have
degree \(d-1\), and there are no horizontal \(d\)-chains.

\subsection{Arithmetic realization}\label{s6.2}

Jannsen's theorem \cite[Theorem~2.10]{Jannsen} for \(A(d+1)\)
embeds \(T(B)\) in the sum of the local groups over all places.
To identify the image, we use the edge maps of
\cite[Proposition~1.2]{Jannsen}, which identify the cokernel with
that of
\[
 H^2(k,V)\to\bigoplus_v H^2(k_{(v)},V),
 \qquad V=H^d(B\bar k,A(d+1)).
\]
Real places are included, so we can set the infinite entries equal
to zero without assuming \(\mathrm{cd}_2(k)=2\) for a real number field.

Degree-two Poitou--Tate duality \cite{NSW} tests membership in this
image by the pairing with
\begin{equation}\label{e10}
\operatorname{Hom}_{G_k}(V,A(1)).
\end{equation}
Indeed, the direct limit over finite submodules corresponds on the
dual side to the inverse limit of their finite invariant character
groups. For the finite local components the edge map on an affine
open is the Hochschild--Serre identification in top degree by affine
vanishing and local
dimension two. Geometric duality identifies the dual test at each smooth affine \(U\) over
\(k\) with
\[
          H_c^d(U_{\bar k},R)^{G_k}.
\]
Here \(V\) is the direct limit over these opens. The twists cancel in the geometric pairing
into \(A(1)\). The pairing at each finite place is precisely the compact pairing of
\S\ref{s4.2} by the compatibility of trace, geometric duality and local duality.

\paragraph{The invariant lattice.}
Taking invariants after reduction can lose precisely the information
needed for \eqref{e10}. For instance, under a cyclic permutation of
\(\ell\) letters the vector
\[
                     (0,1,\ldots,\ell-1)
\]
represents a nonzero invariant class modulo the diagonal over
\(\F_\ell\), yet has no invariant representative. Even an invariant
lift of the class in the quotient over \(\Z/\ell^2\) would force a
common successive difference \(a\equiv1\bmod\ell\) satisfying
\(\ell a=0\bmod\ell^2\).

We therefore work over \(R\). On a smooth proper compactification
with strict boundary \(D\), the augmented horizontal cochains have
the ambient component in degree zero and an intersection of \(r\)
components in degree \(r\). We map constants into the proper
alternating complex. After adding a sufficiently ample smooth
transverse section \(H\), this map identifies the arithmetic
degree-\(d\) cohomology of these cochains with the invariant lattice
above.

Over \(\bar k\) we first pair each old intersection \(W\) with its cut
by \(H\). Relative
cohomology vanishes below \(\dim W\) by affine vanishing and duality. The constant parts
survive only on points and on the curve diagonal cokernels. As in \S\ref{s3.1} this gives
injection modulo \(\ell\), hence saturation of the free geometric incidence group.

Rationally its image is the weight-zero part, by the proper horizontal resolution and purity
at a good finite place of residue characteristic different from \(\ell\). In detail the row
of constants has weight zero, all other rows have strictly positive weights, and
differentials after the incidence differential change weights. Thus all invariants belong to
the incidence image.

The passage to arithmetic cochains is integral. Filtering the
geometric incidence calculation by the number of old components
gives a permutation sublattice on the old points and a quotient
formed by the curve diagonal cokernels. The latter has a presentation
\(0\to P\to P'\to P'/P\to0\) by permutation lattices, with diagonal
first map. For the finite group \(\Gamma\) acting on these data,
Shapiro gives \(H^1(\Gamma,P)=0\). Thus an invariant in the quotient
lifts to an invariant top cochain. The remaining difference lies
in the invariant old point terms. The same filtration gives
injectivity, since the invariant diagonals are the arithmetic
diagonals. No point of degree prime to \(\ell\) on a number-field
curve is required.

Resolution and Bertini make the opens obtained by adding a transverse
section cofinal. Under shrinking, extension by zero forgets the
additional boundary terms. On a dominating resolution we assign to
each inverse component a containing component as in \S\ref{s4.2}.
On the dual side this recovers the old chains from their subdivided
top cycles. Every rational horizontal subdivision can be displayed
by proper modifications as in \S\ref{s2.2}.

It follows that \eqref{e10} acts on finite horizontal top cycles by
ordinary cochain evaluation. To see that the tests separate them,
let a nonzero \(A\)-cycle be displayed on a smooth projective model
of \(B\) as in \S\ref{s6.1}. After adding one transverse section, the
indicator of an oriented top piece with nonzero coefficient pairs
to that coefficient. Under refinement an old coefficient can still
be read on a single piece, with the subdivision sign. Hence the
inclusion of integral top cycles by subdivision and extension by
zero has primitive image. On pairs with the extra section these
free cycle lattices are dual to the top cohomology lattices, so
the transition maps on the latter are surjective.

The preimages of our test at each finer level are thus nonempty
compact sets. Any finite list of compatibility conditions can be
met by lifting once to a common refinement and projecting back.
Compactness gives a compatible test in \eqref{e10}.

\paragraph{The boundary pairing.}
For a finite tuple of local cycles \(z_v\) and a test \(\varphi\)
in \eqref{e10} the pairing, with the common incidence sign, is
\[
   \sum_{v\nmid\infty}\langle\varphi_v,z_v\rangle_v
    =\left\langle\varphi,\sum_{v\nmid\infty}
                            \partial_{\mathrm{hor}} z_v\right\rangle .
\]
Here the horizontal faces are restricted to \(B\) and the vertical
vertex comes first. Indeed the connecting map of
\((\Delta(Y+D),\Delta(D))\) sends a horizontal cochain to the
differential of its extension by zero. Its value on a top cell is
the signed value on the horizontal facet, or zero if there is none.

This formula follows also by resolving the ambient term and each horizontal intersection by
its vertical components, since a constant restricts to one on every vertical component, with
the new vertical vertex placed first. On generic cohomology it is pullback of the horizontal
constant cochain, by proper base change on the horizontal intersections. With the same
incidence ordering it has a single common sign at every place.

The horizontal facets must be compared on a common subdivision
before their coefficients are added. Otherwise two facets defining
the same valuation may be recorded on different pieces. For the
rational relative presentations of \S\ref{s4.2} we therefore display
the restrictions of all horizontal facets on one smooth projective
model of \(B\) by \S\ref{s6.1}, before reduction modulo \(R\).
The finite data over each henselization descend to a pointed
neighbourhood as above. To evaluate a given test we may shrink
the global open further, resolve the boundary and add a transverse
section, since subdivision preserves the displayed facets.

At each place a common upper model dominates the local presentations
and this last generic compactification, with all inverse boundaries
included. The selected copies on the cuts of \S\ref{s4.3} have the
same transfers as the original presentations.
On a lifted horizontal facet the map of horizontal incidence
complexes now agrees, up to the homotopy of \S\ref{s4.2}, with the
displayed subdivision map. Indeed the image valuation is monomial
in the displayed parameters, and their orders on the lifted cone
give its restriction matrix. The horizontal boundary of each
rational relative cycle is an augmented cycle, so the homotopy
does not change the pairing. Thus pulling a test to the cut and
using the connecting map above evaluates it on the signed sum of
the restricted facets, with no residue degree. Extension by zero
from smaller opens gives the same pairing by \S\ref{s4.2}.

The tests \eqref{e10} vanish exactly on tuples with zero horizontal boundary. Jannsen's
theorem then gives \eqref{e9}. The description commutes with corestriction by separable base
change, summing over the local factors. For cyclic \(L/B\), restriction on the finite places
is the rule of \S\ref{s5.1}, including the split algebra case. Injectivity over \(L\) and
vanishing of the infinite restrictions show that
\begin{equation}\label{e11}
\ker(T_0(B)\longrightarrow T_0(L))= Z_d C_*^*(B;\lambda).
\end{equation}
Here and below this equation uses the identification \eqref{e9}.
\end{proof}

\section{Auxiliary fields with prescribed decomposition groups}\label{s7}

For the decomposition in \S\ref{s1} we need fields whose transfers
become point norms upon multiplication by the \(\ell\)-part of \(c\).
Let \(X\) be as in Theorem~\ref{main}, with a coherent Euler
characteristic \(c\ne0\), and let \(a=v_\ell(c)\), \(s=\ell^a\).
A finite extension \(E/B\) is \emph{good} if \(X\) has a point over
some finite \(E'/E\) with \(v_\ell([E':E])\le a\). For such \(E\)
we have
\begin{equation}\label{e12}
sN_{E/B}K_j(E)_{(\ell)}
                  \subset N_j(X/B)_{(\ell)}.
\end{equation}
Indeed, if \([E':E]=\ell^b u\) with \(\ell\nmid u\), restriction
to \(E'\) followed by norm multiplies by \(\ell^b u\), and
\(\ell^{a-b}/u\) belongs to \(\Z_{(\ell)}\).
Goodness persists under finite extension \(D/E\). If the local
Artin factors of \(E'\otimes_E D\) have lengths \(r_i\) and residue
fields \(D_i\), then
\[
                      [E':E]=\sum_i r_i[D_i:D].
\]
Each \(D_i\) has an \(X\)-point, and at least one degree has
\(\ell\)-valuation at most \(a\).

The additional requirement on \(E\) depends on the dimension of the
cell. Let \(L/B\) be cyclic of prime degree \(\ell\), and \(v\) an
independent ordered weight in a nonsplit cell of \S\ref{s2}, excluding
purely horizontal cells locally. A prolongation to an algebraic
closure \(\Omega\) determines a decomposition group
\(\mathcal D\subset G_B\).

\begin{proposition}[Point selection]\label{selection} On a top cell some good
\(E\subset\Omega\) has \(\mathcal D\cap G_E\) surjecting on \(\operatorname{Gal}(L/B)\). On
a lower cell, given any finite Galois \(N/B\) containing \(L\), one can require that
\(\mathcal D\cap G_E\) have the full image of \(\mathcal D\) on \(N\). Globally, with no
valuation, there is a good field disjoint from the prescribed \(N\).
\end{proposition}

The point-degree bound can be proved independently of the prescribed
Galois image. In the valued cases we first obtain it over a henselian
field and then realize such a field as the fixed field of a subgroup
of \(\mathcal D\) with the required image.

{\samepage
\begin{claim}[Point degrees over a henselian field]\label{point-degree}
Let \(M/B\) be henselian with nonzero divisible value group and
perfect residue field \(u\) which is either pseudo-algebraically
closed (PAC) or algebraic over a finite field. Suppose every finite
extension of \(M\) is unramified, in the sense that the separable
residue degree accounts for its entire degree. Then \(X_M\) has a
point over a finite extension of degree of \(\ell\)-valuation at
most \(a\).
\end{claim}
}

This bound is a special case of Gambardella and Kartas
\cite[Theorem~4.5]{GK}. Indeed \(M\) is tame, and the index divisibility
proved below for \(u\) holds over each of its finite extensions, giving
strong \(C_1^0\). If the gcd of the point degrees divides \(c\), some
degree has \(\ell\)-valuation at most \(a\). We give a direct proof
using compatible centres on projective models.

\begin{proof}
Over the fixed field of an \(\ell\)-Sylow subgroup of \(G_M\), the
hypotheses persist by the unramified correspondence and stability of
PAC under algebraic extension. A defining monic irreducible polynomial
and the point coordinates descend to a finite stage of degree prime
to \(\ell\). Thus we may suppose \(G_M\) pro-\(\ell\).

The support filtration of coherent \(G_0\) and base change give an
integral closed subscheme \(Z\subset X_M\) with
\(\ell^{a+1}\nmid\chi(\mathcal O_Z)\). For \(Z\) of least such
dimension this nondivisibility persists on every integral projective
birational modification over \(Z\),
since the alternating direct image differs from \(\mathcal O_Z\) by
a class supported in smaller dimension.

By Chow's lemma we may use projective models of this kind. We consider
their projective closures over the valuation ring in all embeddings,
including graphs of rational functions. The special and generic
fibres have the same Euler characteristic because contraction of
homogeneous ideals gives finite torsion-free, hence free, graded
pieces and thus the same Hilbert polynomial. Common graphs with
product embeddings dominate any finite list.

Over \(u\) the index divides every coherent Euler characteristic.
Indeed, the normalization of an integral closed subscheme is
geometrically integral over its full constants and has index one
over them by PAC or Lang--Weil \cite{LW}
(descend to a finite stage and use every sufficiently large degree). Over \(u\) its Euler
characteristic is a multiple of that constant degree. The error of normalization has smaller
support, which proves the assertion by induction. Since all finite degrees are powers of
\(\ell\), every special fibre just constructed has a point of degree at most \(s\).

We need one extension \(b/u\) of degree at most \(s\) working for
all these fibres. If the residue group is procyclic pro-\(\ell\),
the largest allowed extension suffices.

In the PAC case the closed subgroups of \(G_u\) of index at most
\(s\) form a compact space via their images in finite quotients,
since \(s+1\) distinct cosets would be separated at a finite level.
The point condition is closed. Removing intersections of components
and iterating on the remainder stratifies the geometric reduction
into finitely many disjoint geometrically integral locally closed
pieces permuted by Galois. By PAC the subgroup's fixed field has a
point precisely when the subgroup stabilizes one piece. Common
domination gives the finite intersection property.

The elementary diagram of \(b\), together with projective coordinates
on the fibres and all projection equations, is finitely satisfiable
over \(b\) by common domination. Compactness therefore gives compatible
points over an elementary extension \(b^*\). The local rings at their
images form a directed union in \(M(Z)\) which is a valuation ring,
since the graphs to \(\mathbf P^1\) put each nonzero function or
its inverse in the union. This ring extends the given valuation ring
and has residue field \(u'\subset b^*\).

For \(F_0=M(Z)\) with this valuation, the henselization \(F_0^h\)
still has residue field \(u'\). Let \(M_b/M\) be the unramified
lift of \(b/u\). The finite étale algebra over the
valuation ring defining this lift remains finite étale over the
valuation ring of \(F_0^h\). Its special fibre is \(u'\otimes_u b\).
The two embeddings into \(b^*\) select the field quotient \(u'b\)
of this tensor product by multiplication. {\samepage By henselianity the
corresponding factor of
\[
                       F_0^h\otimes_M M_b
\]
is an unramified field extension of \(F_0^h\) with residue field
\(u'b\).} In this factor let \(D=F_0M_b\) with the induced valuation
\(v\). Its residue field \(Dv\) lies in \(u'b\) and contains both
\(u'\) and \(b\), so \(Dv=u'b\).

Kuhlmann's existential principle \cite[Theorem~1.4]{Kuh} applies
to an arbitrary valued extension of a tame base. Here \(M_b\) is
tame since all its finite extensions are unramified. Its nonzero
divisible value group is existentially closed in \(vD\), since
it embeds elementarily in the divisible hull of \(vD\) by quantifier
elimination for nontrivial divisible ordered abelian groups.
Its residue field \(b\) is
existentially closed in \(Dv\), since any existential formula over
\(b\) true in \(u'b\) holds in \(b^*\) and hence in \(b\) by
elementarity. Thus \(M_b\) is existentially closed in \(D\).
An affine chart of \(X_{M_b}\) containing the image of the generic
point of \(Z\) over \(D\) has defining equations soluble over \(D\),
hence over \(M_b\). This gives the required point since
\([M_b:M]=[b:u]\le s\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{selection}]
We seek a closed subgroup \(J\subset\mathcal D\) with the prescribed
finite image on which reduction is injective. Its fixed field will
then have the unramified extensions required in Claim~\ref{point-degree}.
The residue field \(U\) of \(v\) is finite on a top cell. On lower
vertical cells it is finitely generated of positive transcendence
degree over a finite field, and on global horizontal cells it is
finitely generated over a number field. These descriptions hold on
the chosen model and pass through finite extensions in either
direction. Reduction \(\mathcal D\to G_U\) is an open surjection.

On a lower cell \(U\) is countable Hilbertian. Within their prescribed
open cosets we can vary lifts of a generating tuple of the given
finite image of \(\mathcal D\) so that their reductions freely generate
a free profinite group and have PAC common fixed field in \(U^s\).
Indeed, for each finite separable subextension and each geometrically
integral affine variety over it, we require that the tuple either
fail to fix the subextension or fix a common separable point. These
conditions are open dense by a separating projection on a smooth
open and Hilbert specialization disjoint from a given finite
prescription.

For freeness we require every finite marked quotient of the free
group on the tuple. An embedding of the finite group in a symmetric
group and a disjoint Hilbert specialization of an independent generic
symmetric extension allow arbitrary prescribed restrictions of the
tuple to that extension. Baire's theorem applies to these countably
many open dense conditions \cite[Ch.~18]{FJ}. The closed subgroup
\(J\) generated by the lifts maps injectively under reduction by
freeness.

On a top cell only the image on \(L\) matters. Since \(U\) is finite,
openness gives a lift of a generator on \(L\) with nonzero
\(\Z_\ell\)-coordinate on reduction. Its pro-\(\ell\) part generates
a closed subgroup \(J\) on which reduction is again injective.

The field \(M=\Omega^J\) is henselian, since \(J\subset\mathcal D\), and has trivial
absolute inertia by injectivity. All finite extensions are unramified, the value group is
divisible by adjoining roots, and the residue is perfect, since a missing purely inseparable
root of a residue unit would occur in a separable residue extension. By unramified lifting
it is the perfection of the fixed field of the reduction of \(J\) in \(U^s\).

Claim~\ref{point-degree} now supplies the point over an extension of
\(M\). Its defining polynomial and coordinates descend to a finite
\(E/B\) inside \(M\). The bound descends with them, since the Sylow
reduction was confined to the proof of the claim. Moreover \(J\subset
G_E\), so the prescribed image is retained.

Finally, without a valuation we carry out the free tuple construction
directly in \(G_B\) over the countable Hilbertian field \(B\), prescribing
the full image on \(N\). The index argument over the resulting perfect
PAC field gives a good field by descent, disjoint from \(N\) by the
prescribed image.
\end{proof}

\section{Lifting cycles on ordered tuples of fields}\label{s8}

Proposition~\ref{selection} lifts each top simplex separately.
Adjacent simplices may lift to different fields, so their common
face need no longer cancel. A correction on pairs of lifts may in
turn leave a discrepancy on triples. We resolve these discrepancies
on ordered tuples, allowing repetitions.

\begin{proposition}[Lifting nonsplit cycles]\label{lifting}
With the notation of \S\ref{s7} we have
\begin{equation}\label{e13}
Z_d C_*^*(B;\lambda)=
 \sum_{\substack{E\ {\mathrm{good}}\\ E\cap L=B}}
        (q_E)_* Z_d C_*^*(E;\lambda),
\end{equation}
where \(q_E\) restricts valuations. In the global case use reduced cycles in degree zero.
The same \(a=v_\ell(c)\) is used for every summand.
\end{proposition}

\begin{proof}
In dimension two a choice of lifts of the faces of a cycle \(z\)
gives a chain \(x_0\) whose edges need no longer cancel. Let
\(\partial\) be the incidence boundary and \(\delta\) the alternating
sum of the maps forgetting one entry of a tuple, with projection
to the base on single lifts. We seek \(x_1\) on pairs and \(x_2\)
on triples that complete the following diagram.
\[
\begin{array}{r@{\qquad}ccccccl}
 &\text{base}&&\text{single lifts}&&\text{pairs}&&\text{triples}\\[2pt]
 \text{faces} & z &\xleftarrow{\delta}& x_0\\
             &&&\downarrow\partial\\
 \text{edges} &&&\partial x_0&\xleftarrow{\delta}&x_1\\
             &&&&&\downarrow\partial\\
 \text{vertices} &&&&&\partial x_1&\xleftarrow{\delta}&x_2
\end{array}
\]
The pairs account for the unpaired edges in \(\partial x_0\), and
the triples for the vertices left over in \(\partial x_1\). We can
then work back up the diagram. After making \(x_2\) reduced in the
global case, Lemma~\ref{fill} gives
\[
       x_2=\partial b_2,\qquad x_1-\delta b_2=\partial b_1 .
\]
Indeed, \(\partial(x_1-\delta b_2)=\delta x_2-\delta\partial b_2=0\).
Consequently \(\widetilde x_0=x_0-\delta b_1\) satisfies
\[
          \partial\widetilde x_0=0,\qquad
          \delta\widetilde x_0=z .
\]
Only the first lift requires a choice on a top cell. For the two
remaining arrows we need exactness on edges and vertices.

In general let \(D_{-1,j}=C_j^*(B;\lambda)\). For \(i\ge0\),
\(D_{i,j}\) is the direct sum of the nonsplit \(j\)-chain groups
over the field factors of \(E_0\otimes_B\cdots\otimes_B E_i\),
as \((E_0,\ldots,E_i)\) runs through ordered tuples of good fields.
Factors containing \(L\) contribute zero. Globally we also include
the augmentation row \(j=-1\), with one copy of \(\lambda\) for each
field factor disjoint from \(L\). Deleting an entry induces
pushforward, and the alternating sum \(\delta\) starts with a plus
sign. Composition of field embeddings and oriented subdivisions gives
\[
 \delta^2=\partial^2=0,\qquad \delta\partial=\partial\delta ,
\]
including the augmentation.

\paragraph{Surjectivity at the top and exactness below.}
We shall prove that \(D_{0,d}\to D_{-1,d}\) is surjective and that
every row below \(d\) is exact. At an independent ordered weight the
sheets of a tuple correspond, by Galois theory of valued extensions,
to \(\mathcal D\)-orbits of tuples of embeddings. A sheet is nonsplit
precisely when the stabilizer of a representative maps onto
\(\Gal(L/B)\), a condition preserved under deletion. On a top cell
a single nonsplit lift of the empty tuple suffices, and this is what
Proposition~\ref{selection} supplies.

On a lower cell we must lift relations among the sheets. Two
nonsplit sheets can form a split pair. For example, let
\(G=\F_\ell^2\) act on \(G/H_1\) and \(G/H_2\), where
\[
            H_1=\langle(1,0)\rangle,\qquad
            H_2=\langle(1,1)\rangle .
\]
The first coordinate maps each stabilizer onto the cyclic quotient
\(\F_\ell\). The pair \((H_1,H_2)\) has trivial stabilizer
\(H_1\cap H_2\).

Consider a finite family of nonsplit tuple orbits closed under deletion,
including the empty tuple. Let \(N/B\) be a finite Galois extension
containing \(L\) and the normal closures of all fields in this family.
Proposition~\ref{selection} gives an embedding \(e\) of a good field
whose stabilizer in \(\mathcal D\) has the full image of \(\mathcal D\)
on \(N\). For this family we can define an insertion
\[
                         J[t]=[(e,t)]
\]
with values in the enlarged family. Indeed, if \(t'=gt\) with
\(g\in\mathcal D\), an element fixing \(e\) with the same action as
\(g\) on \(N\) still sends \(t\) to \(t'\). Similarly, an element
fixing \(t\) and inducing a generator on \(L\) can be replaced by one
fixing both \(e\) and \(t\). Thus \(J[t]\) is independent of the
representative and the new sheet is nonsplit.

Deleting the new entry recovers \(t\). The terms deleting an old
entry cancel in pairs, giving \((\delta J+J\delta)[t]=[t]\) for
every tuple in the original family, including the empty tuple.
On the global augmentation row the disjointness assertion of
Proposition~\ref{selection} gives the same argument with \(G_B\)
in place of \(\mathcal D\).

It remains to pass from a single ordering to finite chains. In a
common subdivision of the input and its faces as in \S\ref{s2.2},
each open \(j\)-simplex has its own \(j+1\) parameters after regular
subdivision. The space of total orders on the exponent lattice positive on the basis
is compact since the sign, addition and trichotomy conditions are closed in a product of
two-point spaces indexed by the nonzero vectors. Each finite consistent list of strict
comparisons is realized by independent positive real weights, by separating the pointed
rational cone and perturbing.

For a given order we enlarge the normal diagram to contain \(N\)
and the normal closure of the new good field, taking \(N=L\) in
the top row. We mark the chosen prolongation, its open simplex
\(\sigma\) on the upper model and the chosen embedding \(e\).
By \S\ref{s2.2} the inverse order matrix gives the weights on
\(\sigma\) in the divisible hull of the value group. Positivity
of these weights and the chamber inequalities impose finitely
many strict comparisons, since independence excludes every
nontrivial wall. Clearing denominators expresses these comparisons
as signs on the old exponent lattice. For every order with these
signs the same matrix gives a prolongation in \(\sigma\).

An automorphism fixing this prolongation preserves its centre,
hence \(\sigma\). Conversely, the stabilizer of \(\sigma\) fixes
each branch ideal, since the colours are distinct, and so fixes
the monomial valuation. By conjugacy of prolongations above the
upper field this stabilizer is exactly the image of the decomposition
group in the enlarged finite group. Its action on the embeddings
and on \(L\) is therefore constant throughout the chamber, as is
the image on \(N\) of the subgroup fixing \(e\). A different choice
of prolongation conjugates the entire marked diagram. Thus the same
insertion on orbits works throughout this neighbourhood in a lower
row, and in the top row the chosen lift remains nonsplit.

A finite subcover gives a common subdivision with a choice on each
full chamber. With all sheets oriented from the base, the row
identities hold on \(j\)-chains modulo subdivision, since the walls
have smaller dimension. For a \(\delta\)-cycle \(x\) in a lower row
we can take the family generated by its finite support under deletion.
Then \(x=\delta Jx\), even though the choice of insertion depends on
the chamber and on this family.

\paragraph{Correction of the boundaries.}
Given a top cycle \(z\), we have a lift \(x_0\in D_{0,d}\) with
\(\delta x_0=z\). Since \(\delta\partial x_0=\partial z=0\),
exactness in the lower rows gives successive lifts
\[
     x_{i+1}\in D_{i+1,d-i-1},\qquad
     \delta x_{i+1}=\partial x_i\quad(0\le i<d).
\]
At each subsequent step the required relation is
\(\delta\partial x_i=\partial^2 x_{i-1}=0\).

Locally \(x_d\) is already a cycle, and we set \(\widetilde x_d=x_d\).
Globally its augmentation \(\epsilon x_d\) is a \(\delta\)-cycle,
even when \(d=0\) since \(z\) is reduced. Hence
\(\epsilon x_d=\delta u\) in the augmentation row. By nonemptiness
in Lemma~\ref{fill} there is a chain of vertices \(v\) with
\(\epsilon v=u\). Then \(\widetilde x_d=x_d-\delta v\) is reduced
and has the same horizontal image as \(x_d\). For \(d=0\) this
already gives the desired lift.

We now descend from \(i=d\) to \(1\). At each step
\(\widetilde x_i\) is a cycle of degree \(d-i<d\) with
\(\delta\widetilde x_i=\delta x_i\). By Lemma~\ref{fill} it is
of the form \(\partial b_i\). The correction
\(\widetilde x_{i-1}=x_{i-1}-\delta b_i\) satisfies
\[
 \partial\widetilde x_{i-1}
    =\delta x_i-\delta\widetilde x_i=0,\qquad
 \delta\widetilde x_{i-1}=\delta x_{i-1}.
\]
Thus \(\widetilde x_0\) is a cycle over the good fields with
image \(z\), as required in \eqref{e13}.
\end{proof}

\section{Cyclic descent and integral norms}\label{s9}

To return from cycles to Milnor groups we identify a cyclic norm
cokernel with a restriction kernel. The integral cokernel is essential
here, since we want to descend the precise power of \(\ell\) in the
Euler characteristic.

\begin{lemma}[The cyclic norm cokernel]\label{cyclic}
For \(j\ge1\), a field \(B\) in which \(\ell\) is invertible, and a
cyclic extension \(L/B\) of prime degree \(\ell\) with specified
generator, there is a natural isomorphism
\begin{equation}\label{e14}
K_j(B)/N_{L/B}K_j(L)
   \ \simeq\ \ker\big[H^{j+1}(B,A(j))\to H^{j+1}(L,A(j))\big].
\end{equation}
\end{lemma}
\begin{proof}
To see why the cokernel here is integral, put
\(\mathcal Z=\mathbf Z_{(\ell)}(j)_{\et}\). Over a field \(D\) in which
\(\ell\) is invertible the comparison with transfers gives
\[
 H^r(D,\mathcal Z)=
 \begin{cases}
 K_j(D)_{(\ell)} & r=j,\\
 0 & r=j+1,\\
 H^{j+1}(D,A(j)) & r=j+2.
 \end{cases}
\]
The first line follows from motivic comparison in degrees at most
\(j\) and the field description of motivic cohomology in degree \(j\)
\cite{Kahn,Voe,HW}. In positive characteristic the characteristic
prime is already inverted in \(\Z_{(\ell)}\). The last two lines
follow from the coefficient triangle
\(\mathcal Z\to\Q(j)\to A(j)\to\mathcal Z[1]\).
Rational motivic cohomology vanishes above the weight, and
\(H^j(D,A(j))=K_j(D)\otimes A\) is the image of rational symbols.

The augmentation ideal \(I\) of \(\Gamma=\langle\tau\rangle\)
occurs in the two lattice sequences
\[
 0\to I\to\mathbf Z[\Gamma]\to\mathbf Z\to0,\qquad
 0\to\mathbf Z\xrightarrow{\sum g}\mathbf Z[\Gamma]
                   \xrightarrow{\tau-1}I\to0 .
\]
After tensoring with \(\mathcal Z\), Shapiro and the middle vanishing
identify the norm cokernel via the first connecting map with
\(H^{j+1}(B,I\otimes\mathcal Z)\) and via the second with the
restriction kernel in degree \(j+2\). Since the original cokernel
is killed by \(\ell\), localization has left it unchanged. The
boundary maps commute with restriction and transfer over disjoint
finite extensions by base change and the projection formula.
\end{proof}

\paragraph{Vanishing at infinity.}
Let \(K^+(B)=\ker(\sigma\colon K_j(B)\to C(\Omega_B,\F_2))\).
We first require vanishing at \emph{every} ordering of \(B\),
so that the obstruction in \eqref{e14} belongs to \(T_0(B)\)
over number fields. At a real closure, the image of an element of
\(K^+(B)\) is divisible by two. Its obstruction there is therefore
zero for \(\ell=2\), since the cyclic norm cokernel is killed by two.
If the extension splits, the restriction kernel is already zero.

The passage from real closures to real places uses the following
detection argument. For a function field \(D\) of transcendence
degree \(d\) over a real closed field, \(\mathrm{cd}_2 D(\sqrt{-1})\le d\).
If \(\sqrt{-1}\in D\) the mod-two groups vanish above degree \(d\).
Otherwise the mod-two exact sequence of the quadratic extension
makes cup product with \((-1)\) an isomorphism above degree \(d\)
and a surjection from degree \(d\). We identify the stabilized group
with the continuous mod-two functions on the orderings.

By norm-residue and the Milnor conjecture on quadratic forms \cite{OVV}, the degree-\(m\)
group is \(I^m/I^{m+1}\) for the fundamental ideal of the Witt ring. Transition is
multiplication by two, and the function is the signature divided by \(2^m\), reduced modulo
two. A product of \(m\) sign conditions is represented by an \(m\)-fold Pfister form, and
such clopens generate by compactness.

Conversely, if a form \(\varphi\in I^m\) maps to zero, its signature
divided by \(2^{m+1}\) is a continuous integer-valued function, hence
a finite integral combination of indicators of basic sign sets.
For \(N\ge m\) sufficiently large we may pad the corresponding
Pfister forms with factors \(\langle1,1\rangle\) to obtain
\((N+1)\)-fold Pfister forms. The same linear combination then
belongs to \(I^{N+1}\) and has the signature of \(2^{N-m}\varphi\).
Pfister's local-global theorem \cite{Lam} kills the difference by
a power of two, so the class dies in the direct limit.

For \(\ell=2\), divisibility of \(H^j(D,A(j))\) identifies
\(T(D)[2]\) with \(H^{d+2}(D,\F_2)\), which is therefore detected
at the real closures. At complex places, and at all infinite places
for odd \(\ell\), the cohomological dimension bound gives vanishing
directly. Thus for \(x\in K^+(B)\) the class modulo norms
in \eqref{e14} gives a nonsplit cycle by \eqref{e8} locally and by
\eqref{e11} globally. Explicitly, writing \(T'=T\) locally and
\(T'=T_0\) globally, the correspondence is
\[
 K^+(B)\longrightarrow\ker\bigl(T'(B)\to T'(L)\bigr)
       \xrightarrow{\ \sim\ } Z_d C_*^*(B;\lambda).
\]
By \eqref{e13} the cycle is a sum of pushforwards from good fields
\(E\) disjoint from \(L\). Over each \(E\) the inverse correspondence
gives an element of the restriction kernel, hence by \eqref{e14} a
class modulo norms from \(EL\), using the generator of \(\Gal(EL/E)\)
restricting to \(\tau\). Compatibility with transfer shows that
subtracting the transfers of representatives leaves a norm from \(L\).
After localization we obtain
\begin{equation}\label{e15}
K^+(B)_{(\ell)}\ \subseteq\
 N_{L/B} K_j(L)_{(\ell)}
       + \sum_{E\ {\mathrm{good}},\,E\cap L=B}N_{E/B}K_j(E)_{(\ell)}.
\end{equation}

When \(B\) is nonreal, \(K^+(B)=K_j(B)\). At an odd prime the
localized groups agree in any case since \(2K_j(B)\subseteq K^+(B)\).
The left side of \eqref{e15} has acquired no factor of \(\ell\).

\paragraph{Keeping the multiplier fixed.}
Suppose \(B\) is nonreal and write \(Q(D)=Q_j(X_D/D)_{(\ell)}\)
for each finite extension \(D/B\). We can now descend the multiplier
of \S\ref{s1} through a cyclic extension \(L/B\) of degree \(\ell\),
\[
                       sQ(L)=0\quad\Longrightarrow\quad sQ(B)=0.
\]
Indeed, for \(x=N_{L/B}y+\sum_E N_{E/B}y_E\) as in \eqref{e15},
each \(sN_{E/B}y_E\) belongs to \(N_j(X/B)_{(\ell)}\) by \eqref{e12}.
The hypothesis \(sQ(L)=0\) gives \(sy\in N_j(X_L/L)_{(\ell)}\).
Applying transitivity to the transfers whose sum is \(sy\) gives
\(N_{L/B}(sy)\in N_j(X/B)_{(\ell)}\) as well.

In a finite Galois extension containing a point field the quotient
vanishes. Descent along a composition series of an \(\ell\)-Sylow
subgroup therefore gives \(sQ(B_0)=0\) for its fixed field \(B_0\),
since the Euler characteristic is unchanged under extension.
Restriction and norm now give \([B_0:B]sQ(B)=0\), and \([B_0:B]\)
is a unit in \(\Z_{(\ell)}\). The same argument applies to arbitrary
\(B\) at the odd primes. For nonreal \(B\), localization at every
prime gives the first assertion of Theorem~\ref{main} in characteristic
zero, the case \(c=0\) being immediate.

\subsection{The exact real correction}\label{s9.1}

It remains to pass from vanishing on \(\Omega_B\) to the condition
on \(D_X\) in Theorem~\ref{main}. For \(c\ne0\) we work at two with
\(s=2^{v_2(c)}\). Let \(G(B)\) be the subgroup of \(K_j(B)_{(2)}\)
generated by transfers from \emph{all} good fields for \(c\).
Unlike \(K^+(B)\), this subgroup depends on \(X\) and \(c\).
By \eqref{e12} we have \(sG(B)\subseteq N_j(X/B)_{(2)}\).

\paragraph{Signatures of symbols.}
The map \(\sigma:K_{d+1}(B)\to C(\Omega_B,\mathbf F_2)\) is onto. Over the real closure
\(k_r\) of any real embedding of the full number field of constants, \(K_d(Bk_r)/2\) already
surjects by the quadratic exact sequence and stabilization above, including the degree-zero
case. Orderings over this embedding lift uniquely upon adjoining \(k_r\) because the ordered
algebraic constants in a real closure are unique, and the full constants are relatively
algebraically closed. This identifies the two compact ordering spaces over the embedding.

On this part of the ordering space the prescribed function is a
finite sum of signatures of degree-\(d\) symbols. Their entries descend
to \(Bk'\) for a finite subextension \(k'/k\) of \(k_r\). By weak
approximation there is a constant of \(k'\) negative at the chosen
embedding and positive at every other real embedding. Multiplication
by its degree-one symbol isolates this embedding upon transfer to \(B\).

Indeed, at each ordering transfer sums the signatures on the real
sheets. The complex factors contribute zero modulo two by base change
and divisibility in positive degree. Summing the resulting functions
over the embeddings gives surjectivity, also over every finite extension.

\paragraph{Real sheets of point fields.}
The image of the point norms under \(\sigma\) is precisely the functions vanishing on
\(D_X=\{P:X(B_P)=\varnothing\}\). Necessity follows from the same sheet formula.

For sufficiency each real solution is defined over a finite point field in the real closure.
For any finite separable extension the real sheets can be separated over a finite clopen
partition by ordering the real roots of a primitive polynomial. The counts and signs at
indexed roots are clopen by real closed field quantifier elimination. In particular the
restriction on each sheet is a homeomorphism onto a clopen image.
Compactness partitions the support into finitely many such pieces.
On each piece we realize the required value on one sheet by signature
surjectivity upstairs and transfer it back. Since \(D_X\) is clopen,
continuous functions on it extend by zero.

For any collection of finite extensions \(E/B\), the signature
image of \(\sum_E N_{E/B}K_j(E)\) consists of all continuous
functions on \(\Omega_B\) supported in the union of the images of
\(\Omega_E\to\Omega_B\). Indeed, finitely many clopen sheet images
suffice to cover the compact support of a given function.

If \(c\) is odd the real images of good fields cover precisely the complement of \(D_X\),
since an odd-degree algebra over a real closed field has a real factor. If \(c\) is even and
\(X\ne\varnothing\), they cover the entire space. Indeed \(X\) has a point over \(B_P(i)\).
The real and imaginary parts of its coordinates in an affine chart
lie in a finite real subextension \(B'/B\) inside \(B_P\). Then
\(X(B'(i))\ne\varnothing\), so \(B'\) is good because the remaining
degree is two. The empty scheme has \(c=0\).

Consequently, for either parity of \(c\), every \(x\in K_j(B)\)
satisfying the criterion of Theorem~\ref{main} has the same signatures
as some \(g\in G(B)\). Subtracting this transfer sum gives
\(x-g\in K^+(B)_{(2)}\), with vanishing at all orderings.

\paragraph{One quadratic extension.}
For real \(B\) the choice \(L=B(\sqrt{-1})\) in \eqref{e15} gives
\[
 K^+(B)_{(2)}\subseteq N_{L/B}K_j(L)_{(2)}+G(B).
\]
Since \(L\) is nonreal with the same Euler characteristic \(c\),
the nonreal case gives \(sK_j(L)_{(2)}\subseteq N_j(X_L/L)_{(2)}\).
Transitivity for the first summand and \eqref{e12} for the second
therefore give \(sK^+(B)_{(2)}\subseteq N_j(X/B)_{(2)}\).

It follows that \(s(x-g)\) and \(sg\) both belong to the localized
point norms. As \(c/s\) is odd, this gives sufficiency at two.
Together with the odd-primary assertion it gives integral sufficiency,
since membership is detected in all prime localizations of the
quotient. Necessity follows from the real norm formula.

The kernel of the surjection \(Q_j(X/B)\to C(D_X,\F_2)\) is
therefore killed by the ideal generated by the coherent Euler
characteristics. For the unit ideal this gives \eqref{e1}, completing
the proof of Theorem~\ref{main} in characteristic zero.
\unskip\nobreak\hfill\(\square\)

\begin{remark}
For any odd coherent Euler characteristic \(c\), multiplication by
\(c\) is the canonical projection onto \(Q_j(X/B)[2]\). Indeed,
\(2c\) kills the whole quotient and \(c\) acts as the identity on
its two-torsion. Since \(c\) kills the signature kernel and acts
as the identity on the target, signatures identify this summand
with \(C(D_X,\F_2)\).
\end{remark}

\section{Positive characteristic and the change of dimension}\label{s10}

Over a global function field we take the model over its finite
constant field. Over a local field we retain the local constants.
If \(h\) is the transcendence degree over this chosen base and \(e\)
its \(p\)-rank, the three degrees we need are \(n=h+e\) for Milnor
symbols, \(n-1\) for top chains and \(h\) for compact cohomology.
\[
\begin{array}{lcccc}
\text{Base for the model}&h&e&n&\text{Chain complex}\\ \hline
\text{Finite constants of a global function field}&d+1&0&d+1&\text{augmented}\\
\text{Nonarchimedean local field}&d&1&d+1&\text{relative}
\end{array}
\]

\begin{theorem}[Finite and local constants in characteristic \(p>0\)]\label{charp} Let \(k\)
be finite or a nonarchimedean local field of characteristic \(p\). Put \(e=0\) or \(1\),
respectively. Let \(B\) be any finitely generated extension of transcendence degree \(h\) of
\(k\), including any further finite extension, and put \(n=h+e\ge1\). For every proper
\(B\)-scheme \(X\) and coherent \(\mathcal E\),
\begin{equation}\label{e16}
\chi(X,\mathcal E)K_n(B)\subseteq N_n(X/B).
\end{equation}
\end{theorem}

Both rows of the table give Milnor degree \(d+1\), although the
complexes have different augmentations. The main arithmetic difficulty
is at \(p\). The local field of constants is imperfect, and a comparison
with finite coefficients on the geometric special fibre alone would
leave the problem of lifting integrally. We first account for purely
inseparable maps, which occur already in the choice of models.

\subsection{Purely inseparable maps}\label{s10.1}

The \(p\)-rank of \(B\) is \(n\). This holds for a rational function field by a \(p\)-basis,
and is unchanged under finite extensions by computing the degree over the smaller field of
\(p\)-th powers in two ways. Over the full constants our field is separably generated. For
local constants a uniformizer cannot become a \(p\)-th power, since the root would be
algebraic over the constants. Thus a \(p\)-basis of the constants stays independent, the
separability criterion. This applies to all upper fields after taking full constants.

In top degree the norm for any finite purely inseparable extension
\(D/B\) is an isomorphism. Gambardella and Shaw
\cite[Lemma~A.5]{GS} prove surjectivity in every degree at least the
\(p\)-rank. For a direct proof of both assertions in degree \(n\),
let \(P=B^{1/p^r}\) and let \(\rho:K_n(P)\to K_n(B)\) be induced by
the \(p^r\)-power isomorphism. Multilinearity of symbols and the degree
formula give respectively
\[
 \res_{P/B}\rho=p^{rn}\operatorname{id}_{K_n(P)},\qquad
 N_{P/B}\res_{P/B}=p^{rn}\operatorname{id}_{K_n(B)}.
\]
Composing the first equality with \(N_{P/B}\) gives
\(p^{rn}N_{P/B}=p^{rn}\rho\). We can cancel \(p^{rn}\) by Izhboldin's
no-\(p\)-torsion theorem \cite{Izh}, also \cite[III, Theorem~7.8]{Weibel}.

For \(r\) large enough that \(D\subseteq P\), transitivity now gives
surjectivity for \(D/B\). The same argument starting from \(D\) gives
surjectivity for \(P/D\), hence injectivity for \(D/B\). The Mackey
formula gives compatibility with separable base change. In particular
the norm is an isomorphism on the corresponding modules modulo every
\(p^b\) over the separable closures.

This is why the degree condition in \S\ref{s7} can be imposed on
the separable part alone. We call a finite \emph{separable} extension
\(E/B\) good if there are a finite separable extension \(E'/E\)
with \(v_\ell([E':E])\le a\) and a finite purely inseparable extension
\(D/E'\) with \(X(D)\ne\varnothing\). Indeed,
\[
 N_{D/E}K_n(D)=N_{E'/E}K_n(E')\supseteq [E':E]K_n(E).
\]
After localization at \(\ell\) and transfer to \(B\) this gives
\eqref{e12} with \(j=n\) and the same \(s\), even for \(\ell=p\).

In the algebraic closure the fixed field of \(J\) is perfect with the
same absolute group. A finite defining field inside it may contain
purely inseparable data. We may replace it by its maximal separable
subfield and move all purely inseparable steps to the end, because
finite separable extensions descend uniquely through purely inseparable
extensions with their degrees unchanged. The same argument works
without a valuation in the augmented case.

In the Hilbertian selection used below, all the required lower residue fields are finitely
generated over finite fields. A perfect PAC residue in the construction is obtained by
perfection, which preserves the PAC property by raising equations to a common \(p\)-power.
The rest of the bounded-degree proof, including the use of a perfect tame valued field, is
unchanged. In the final Sylow argument it suffices to take a Galois closure of the separable
part of a point field.

\subsection{Geometric conventions}\label{s10.2}

For local constants the relative complexes of \S\ref{s2} have top
degree \(h=n-1\). For finite constants the entire strict crossing
divisor on a smooth projective \(h\)-fold gives an augmented complex,
with ambient component in degree \(-1\) and reduced cycles in degree
zero. Shifting up once for the compact cohomology comparison moves
the top degree from \(n-1\) to \(h\). Over a finite field each model
may be taken over its own field of constants.

The alteration theorems of Illusie and Temkin
\cite[Exposé~X, Lemmas~2.2 and~2.5]{ILO} apply over fields and
traits respectively. A common finite layer of roots of the normal
closure of the separable diagram accommodates the inseparable fields
as well, since the \(p\)-rank is finite. All automorphisms extend
uniquely to this layer. The invariant extension in \S\ref{s2.1}
can now be purely inseparable.

Thus one obtains a field \(M\) with \(M^G/B\) purely inseparable. For a separable
intermediate \(E/B\) the subgroup fixing \(E\) has fixed field \(EM^G\), by linear
disjointness and the Galois correspondence. For an inseparable intermediate field present in
\(M\) its extra roots are already fixed by the subgroup for its separable part, so the
remaining fixed-field extension over it is purely inseparable. The further constant
alterations and normal closures in \S\ref{s2.1} have the same form.

Separable Eisenstein polynomials give the prescribed ramification,
with a nonzero linear term of sufficiently high valuation if needed.
Taking a common power identifies valuations uniquely across a purely
inseparable step, including their ordered signs. The subdivision and
orbit arguments of \S\ref{s2} thus carry over. For finite constants
horizontal barycentric blowups alone separate translates.

Over finite constants the Bertini argument of \S\ref{s4.1} gives both
the auxiliary curve and the transverse cut. Positive-dimensional
strata gain a curve factor and retain a unique connected intersection
over their old constants after the cut. An old point can give several
points, so the simultaneous selection on the quotients is still needed.

For \(h\ge2\) a further invariant section as in Lemma~\ref{fill}
cones off the lower cycles. It is connected on geometric components
of dimension at least two, including those of the ambient \(h\)-fold,
and passes through the prescribed Chebotarev point on each selected
curve. There are no other faces to consider. The single cone vertex
over the ambient component thus fills reduced cycles below \(h-1\).
For nonemptiness, a closed point with the required Frobenius exists
on a smooth free open of the cover. When \(h>1\) the exceptional
prime after blowing up this point and its translates has the same
stabilizer. When \(h=1\) the point itself gives the vertex.

Locally, the arguments of Sections~\ref{s4.1} and~\ref{s5} use only
transversality, connectedness and finite-field Chebotarev on the
special fibre. Lifting and the usual open Bertini condition over the
infinite local field give generic transversality. Thus the geometry
of \S\ref{s8} applies in both rows of the table. What remains is the
comparison of field classes with cycles.

\section{Duality on affine opens in positive characteristic}\label{s11}

To transfer a cycle functional through several fields one needs
trace pairings that agree on every arrow. We will obtain them all
from one projection of the bottom field to projective space.

For \(\ell\ne p\) let \(T(B)=H^{n+1}(B,A(n))\). At \(\ell=p\) the
corresponding group is
\[
 T(B)=\varinjlim_b H^1(B,\nu_{n,b}),\qquad
 \nu_{n,b}=W_b\Omega^n_{\log}.
\]
The transition on symbols is multiplication by \(p\) into the next length. In either case let
\[
 \mathcal M(B)=\varprojlim_U\varprojlim_b H_c^h(U,\mathbf Z/\ell^b)
\]
over the nonempty smooth affine opens over the full constants, with
extension by zero on the \emph{arithmetic} groups. We denote the inner
limit for a single open by \(M(U)\), reserving \(\mathcal M(B)\)
for the limit over opens. The dual \((-)^\vee\) consists of continuous
characters into the discrete group \(A\). A cofinal system of opens
suffices. Compact supports mean extension by zero in a proper
compactification. Viewing a variety over a smaller field of constants
of finite index leaves arithmetic compact cohomology unchanged, since
the structure morphism changes by a finite map. This applies to both
finite and local constants.

A single separating rational subfield \(K=k(t_1,\ldots,t_h)\) of
the bottom field, with \(k\) its full field of constants, serves for
all separable extensions in the finite diagram.
\begin{proposition}[Duality for a finite diagram]\label{dual}
For this common projection we have
\begin{equation}\label{e17}
T(B)\simeq \mathcal M(B)^\vee
\end{equation}
with corestriction adjoint to compact pullback. \end{proposition}
\begin{proof}
For a finite purely inseparable step the norm isomorphism of
\S\ref{s10.1} on symbol modules at \(p\), and the degree times inverse
restriction away from \(p\), give isomorphisms on \(T\). On suitable
opens pullback under the finite universal homeomorphism identifies
the compactly supported cohomology groups. These identifications
transport \eqref{e17} through the purely inseparable step and respect
separable base change.

Indeed, for each finite extension of \(K\) we can pass to its maximal
separable subfield. For any inclusion the two transfers down to the
smaller separable subfield agree by transitivity, as do the pullbacks
in the same diagram. Only compatibility for this common projection
is asserted.

For \(\ell\ne p\) geometric and local duality give \eqref{e17} as
before, with dimension-one duality on the constants in the finite
case. At \(p\) we use the Artin--Schreier, Cartier and logarithmic
de Rham--Witt sequences \cite{Ill,BK,GL} and
\cite[Propositions~2.8, 2.10 and~2.12]{Shiho}. In particular the
length-one top sequence on a smooth \(h\)-fold over \(k\) is
\begin{equation}\label{e18}
0\to\nu_{n,1}\to\Omega^n\xrightarrow{1-C}\Omega^n\to0
\end{equation}
on the étale site. The differentials are absolute over \(\mathbf F_p\). Locally there are
\(n\) elements of a \(p\)-basis, so all top forms are closed. In addition
\(0\to\nu_{n,b-1}\xrightarrow{p}\nu_{n,b}\to\nu_{n,1}\to0\) is exact, as is the sequence with
the two outside lengths interchanged.

These logarithmic statements extend from smooth algebras over perfect fields by filtered
limits. Indeed a field of characteristic \(p\) is the union of its finitely generated
subfields, smooth data spread out over smooth finite-type \(\mathbf F_p\)-algebras, and Witt
vectors of fixed length, differentials, logarithmic images and exactness on the étale site
commute with this limit. In \eqref{e18} the top simplification is made \emph{after} passing
to the field in question. We use the usual convention \(\nu_{0,b}=\mathbf Z/p^b\).

\subsection{A common trace}\label{s11.1}

Let \(P=\mathbf P^h_k\) and \(\Lambda_b=\mathbf Z/p^b\). The projection
will allow us to use the same compatible trace isomorphisms on every
sheet, namely
\begin{equation}\label{e19}
H^{h+1}(P,\nu_{n,b})\ \simeq\ \Lambda_b.
\end{equation}
At length one, \(\Omega^n=\omega_{P/k}\otimes_k\Omega_k^e\) has
coherent cohomology only in degree \(h\), identified with \(\Omega_k^e\)
by the projective residue. On the coordinate covering the product of
the \(d\log t_i\) generates \(H^h(P,\omega_{P/k})\).
Only exponent zero in log coordinates contributes to the residue,
so Cartier induces the absolute Cartier on \(\Omega_k^e\).

For finite \(k\) the absolute trace identifies the cokernel of \(1-C\)
with \(\F_p\). For \(k=\F_q((u))\) the functional is
\(\operatorname{Tr}_{\F_q/\F_p}\res_u\). Indeed, in the
\(u^i\,d\log u\) expansion Cartier retains only indices divisible
by \(p\), divides them by \(p\) and takes \(p\)-th roots of the
coefficients. The sum of the terms with \(i<0\) is finite and is
killed by a power of \(C\), so it lies in the image of \(1-C\).
On series \(\eta\) with strictly positive indices the shift \(S\)
sending \(a u^i\,d\log u\) to \(a^p u^{pi}\,d\log u\) satisfies
\(CS=1\).
Thus \(-\sum_{r\ge1} S^r\eta\) converges and maps to \(\eta\)
under \(1-C\). Only index zero remains, giving the finite-field
calculation.

To lift this trace we need control of the kernel in degree \(h\).
It comes from \(H^0(k,\nu_{e,1})\) cupped with the \(h\)-th power of
the logarithmic hyperplane class. The \v{C}ech transition symbols
\(d\log(x_{i+1}/x_i)\) on consecutive overlaps give determinant one
in the coordinates \(x_i/x_0\), fixing the coefficient. Witt logarithms
and the field symbol description lift all these elements to every
length.

Consequently the length sequences inject the degree-\(h+1\) group at
length \(b-1\) into that at length \(b\), with quotient the length-one
group and no terms in higher degree. Multiplication by \(p\) factors
as surjective reduction to length \(b-1\) followed by this injection,
so the group is cyclic of order \(p^b\). Compatible generators lifting
the length-one normalization give \eqref{e19}, with coefficient
inclusion multiplying the trace by \(p\). These traces are determined
up to a common unit in \(1+p\Z_p\). We use one choice throughout the
diagram, so that changing it scales both sides of every adjunction
by the same unit. For local constants in dimension zero we define
the cycle map \eqref{e23} independently by the local Brauer invariant.

\subsection{Finite étale sheets}\label{s11.2}

A cofinal family of opens for a finite separable extension of \(K\) consists of finite étale
covers \(f:U\to V=P-D\), where \(D\) is a nonempty hypersurface for \(h>0\). One can always
remove the image of a further closed subset under a finite map, and enlarge \(D\) by a
hypersurface. In dimension zero \(P\) itself suffices. The permutation
sheaf \(\mathcal L_b=f_*\Lambda_b\) on \(V\) is canonically self-dual
by summation over sheets, and étale localization gives
\(f_*\nu_{n,b}=\mathcal L_b\otimes_{\Lambda_b}\nu_{n,b}\).
In the cup product we put the compactly supported factor first.
We restrict throughout to a cofinal family of such opens on which
\(\mathcal L_1\otimes\mathcal O_V\) admits a frame; for a finite diagram
the frames may be chosen after a common shrinking. After summation over
the sheets and extension by zero into \(P\), the trace \eqref{e19}
gives, for \(i=0,1\) at each member of this family,
\begin{equation}\label{e20}
H^i(U,\nu_{n,b})\longrightarrow
    \operatorname{Hom}\big(H_c^{h+1-i}(V,\mathcal L_b),\Lambda_b\big).
\end{equation}
At each finite length we give the compactly supported cohomology
groups in \eqref{e20} the discrete topology. We shall prove that
\eqref{e20} is an isomorphism and that \(H_c^h(V,\mathcal L_b)\)
is finite. In degree \(h+1\) the group can be infinite.

\paragraph{The Artin--Schreier resolution.}
At length one a frame of \(\mathcal V=\mathcal L_1\otimes\mathcal O_V\)
exists after shrinking the base, which is harmless in the cofinal
system. In this frame the semilinear Frobenius fixing the étale basis
has the form \(F(x)=\Phi x^{[p]}\), with \(\Phi\) invertible on \(V\).

To compute extension by zero we need Frobenius to vanish in the
lattice frame along \(D\). For \(r=\deg f\) and \(m\) sufficiently
large, \(E_m=\mathcal O_P(-mD)^r\) satisfies
\(F(E_m)\subset E_m(-D)\), since the entries of \(\Phi\) have fixed
pole orders. For \(j:V\to P\) this gives the étale resolution
\begin{equation}\label{e21}
j_!\mathcal L_1=[E_m\xrightarrow{1-F}E_m]
\end{equation}
in degrees zero and one. The additive polynomial has identity
derivative and reduces to the identity at the boundary. Hensel lifting
therefore gives surjectivity on strict local rings and zero boundary
stalks for the kernel. On \(V\) we recover ordinary Artin--Schreier.
In dimension zero the original bundle suffices.

For large \(m\) only \(W_m=H^h(P,E_m)\) contributes. Thus
\[
 H_c^h(V,\mathcal L_1)=\ker(1-F\mid W_m),\qquad
 H_c^{h+1}(V,\mathcal L_1)=\operatorname{coker}(1-F\mid W_m).
\]
On this finite-dimensional \(k\)-space the kernel is finite, since
it is defined by a zero-dimensional étale system of finite type.
The image is open by the inverse function theorem over a local field
and by discreteness over a finite field. Hence the cokernel is discrete.
For example, when \(h=0\), \(k=\F_p((u))\) and \(f\) is the identity,
\[
           H_c^1(\Spec k,\F_p)=k/(1-F)k .
\]
The classes of \(u^{-j}\) for \(j>0\) prime to \(p\) are linearly
independent over \(\F_p\), since every pole of \(a-a^p\) has order
divisible by \(p\).

The continuous additive dual of \(W_m\) is
\[
           H^0(P,E_m^\vee\otimes\Omega^n)
\]
by Serre duality followed by the trace-residue above. Self-duality of \(k\) here follows
directly by testing coefficients of Laurent monomials. A continuous functional kills all
sufficiently high powers of \(u\), and its values on the other monomials prescribe a unique
Laurent series using the finite-field trace pairing.

In the dual frame the transpose \(C_{\mathcal L}\) of Frobenius
applies Cartier after \(\Phi^t\), hence acts by componentwise Cartier
in an étale constant frame. Indeed \(C(x^p\omega)=xC(\omega)\), and
\(C\) preserves the trace-residue. The operator preserves the displayed
space by the pole estimate \(F(E_m)\subset E_m\), or directly by
writing the pairing in a regular local frame.

The map \(1-F\) is open onto its image, which is also closed.
By Pontryagin duality the duals of \(H_c^h(V,\mathcal L_1)\) and
\(H_c^{h+1}(V,\mathcal L_1)\) are therefore the cokernel and kernel
of \(1-C_{\mathcal L}\), respectively.

\paragraph{Compatibility with cup products.}
To identify this transpose with the cup product in \eqref{e20}, we
use \(1-C\) throughout, as in \eqref{e18}. In the following notation
each bracket denotes a two-term complex with the indicated differential.
The product
\[
             [1-F]\otimes_{\F_p}[1-C_{\mathcal L}]
                         \longrightarrow [1-C]
\]
is evaluation \(\langle x,\omega\rangle\) in bidegrees \((0,0)\)
and \((0,1)\), and \(-C\langle x,\omega\rangle\) in bidegree
\((1,0)\), with zero in degree two. The sign follows from
\(C\langle Fx,\omega\rangle=\langle x,C_{\mathcal L}\omega\rangle\).
In fact the chain identity is
\[
 -C\langle x-Fx,\omega\rangle+\langle x,\omega-C_{\mathcal L}\omega\rangle
                  =(1-C)\langle x,\omega\rangle .
\]
For the derived pairing, extension by zero of the restriction of
the first complex to \(V\) maps quasi-isomorphically to \eqref{e21}
because the boundary stalk complexes are acyclic. Tensoring over
\(\F_p\) preserves this quasi-isomorphism. On \(V\) the resolutions
compute the original sheaves, and evaluation on their degree-zero
kernels is the ordinary product. By adjunction for extension by zero
we recover precisely the cup product of \eqref{e20}.

The displayed lattice products extend to \(P\). The dual lattice is
a sum of \(\omega_{P/k}(mD)\) with the constant differential factor,
so for large \(m\) it has no higher cohomology. Since
\(\langle x,\omega\rangle\) and \(C\langle x,\omega\rangle\) have
the same trace, the pairing on the two-term complexes of coherent
cohomology is the evaluation pairing with its degree sign.

As \(m\) increases the dual lattices exhaust the sections on \(V\)
because every section has finite pole order. The lattice inclusions
induce the identity on compactly supported cohomology. By
\eqref{e18} and affineness the kernel and cokernel on the union are
the ordinary logarithmic groups in degrees zero and one. This gives
\eqref{e20} at length one.

\paragraph{Passage to higher lengths.}
For \(b\ge2\) we pair the coefficient sequences
\[
 0\to\mathcal L_1\xrightarrow{p^{b-1}}\mathcal L_b
       \to\mathcal L_{b-1}\to0,\qquad
 0\to\nu_{n,b-1}\xrightarrow{p}\nu_{n,b}\to\nu_{n,1}\to0 .
\]
With the trace \eqref{e19} and the embeddings
\(\Lambda_m\hookrightarrow\Q_p/\Z_p\), \(a\mapsto a/p^m\bmod\Z_p\),
reduction to length \(b-1\) on the first side is adjoint to inclusion
by \(p\) on the second. Inclusion by \(p^{b-1}\) on the first side
is adjoint to reduction to length one on the second.

For the connecting maps we may use Godement cochains on \(P\)
for \(j_!\mathcal L_m\) and on \(V\) for \(f_*\nu_{n,m}\).
These cochains are exact in the coefficients. The cup product
with compact supports uses the sheet pairing on \(V\) followed
by \(j_!(\nu_{n,m}|_V)\to\nu_{n,m}\) on \(P\).
Let \(x\) be a compactly supported cocycle of degree \(r\) at
length \(b-1\), and \(\omega\) a logarithmic cocycle of degree
\(h-r\) at length one. For cochain lifts to length \(b\) we have
\(d\widetilde x=p^{b-1}w\) and \(d\widetilde\omega=pz\), where
\(w\) and \(z\) represent the two connecting classes. The sheet
pairing gives
\[
 d(\widetilde x\smile\widetilde\omega)
     =p^{b-1}(w\smile\omega)+(-1)^r p(x\smile z).
\]
The products on the right have lengths one and \(b-1\) before
inclusion. Taking the trace in degree \(h+1\) therefore gives
\[
 \langle \partial_c x,\omega\rangle
             +(-1)^r\langle x,\partial_{\log}\omega\rangle=0 .
\]
Thus dualizing the long exact sequence for compact supports into
the divisible group \(\Q_p/\Z_p\) gives the comparison with the
logarithmic sequence, with the indicated degree sign. The outer
vanishings at length one persist by induction, so the five lemma
gives \eqref{e20}. The same sequences give finiteness in degree
\(h\) and vanishing below \(h\) for compact supports. Since
\(H_c^h(V,\mathcal L_b)=H_c^h(U,\Lambda_b)\), the argument of
\S\ref{s3.3} with \(d=h\) and \(\ell=p\) shows that \(M(U)\)
is finite free and \(M(U)/p^bM(U)\) embeds in \(H_c^h(U,\Lambda_b)\).

Adjunction for extension by zero gives compatibility under shrinking
\(V\). A map of finite étale covers of the same open copies entries
on the compact side, so its transpose sums over sheets. At the field
this is corestriction on \(H^1\) of the logarithmic module, also
giving compatibility with automorphisms of the diagram. By finiteness
of \(H_c^h(U,\Lambda_b)\), duality turns the inverse limit over
lengths and shrinking opens into the direct limit of the logarithmic
groups in degree one. The latter is \(T(B)\) by continuity.
This gives \eqref{e17} without a semistable compactification of
the finite étale map.
\end{proof}

\section{Compact lattices in positive characteristic}\label{s12}

We now compare the incidence cohomology of each pair in
\S\ref{s10.2}, including the free quotients, with the single-open
group \(M(U)=\varprojlim_b H_c^h(U,\Z/\ell^b)\). Let \(H_\Delta^i(U)\)
denote arithmetic incidence cohomology over \(R\) in the grading of
\S\ref{s10.2}, with the compactification understood. For finite
constants the comparison includes constants in the alternating
resolution of the proper pair. For local constants it is the map
of \S\ref{s3}. For one sufficiently high transverse section \(H\)
we prove the following assertions.
\begin{enumerate}
\item The comparison on \(U-H\) is injective modulo \(\ell\) in
degree \(h\).
\item The rank of \(M(U-H)\) is at most the rank of \(H_\Delta^h(U-H)\).
Consequently the integral comparison is an isomorphism.
\item Before the section is added, \(H_\Delta^h(U)\to M(U)\) has torsion
kernel.
\end{enumerate}

For \(\ell\ne p\), Sections~\ref{s3.1}--\ref{s3.4} apply locally
with the purity calculation and the equal-characteristic weight
spectral sequence \cite{Ito}. Over finite constants each old
intersection, including the ambient variety, is paired first with
its cut by \(H\) as in \S\ref{s6.2}. Lower relative cohomology
vanishes also arithmetically, so the injection goes directly into
arithmetic compact cohomology. Purity on the proper intersections
gives the weight calculation, and rational descent to the étale
quotients proceeds as in \S\ref{s3.3}. For the rest of the section
we assume \(\ell=p\).

\subsection{Integral injection}\label{s12.1}

On a smooth affine \(h\)-fold over an algebraically closed field of characteristic \(p\),
geometric compact cohomology with constant \(\mathbf Z/p^b\) is finite and vanishes below
\(h\). At length one, blowing up the boundary of a projective
compactification makes its ideal \(I\) invertible. For every \(m\ge1\)
the Artin--Schreier complex on \(I^m\) computes compact cohomology
by the stalk calculation of \eqref{e21}. For fixed \(m\) and \(i<h\)
the maps \(H^i(I^{m'})\to H^i(I^m)\) vanish for all sufficiently
large \(m'\).

Indeed, after duality on the compactification, the direct limit is
degree \(-i\) cohomology of the dualizing complex on the affine open,
since the open immersion with Cartier complement is affine. There
the complex is a line bundle in degree \(-h\), so the limit vanishes.
Finite dimensionality gives the asserted eventual vanishing. Since
\[
 F^r:H^i(I^m)\longrightarrow H^i(I^{mp^r})
                         \longrightarrow H^i(I^m)
\]
factors through these maps, Frobenius is nilpotent in these degrees.

In all degrees \(1-F\) on a finite-dimensional space over the
algebraic closure is surjective, its image being an open subgroup
of a connected algebraic group, and its kernel is finite. In the
nilpotent range \(1-F\) is invertible. The length sequences now
give the assertion for every \(b\). For either base, Hochschild--Serre
now identifies the arithmetic group in degree \(h\) on any such
smooth affine open \(U\) with the geometric invariants at each
length. As in \S\ref{s3.3}, with \(d=h\) and \(\ell=p\), their
inverse limit \(M(U)\) is finite free and \(M(U)/pM(U)\) embeds
in \(H_c^h(U,\F_p)\).

\paragraph{From the special fibre to the generic fibre.}
In the finite case the injectivity modulo \(p\) follows from the proof of \S\ref{s3.1}
applied to the old intersections and ambient variety, taking their pairs with \(H\). Locally
it gives the injection into the reduced special pair exactly as there.

For the passage to the generic pair in equal characteristic, let
\(J=\mathcal O_{\mathcal P}(-D-H)\) on the total model over
\(R_0=\F_q[[u]]\). We impose the finitely many negative-twist
vanishings for \(J\) below \(h\) on the scheme-theoretic special
fibre and the generic fibre. Ample duality gives these vanishings
because both fibres are Cohen--Macaulay, even when the special fibre
has multiplicities.

The multiplication sequence for \(u\), Nakayama's lemma and the
cohomological dimension \(h\) of the projective morphism show that
\(W=H^h(\mathcal P,J)\) is finite free over \(R_0\), with reduction
the special group in degree \(h\) and localization the generic group.
Artin--Schreier on \(J\) and its restrictions computes relative étale
cohomology, since the horizontal boundary is flat and Cartier and the
kernel is constant off it and zero on it. In degree \(h\) we obtain
the \(F\)-fixed parts.

Every fixed vector modulo \(u\) has a unique \emph{fixed} lift
because Frobenius contracts the \(u\)-adic filtration,
\[
                 F(u^bW)\subseteq u^{pb}W\qquad(b\ge1).
\]
Starting with any lift \(w\), the difference \(Fw-w\) lies in \(uW\),
so the successive differences of \(F^r w\) lie in \(u^{p^r}W\).
Completeness gives a fixed limit, independent of \(w\) by the same
estimate. This realizes proper base change for the special pair,
which is insensitive to nilpotents. The inclusion \(W\subset W[1/u]\)
now gives the desired mod-\(p\) injection, also on a free quotient.

\subsection{From étale invariants to Frobenius fixed vectors}\label{s12.2}

The fixed lift above gives injectivity modulo \(p\) in the local
case. To bound the rank of the integral lattice we compare
étale invariants with a space on which the multiplicity of the
eigenvalue one can be computed from the proper strata.
We work over the field of strict semistability in the local case
and with a smooth proper pair in the finite case. For the complement
\(V\) of the boundary and for the strata occurring in localization,
let \(D^i(V)\) be the following rational Frobenius space.
\begin{itemize}
\item Over finite constants it is rigid compact cohomology with the
linear power of Frobenius.
\item Over local constants we start with Lazda--Pál compact rigid
cohomology over the bounded Robba ring, extend scalars to the Robba
ring and apply Marmora's exact functor \cite{LP,Mar}. The resulting
Weil--Deligne space carries a chosen geometric Frobenius lift in the
normalization of Chiarellotto and Lazda \cite[\S~3]{CL}.
\end{itemize}
Let \(K_{\mathrm{coeff}}\) denote the corresponding coefficient
field, extended if necessary.

\begin{claim}[Comparison of fixed vectors]\label{fixed}
There is a natural injection
\begin{equation}\label{e22}
H^i_{c,\et}(V_{\bar k},\mathbf Q_p)^{G_k}
                  \otimes_{\Q_p} K_{\mathrm{coeff}}\ \hookrightarrow\ D^i(V)
\end{equation}
into the Frobenius-fixed part. It commutes with localization, meaning that maps and
connecting morphisms on geometric cohomology, restricted to invariant vectors, give the
corresponding maps of the displayed spaces. We do not assert exactness of invariants.
\end{claim}

\begin{proof}
Over the algebraic closure the compact étale group embeds naturally
in the absolute Frobenius-fixed vectors of rigid cohomology over
\(W(\bar k)[1/p]\). Indeed, on a proper compactification the
Artin--Schreier--Witt sequence on Witt vectors of a boundary ideal
has kernel the extension by zero of \(\Z/p^b\), by the successive
coordinate equations. The Verschiebung filtration makes the cohomology
of this Witt ideal a finite length \(W_b(\bar k)\)-module. On the
successive quotients of its filtration by powers of \(p\), surjectivity
of \(1-F\) follows from the length-one calculation in \S\ref{s12.1}.
Thus \(1-F\) is surjective on cohomology and the fixed vectors are
the compact étale groups. Finite length gives Mittag--Leffler at
each level.

After inverting \(p\), the slope \(<1\) comparison of Berthelot,
Bloch and Esnault \cite[Theorem~1.1 and Proposition~4.6]{BBE} gives
the asserted embedding. For localization we may take the finite-length
exact sequences of Witt ideals on a single compactification before
passing to the limit and rationalizing. By the cited proposition
the comparison respects these relative triangles, including their
boundary maps. Functoriality also gives Galois equivariance.

Vectors fixed by absolute \(p\)-Frobenius and independent over
\(\Q_p\) remain independent over the Witt fraction field. Otherwise
subtracting the Frobenius transform of a shortest normalized relation
forces its coefficients to lie in \(\Q_p\). Over finite constants
descent to the Witt vectors of the finite field now gives \eqref{e22}.

\paragraph{Descent over the local field.}
For \(k=\F_q((u))\) the problem is to descend these geometric vectors
to horizontal sections. Let \(\mathcal E\) be the Amice field over
\(W(\F_q)[1/p]\) with uniformizer \(p\), residue field \(k\) and
parameter \(u\). The lift \(\phi\) acts by Witt Frobenius on constants
and sends \(u\) to \(u^p\). Denote the bounded Robba field by
\(\mathcal E^\dagger\).

The completed valuation ring \(\mathcal O_{\mathcal E}\) embeds
Frobenius-equivariantly into \(W(\bar k)\) over \(k\subset\bar k\).
Indeed, on a \(p\)-torsion-free ring with Frobenius lift, the ghost
congruences give the Witt lift with ghost components
\(x,\phi x,\phi^2x,\ldots\). Reducing its Witt coordinates to \(k\)
and including them in \(\bar k\) sends \(u\) to \([u]\). Reduction
modulo \(p\) and separatedness give injectivity.

The étale classes lie in geometric rigid cohomology, whereas the
Weil--Deligne functor starts from a module over the Robba ring.
To relate the two we need the compact-support comparison
\[
 H^i_{\mathrm{rig},c}(V/\mathcal E^\dagger)
      \otimes_{\mathcal E^\dagger} K_{\bar k}
       \xrightarrow{\ \sim\ }
 H^i_{\mathrm{rig},c}(V_{\bar k}/K_{\bar k}),
 \qquad K_{\bar k}=W(\bar k)[1/p].
\]
It factors through the completion \(\mathcal E\) of
\(\mathcal E^\dagger\). We describe the two scalar extensions
separately since we shall need compatibility with localization.

For the passage from \(\mathcal E^\dagger\) to \(\mathcal E\) the
unit coefficient object extends over the compactification, so
Lazda and Pál \cite[Theorem~4.52 and Corollary~5.18]{LP} apply.
To see that the localization boundary is horizontal, we apply
excision \cite[Lemma~4.36]{LP} to the two-step Gauss--Manin
filtration of the absolute de Rham complex in the construction
preceding Corollary~5.18 there.
The graded pieces are the relative complex and its copy wedged
on the left with \(du\), shifted by \([-1]\). The differential
between them induces the connection. The two connecting maps
anticommute, with the minus sign cancelled by the shift on the
second graded piece. Frobenius compatibility follows by naturality.

The second extension \(\mathcal E\to K_{\bar k}\) need not be finite.
Here it suffices to treat the upper smooth proper variety, its smooth
proper horizontal intersections and their successive open complements.
On each proper stratum Berthelot's rigid--crystalline
comparison \cite[Proposition~1.9]{Ber} applies over both Cohen rings.
The scalar extension map corresponds to crystalline base change,
as is seen by extending a smooth formal ambient space and the map
from the tube to the divided power calculation in that comparison.
Modulo \(p^b\) this is an isomorphism by \cite[Tag 07MU]{Stacks}
for the structure crystal, since the stratum is smooth and the
residue field extension is flat. The integral complexes are perfect
by \cite[Tag 07MY]{Stacks}. Thus the base change map is an isomorphism
by derived completeness, and remains so after inverting \(p\).
For the open strata the scalar extension maps on the complexes with
supports respect excision, by pullback on a common frame. Successive
localization on the horizontal components therefore proves the same
assertion with compact supports, compatibly with the boundary maps.

In a basis over \(\mathcal E\) the Galois group acts only on the
extended coefficients. Invariance alone brings these coefficients
down to \(W(k^{\mathrm{perf}})[1/p]\). For example, the Teichmüller
lift \([u^{1/p}]\) is fixed by \(G_k\), although its residue does
not belong to \(k\). It is the Frobenius equation that will bring
the coefficients of our vectors down to \(\mathcal E\).

We first construct a Frobenius-stable lattice over
\(\mathcal O_{\mathcal E}\). After extension to
\(W(\bar k)[1/p]\) the slopes are nonnegative by the slope \(<1\)
calculation \cite[Theorem~1.1 and Proposition~2.10]{BBE}.
Dieudonné--Manin bounds all iterates of a given lattice, and the
embedding gives the same matrix bounds over \(\mathcal E\).
The sum of the spans of the iterates, including the original lattice,
is therefore a lattice by noetherianity.

In a basis of this lattice, after scaling by a power of \(p\), our
vector has integral coordinates \(x\) satisfying \(x=\Phi\phi(x)\)
with \(\Phi\) integral. Galois invariance places \(x\) in
\(W(k^{\mathrm{perf}})^r\), where \(r\) is the rank. Suppose
\(x_b\in\mathcal O_{\mathcal E}^r\) agrees with \(x\) modulo \(p^b\),
starting with \(x_0=0\). Substitution of \(x=x_b+p^b z\) gives
\[
 z=\Phi\phi(z)+p^{-b}\bigl(\Phi\phi(x_b)-x_b\bigr).
\]
The last term belongs to \(\mathcal E^r\) and is integral, so
reduction modulo \(p\) gives an equation for \(y=\bar z\) of the form
\[
             y=\bar\Phi y^{[p]}+c,\qquad c\in k^r .
\]
Since \(y\in(k^{\mathrm{perf}})^r\), we have \(y^{[p^m]}\in k^r\)
for some \(m\). Iterating the equation \(m\) times expresses \(y\)
in terms of this vector and coefficients in \(k\), so \(y\in k^r\).
Any lift of \(y\) to
\(\mathcal O_{\mathcal E}^r\), multiplied by \(p^b\) and added
to \(x_b\), gives \(x_{b+1}\). Completeness gives the desired descent.

Finally, since the semilinear Frobenius \(F\) on the module is
horizontal and \(Fx=x\), differentiation with respect to the
logarithmic parameter gives
\[
            \nabla_{u\partial_u}x=p F(\nabla_{u\partial_u}x).
\]
Iterating this equality puts the derivative in arbitrarily high
\(p\)-powers of a fixed lattice, so it vanishes. By Kedlaya's
full faithfulness theorem \cite[Theorem~5.1]{Ked} the resulting
morphism from the unit object descends to \(\mathcal E^\dagger\),
as in the fixed horizontal section argument of Lazda and Pál
\cite[proof of Proposition~1.2]{LP2}. We may pass to \(q\)-Frobenius
here.

Independence over the Witt field gives an inclusion of a sum of
unit objects. Scalar extension to the Robba ring and the exact
Weil--Deligne functor preserve this inclusion, with image fixed by
Frobenius. Naturality throughout, in particular for the localization
boundaries considered above, gives \eqref{e22}.
\end{proof}

\subsection{The rank bound and the original boundary}

Writing \(m_1(D)\) for the algebraic multiplicity of the eigenvalue
one on a Frobenius space \(D\), we have
\[
             \dim D^{F=1}\le m_1(D).
\]
The advantage of the right side is its additivity in exact sequences.
No semisimplicity at the eigenvalue one is needed.

\begin{claim}[Rank after the cut]\label{rank-cut}
For \(V=U-H\) on the upper pair of Claim~\ref{fixed}, one has
\(m_1(D^i(V))=0\) for \(i\ne h\) and
\(m_1(D^h(V))=\operatorname{rank}_R H_\Delta^h(V)\).
\end{claim}

\begin{proof}
On the proper strata over finite constants the comparison of
multiplicities follows from Katz--Messing \cite{KM}. Locally,
Chiarellotto and Lazda \cite[Theorem~5.1]{CL} give equality with the
auxiliary invertible-prime calculation of \S\ref{s3.3} for smooth
projective varieties with semistable reduction. We use only this
semistable theorem. The corrigendum to \cite{CL} concerns the later
argument for Theorem~6.1. Weak compatibility suffices, since the
traces of all positive Frobenius powers, summed over the monodromy
graded pieces, determine the characteristic polynomial.

For disconnected strata the direct sum on components carries the
induced permutation action. Equivalently one can pass to the finite
unramified field of a geometric component and induce back. In either
description there is no contribution above the dimension of a proper
stratum. Successive localization on the horizontal components, with
one shift for a closed component, therefore gives vanishing of the
multiplicity above degree \(h\).

For \(i<h\), vanishing on the left of \eqref{e22} alone would
give no bound on \(D^i(V)\). We work directly with the smooth
affine complement \(V=U-H\) in the upper pair. Over \(\bar k\),
rigid Poincaré duality (cf.\ \cite[Theorem~4.54]{LP} for Laurent
series fields) pairs its compactly supported cohomology in degree
\(i\) with ordinary rigid cohomology in degree \(2h-i>h\).
The latter vanishes by the overconvergent de Rham calculation for
a smooth affine \(h\)-fold over a perfect field.

Locally, \(V\) is obtained by removing just the horizontal components
of the enlarged pair. Thus both base change isomorphisms for
cohomology with compact supports in the proof of Claim~\ref{fixed}
apply, first from \(\mathcal E^\dagger\) to \(\mathcal E\), then to
\(K_{\bar k}=W(\bar k)[1/p]\). Faithfulness of scalar extension
gives vanishing already over \(\mathcal E^\dagger\), hence also
after extension to the Robba ring and application of the
Weil--Deligne functor. Over finite constants ordinary scalar
extension for rigid cohomology with compact supports suffices.
Thus \(D^i(V)=0\) for \(i<h\).

Only degree \(h\) can now contribute to the alternating sum.
Additivity in the localization sequences gives
\[
 \sum_i(-1)^i m_1(D^i(V))
     =\sum_i(-1)^i\operatorname{rank}_R H_\Delta^i(V)
     =(-1)^h\operatorname{rank}_R H_\Delta^h(V).
\]
Here the shifts are those of \S\ref{s10.2}, including the ambient
term over finite constants. The last equality follows from the
acyclicity below \(h\) after the cut.
\end{proof}

By \eqref{e22} the rank of \(M(V)\) is bounded by
\(\dim D^h(V)^{F=1}\), hence by the rank of \(H_\Delta^h(V)\).
The injection modulo \(p\) in \S\ref{s12.1} factors through
\(M(V)/pM(V)\), giving the opposite inequality and saturation
as in \S\ref{s3.3}. We thus have an integral isomorphism upstairs.
For a free quotient we obtain rank equality by rational descent
and use the mod-\(p\) injection downstairs. Locally \eqref{e22}
was needed only over the upper semistability field.

\begin{samepage}
\paragraph{Removing the section.}
Let \(W=H\cap U\) and \(V=U-H\). Over the upper field we compare
the two localization sequences, extending scalars in the top row
to \(K_{\mathrm{coeff}}\).
\[
\begin{array}{ccccccccc}
 H_\Delta^{i-1}(W)&\longrightarrow&H_\Delta^i(V)&\longrightarrow&H_\Delta^i(U)
   &\longrightarrow&H_\Delta^i(W)&\longrightarrow&H_\Delta^{i+1}(V)\\
 \downarrow&&\downarrow&&\downarrow&&\downarrow&&\downarrow\\
 D^{i-1}(W)&\longrightarrow&D^i(V)&\longrightarrow&D^i(U)
   &\longrightarrow&D^i(W)&\longrightarrow&D^{i+1}(V)
\end{array}
\]
The vertical maps are specialization to étale cohomology followed
by restriction to geometric cohomology and \eqref{e22}. Both rows
are exact by localization. Galois invariants enter only in the
factorization of the vertical maps.\par
\end{samepage}

For \(V\) the vertical maps are injective in every degree with
quotient of multiplicity zero by Claim~\ref{rank-cut} and the integral
comparison. The same holds for \(W\) by induction on dimension,
starting with the zero-dimensional calculation. The images of
incidence classes are Frobenius-fixed. A space of multiplicity zero
has no nonzero Frobenius-equivariant map into a trivial space, so
the kernel and cokernel argument of \S\ref{s3.4} gives the same
assertion for \(U\). Thus the original comparison has torsion
kernel. Rational averaging on incidence cochains detects a kernel
on a free quotient upstairs.

\section{Transfers and descent in positive characteristic}\label{s13}

The duality of \eqref{e17} is available on a cofinal system of
smooth affine opens. Two other kinds of open occur in passing to
cycles. The inverse open of an alteration need not be affine, and
the quotient used to test coefficients may be singular. We deal with
the first by extension of characters and the second by lifting test
classes from the boundary.

\subsection{Pullback and extension of characters}

On each \(M(V)=\varprojlim_b H_c^h(V,\Z/\ell^b)\) we use the inverse
limit topology of the discrete coefficient groups. By directedness,
the open kernel of a continuous character of \(\mathcal M(B)\)
contains the kernel of a projection to a single coefficient group
on some smooth affine \(U\). Divisibility of \(A\) extends the induced
character of the image to that discrete group, hence by pullback to
\(M(U)\).

Let \(U'\) be the inverse open on an alteration as in \S\ref{s10.2}
with strict boundary given by the reduced inverse remainder. We claim
that \(M(U)\to M(U')\) is injective. Affine lower vanishing makes
the source torsion-free and embeds it in geometric compact cohomology
in degree \(h\), so it suffices to check rational injectivity
geometrically.

Over each lower geometric component there is a dominating smooth
component of the reduced inverse open, since the upper generic model
is smooth over its own constants. For \(\ell\ne p\) the degree formula
gives the required injection for this proper generically finite map.

For \(p\) the first step of Claim~\ref{fixed}, before passage to Galois
invariants, reduces the problem to geometric rigid cohomology. We
can avoid normalizing a trace in inseparable degree. For a proper
dominant generically finite map of smooth integral \(h\)-folds over
the algebraic closure, injectivity in compact degree \(2h\) suffices.
Indeed, rigid Poincaré duality pairs any nonzero compact class with
an ordinary class to give a nonzero product in this degree. If the
product survives pullback then so does the original class.

Extension by zero from any dense open is an isomorphism in top compact
degree by the dimension bound on its complement. We may therefore
shrink until the map is finite and factors through a radicial map
and a finite étale map dominated by a finite étale Galois cover.
For the radicial map the reduced \v{C}ech nerve is constant, giving an
isomorphism on rational rigid compact cohomology. For the Galois
cover the \v{C}ech nerve computes finite group cohomology and rational
averaging gives injectivity.

The descent used in both cases follows from Tsuzuki's proper cohomological descent theorem
\cite[Theorem~2.1.3]{Tsu}, \cite[Theorem~5.3.1]{Tsu2}. For compact
supports, normalization of a normal projective compactification of
the base open gives a finite compactification. Both the \v{C}ech nerve
of the finite surjection and its restriction over the remainder are
proper hypercoverings. The relative triangle gives compact descent
on the opens by nilpotent invariance. The geometric comparison respects
proper pullback over the original open, so this argument requires
no resolution of the smaller open.

The inverse open \(U'\) need not be affine. Since \(M(U)\) is compact
and \(M(U')\) is Hausdorff, the continuous injection just proved
is a homeomorphism onto its image \(I\). Thus the
character \(\chi_I\) transported to \(I\) has open kernel in \(I\).
For the coefficient projections \(\rho_b\) this gives
\[
 I\cap\ker\rho_b\subseteq\ker\chi_I
 \quad\text{for some }b,\qquad
 \rho_b\colon M(U')\longrightarrow H_c^h(U',\Z/\ell^b),
\]
since a finite intersection of projection kernels contains the kernel
at the largest length. The character therefore descends to
\(\rho_b(I)\). Divisibility of \(A\) extends it to the entire
discrete coefficient group. Pullback along \(\rho_b\) gives the
required continuous extension on \(M(U')\). This uses no finiteness
of the arithmetic coefficient groups on \(U'\).

Composing the extended character with extension by zero from the
complement of the extra section expresses the original field element
by \S\ref{s12} as a transfer of a rational cycle functional \eqref{e6},
with the dimensions and shifts of \S\ref{s10.2}. For
any proper map used with these functionals, \eqref{e17} computes the compact pullback on the
compatible families by restricting first to finite maps on smaller opens. The proper-pair
calculation of \S\ref{s4.2} applies by the torsion-kernel assertion in \S\ref{s12}. In
particular a cycle supported on the old boundary gives the same functional after extension
by zero on a larger boundary. In the finite-constant case the map on augmented complexes
includes the ambient component in degree zero on cochains. The order-matrix comparison on
the boundary is unchanged.

\subsection{Testing a coefficient on the quotient}

Suppose \(h>0\). The function field \(B'=M^G\) of the quotient
\(Q=Y_1/G\) is purely inseparable over \(B\). The fields \(E_i\)
in a presentation need not contain \(B'\). We first lift the cycles
to the simultaneous cuts as in \S\ref{s4.3}. Let \(I_i\) be the
subgroup of \(G\) fixing \(E_i\). Since \(S_{I_i}\) dominates
\(Y_1/I_i\), its field \(F_i=\kappa(S_{I_i})\) contains \(M^{I_i}\)
and hence both \(E_i\) and \(B'\). If
\(\alpha_i\in T(F_i)\) is the class of the lifted cycle, its
transfer to \(E_i\) is the original class by the proper pullback
calculation above. Transitivity now gives
\[
 \sum_i\operatorname{cor}_{F_i/B}\alpha_i
     =\operatorname{cor}_{B'/B}\!
       \left(\sum_i\operatorname{cor}_{F_i/B'}\alpha_i\right).
\]
By \S\ref{s11} the outer corestriction is an isomorphism.
Thus a zero sum over \(B\) gives a zero sum over \(B'\), where
we can test the same coefficients since valuations extend uniquely.
We use smooth opens over the full constants of \(B'\).

For finite constants a top cochain on the augmented complex of the
divisor gives a relative Zariski class in degree \(h\) on \((Q,D_Q)\).
Any additional proper closed remainder has dimension at most \(h-1\),
so the class lifts to the smaller open by the dimension argument of
\S\ref{s4.3}.

For either base let \(\gamma\) be a compact class obtained in this
way on the original open. At each smaller smooth affine open \(V\)
and length \(b\), the classes in \(H_c^h(V,\Z/\ell^b)\) mapping to
\(\gamma_b\) under extension by zero form a nonempty finite set.
Nonemptiness follows from Zariski lifting and finiteness from affine
vanishing and the geometric calculation. Any finite list of
compatibility conditions is met by lifting at a common smaller open
at the largest length requested, then projecting. Compactness gives
a compatible family, even if the original open is singular, since
only the image at each finite length has been prescribed there.

When the sum in \(T(B')\) vanishes, its evaluation on this family
is zero. By \S\ref{s4.3} pullback to the cuts computes the sum of
the coefficients above the chosen simplex, without any perfect
pairing on the singular open. Conversely, if the coefficients
cancel in \(A\), the simultaneous choice of cut points makes the
pushforwards add to an integral cycle on \(S_G\). Its functional
\eqref{e6} vanishes, and transitivity gives a zero sum in \(T(B)\).

For surjectivity in positive chain degree, the lower fillings of
\S\ref{s10.2} correct the boundary of a rational lift as in
\S\ref{s5}. Over finite constants with \(h=1\) the top chain
degree is zero and the augmentation is the sum of the coefficients.
For instance, the lifts \(1/\ell\) and \((\ell-1)/\ell\) of
\S\ref{s4.1} have sum one in \(\Q_\ell\). In general, if
\(b_x\in\Q_\ell\) lift the coefficients on the finite support of a
nonzero reduced \(A\)-cycle, then \(r=\sum_x b_x\) belongs to \(R\). Subtracting
\(r\) at any one vertex of the support gives a rational cycle of
augmentation zero with the same reduction, irrespective of the
residue degrees. The zero cycle lifts to zero. Locally in dimension
zero there is no augmentation.

Realizing the rational lifts by simultaneous selection on the cuts
for \(h>0\), and using the local invariant for \(h=0\), we obtain
\begin{equation}\label{e23}
T(B)\simeq Z_{n-1}C_*(B;A),
\end{equation}
with the reduced convention for finite constants.

For local constants and \(h=0\) we define \eqref{e23} directly by
\(\operatorname{inv}_B\colon\operatorname{Br}(B)\{\ell\}\to A\).
Here \(T(B)=\operatorname{Br}(B)\{\ell\}\) by Kummer theory away
from \(p\). At \(p\) the description of \(\nu_{1,b}\) by logarithmic
symbols and Hilbert~90 identify \(H^1(B,\nu_{1,b})\) with
\(\operatorname{Br}(B)[p^b]\), with inclusion as transition map.
Compatibility with transfers in dimension zero is the equality
\(\operatorname{inv}_B\circ\operatorname{cor}_{D/B}=\operatorname{inv}_D\)
for finite \(D/B\). In all dimensions \eqref{e23} respects transfers
for the chosen projection and all extensions in the diagram. In
particular automorphisms over the bottom field permute the oriented
sheets.

For a cyclic extension of degree \(\ell\) the surjectivity argument
of \S\ref{s5.1} applies with \(\mathrm{cd}_\ell B\le n+1\) away
from \(p\). At \(p\) the bound \(\mathrm{cd}_p B\le1\) gives right
exactness of \(H^1\) on the logarithmic modules, which restrict to
the corresponding modules over separable extensions. Corestriction
is therefore surjective in both cases, and the orbit sum calculation
of \S\ref{s5.1} gives \eqref{e8} in chain degree \(n-1\).

\subsection{The cyclic step at the characteristic prime}

For \(\ell\ne p\) the motivic comparison in Lemma~\ref{cyclic} requires
only invertibility of \(\ell\), so \eqref{e14} applies with \(j=n\).
At \(\ell=p\), Bloch--Gabber--Kato \cite{BK,GL} identifies
\(k_n=K_n/p\) with the logarithmic symbol group. The length sequences
and the surjections \(K_n/p^{b+1}\to K_n/p^b\) on the field give
\(T(B)[p]=H^1(B,\nu_{n,1})\). A class killed by restriction to
the cyclic extension \(L/B\) is \(p\)-torsion, so inflation--restriction
identifies this kernel with \(H^1(\langle\tau\rangle,k_n(L))\).

To \(x\in K_n(B)\) we associate the cocycle with value \(\res x\)
modulo \(p\) at the chosen generator \(\tau\). Conversely, if
\(y\in K_n(L)\) lifts the value of any cocycle there, its cocycle
condition reads
\[
       \res_{L/B}N_{L/B}y=\sum_{r=0}^{p-1}\tau^r y\equiv0\pmod p .
\]
Separable descent of logarithmic symbols makes restriction on \(k_n\)
injective. Hence \(N_{L/B}y=px\) for some \(x\in K_n(B)\), and
\(y-\res x\) has integral norm zero. By Izhboldin's integral
Hilbert~90 \cite{Izh}, also \cite[III, Corollary~7.8.3]{Weibel},
this difference belongs to \((\tau-1)K_n(L)\). Thus every cocycle
class arises from \(x\).

If \(\res x=(\tau-1)w+pz\), taking norms gives \(px=pN_{L/B}z\).
The absence of \(p\)-torsion used in \S\ref{s10.1} gives
\(x=N_{L/B}z\). Conversely the group sum modulo \(p\) is
\((\tau-1)^{p-1}\), so every norm gives a coboundary. We obtain the
analogue of \eqref{e14} with restriction on \(T\). The map is cup
product with the cyclic character and therefore respects transfer
over disjoint separable extensions by the projection formula.

The lifting formula \eqref{e13} in chain degree \(n-1\), with good
fields as in \S\ref{s10.1}, now gives \eqref{e15} with \(K^+=K_n\).
Over the top separable field a point after purely inseparable
extension already gives the whole Milnor group by \S\ref{s10.1}.
The implication of \S\ref{s9} descends along a Sylow series with
the same \(s\) at every step. This gives \eqref{e16} at every prime
and hence integrally, proving Theorem~\ref{charp}.

For both choices of constants \(n=d+1\) in Theorem~\ref{main}.
Positive characteristic excludes orderings, so \eqref{e16} gives
the first two assertions. An integral combination of the coherent
Euler characteristics equal to one gives the third.
\unskip\nobreak\hfill\(\square\)

\section{Archimedean constants}\label{s14}

If the convention on local fields includes \(\mathbf C\) and
\(\mathbf R\), real cohomology gives the corresponding conclusion
in degree \(j=d+1\). Over \(\mathbf C\) the group \(K_j(B)\) is
divisible by cohomological dimension and norm-residue. Since every
point of degree \(m\) contributes \(mK_j(B)\) to the norm subgroup,
we get equality for every nonempty proper scheme.

For \(\mathbf R\) as the constant field, let \(X/B\) be nonempty and proper.
If \(B\) is nonreal the same conclusion follows from the virtual dimension
bound and absence of orderings. For real \(B\) the complex case over
\(B(i)\) gives \(2K_j(B)\subseteq N_j(X/B)\) by restriction and
transfer. The quadratic sequence and stabilization of \S\ref{s9} give
\(K_j(B)/2=C(\Omega_B,\F_2)\), so the real-sheet argument gives
\eqref{e1} for every nonempty proper scheme. For the empty scheme
all coherent Euler characteristics are zero.

\section{Systems of forms and the sharp thresholds}\label{s15}

The critical degree of Theorem~\ref{main} separates two kinds of
argument. In higher degrees a single finite extension of a nonreal
field already suffices for norm surjectivity. In lower degrees we
will expand the equations over a field containing the entries of a
symbol and then test the resulting bound by successive residues.
The higher-degree case also settles \(i=0\) in the positive range
of Theorem~\ref{diagonal}.

\begin{proposition}[Higher degrees]\label{high}
Let \(B\) be as in Theorem~\ref{main} and let \(q\ge d+2\).
For every nonempty proper \(B\)-scheme \(X\) signatures induce
\[
                    Q_q(X/B)\simeq C(D_X,\F_2).
\]
Over a field of transcendence degree \(h\) finitely generated over
a finite field, \(Q_q(X/B)=0\) for \(q\ge h+1\) and every
nonempty proper \(X\).
\end{proposition}
\begin{proof}
For a nonreal field in these ranges, each finite extension has
surjective norm in degree \(q\). Indeed, at an invertible prime
\(\ell\) the cohomological dimension is at most \(q\), also after
finite extension. Thus the right side of \eqref{e14} with \(j=q\)
vanishes. The Sylow argument of \S\ref{s9} applied to a normal closure
gives surjectivity locally at \(\ell\) for every separable extension.
Purely inseparable degrees are units there. In characteristic \(p>0\),
\(q\) exceeds the \(p\)-rank, so \(K_q(B)/p=0\) by the logarithmic
symbol injection. The cokernel of any finite norm is killed by the
degree, which finishes the argument at \(p\).

For real \(B\) let \(L=B(\sqrt{-1})\). Its norm lands in
\(N_q(X/B)\) by the nonreal result over \(L\) and contains every
class of zero signatures by Lemma~\ref{cyclic}. Indeed the restriction
kernel is killed by two and its elements are detected at real
closures by the stabilization argument of \S\ref{s9} with
\(\mathrm{cd}_2 L\le d+2\le q\). Here divisibility in degree \(q\)
with coefficients \(\mathbf Q_2/\mathbf Z_2(q)\) gives the same
finite-coefficient identification as there. Signature surjectivity
in degree \(q\) follows by padding symbols with \(-1\), and the
real-sheet calculation of \S\ref{s9.1} gives the assertion.
\end{proof}

\subsection{Expansion over a field of symbols}

Suppose a symbol over \(B\) has its entries in a subfield \(K\)
over which \(B\) is regular of transcendence degree \(t\). Expanding
the equations over \(K\) introduces two factors in the degree bound.
In the construction below each variable ranges over a space of
dimension \(H(s)\) growing like \(s^t\), and the values of a form
of degree \(m\) lie in a space of dimension \(H(ms+b)\) for a
fixed \(b\). The ratio \(H(ms+b)/H(s)\) tends to \(m^t\). Each scalar
equation still contributes \(m\) to the Koszul calculation of
\S\ref{s1}, giving the exponent \(t+1\). We call the sum of the
degrees of a system its total degree.

\begin{lemma}\label{expand}
Let \(B/K\) be regular and finitely generated of transcendence degree
\(t\). Suppose \(z\in K_q(K)\) belongs to the point norms of every
system over \(K\) of total degree at most its projective dimension.
For forms over \(B\) of positive degrees \(m_a\) on \(\mathbf P^N\)
with \(\sum_a m_a^{t+1}\le N\), the restriction of \(z\) belongs to
the point norms of their common zero scheme.
\end{lemma}
\begin{proof}
The coefficients lie in a finitely generated \(K\)-domain with
fraction field \(B\). For a fixed finite system of algebra generators
let \(V_s\) be the span of the monomials of degree at most \(s\).
By the Hilbert polynomial of the projective closure, the function
\(H(s)=\dim_K V_s\) is eventually polynomial of degree \(t\) with
positive leading coefficient.

In a \(K\)-basis of \(V_s\) each variable contributes \(H(s)\)
scalar variables. If the original coefficients lie in \(V_b\),
substitution of these general elements of \(V_s\) gives values in
\(V_{m_a s+b}\), hence at most \(H(m_a s+b)\) equations of degree
\(m_a\) for the \(a\)-th form. For large \(s\),
\[
 \sum_a m_a H(m_a s+b)<(N+1)H(s),
\]
since the ratio of the left side to \(H(s)\) tends to
\(\sum_a m_a^{t+1}\le N\). The right side counts the scalar variables,
so after omission of identically zero equations the hypothesis applies
to this projective system over \(K\). For each finite point field
\(E/K\), regularity makes \(B\otimes_K E\) a field. The chosen basis
stays independent over \(E\), so a projective solution yields a
nonzero solution of the original system over that field. Base change
of the transfers in an expression for \(z\) gives the conclusion.
\end{proof}

\begin{remark}
More generally, if the hypothesis holds for systems with
\(\sum_a m_a^r\le N\) for a fixed integer \(r\ge0\), the conclusion holds
for \(\sum_a m_a^{r+t}\le N\). Indeed the scalar equations now have
total weight at most \(\sum_a m_a^r H(m_a s+b)\), with the same strict
inequality for large \(s\).
\end{remark}

\begin{proof}[Proof of the positive assertion of Theorem~\ref{diagonal}]
Since the number of equations is at most \(N\), the projective
dimension theorem gives \(X\ne\varnothing\). Proposition~\ref{high}
therefore settles \(q>h\). For \(0\le q\le h\) it suffices to prove
the bound with \(i=h+1-q\). Let \(k\) be the finite base field
and \(p\) its characteristic.

We need regularity over the field of the symbol even for inseparable
point extensions. For this reason we arrange \(p\)-independence of the
entries \emph{before} expanding the equations. The identity
\[
 \{\ldots,a,\ldots\}
   =\{\ldots,ab,\ldots\}-\{\ldots,b,\ldots\}
\]
holds integrally. If \(d\log a\) for the next entry lies in the span
of the preceding independent logarithmic differentials, some element
\(b\) of a \(p\)-basis has \(d\log b\) outside that span since
\(q\le h\). Then \(d\log(ab)\) also lies outside it. Both new symbols
have a longer independent initial segment, so after at most \(q\)
steps along each branch the symbols have \(p\)-independent entries.

For such a symbol \(\{a_1,\ldots,a_q\}\), including the empty symbol
\(1\) when \(q=0\), let \(K\) be the relative algebraic closure of
\(k(a_1,\ldots,a_q)\) in \(B\). The entries extend to a \(p\)-basis
of \(B\), hence to a separating transcendence basis over the perfect
field \(k\). Thus \(K\) is finite over \(k(a_1,\ldots,a_q)\) and
\(B/K\) is regular of transcendence degree \(h-q\). Indeed over the
rational field on the remaining basis elements with constants \(K\)
the residual finite extension is still separable.

For \(q>0\), Theorem~\ref{charp} over \(K\) and the Koszul calculation
of \S\ref{s1} give the hypothesis of Lemma~\ref{expand} for every
element of \(K_q(K)\). For \(q=0\) the same follows from the index
divisibility over a finite field proved in \S\ref{s7}. With \(t=h-q\)
the lemma gives exactly the exponent \(h+1-q\), placing the symbol
in \(N_q(X/B)\).
\end{proof}

\subsection{Obstructions from a flag}

The powers of the degrees in the sufficient bound can be recovered
by going up a flag of valuations. Over the last residue field we start
with anisotropic forms. Each step up to \(B_q\) multiplies the number
of variables available for a form of degree \(m\) by \(m\). The first
\(q\) residues then detect a class outside the point norms.

\begin{lemma}\label{flag}
Suppose \(B=B_0,B_1,\ldots,B_R\) is a tower in which \(B_{j+1}\)
is the residue field of an excellent discrete valuation ring with
fraction field \(B_j\), and \(B_R\) is finite. Fix \(0\le q\le R\), a prime \(\ell\), and a nonempty
list of powers \(m_a=\ell^{b_a}\) with \(b_a\ge1\).
If
\[
                 1\le N<\sum_a m_a^{R+1-q},
\]
there are forms of degrees \(m_a\) on \(\mathbf P^N_B\) whose common
zero scheme \(X\) has \(Q_q(X/B)\ne0\). When \(B\) is infinite
and the number of forms is at most \(N\), one may take a smooth
complete intersection.
\end{lemma}
\begin{proof}
For each \(m=m_a\) the norm form of the degree-\(m\) extension of
\(B_R\) is anisotropic in \(m\) variables over every finite extension
of degree prime to \(\ell\), since the tensor product remains a field.
This property persists at each step back to \(B_q\) if we replace
a form \(f\) by the following form on \(m\) times as many variables,
\[
                  \sum_{\nu=0}^{m-1}\pi^\nu\widetilde f(X_\nu)
\]
where \(\widetilde f\) is an integral lift, the blocks are disjoint
and \(\pi\) is a uniformizer. In an extension of degree prime to
\(\ell\) there is a prolongation for which both the ramification index
\(e\) and the residue degree are prime to \(\ell\). Indeed excellence
ensures finiteness of the integral closure, so the sum of the products
of the two indices is the extension degree.
For a nonzero block, dividing by a coordinate of minimal value shows
that the value of its summand is congruent to \(\nu e\bmod m\).
These residues are distinct, so cancellation is impossible.

Each form now has \(m^{R+1-q}\) variables over \(B_q\). Placing the
forms on disjoint blocks and restricting to a coordinate subspace of
vector dimension \(N+1\) gives a system with no common projective
zero over any extension of degree prime to \(\ell\). A restricted
equation that vanishes identically can be replaced by any form of its
degree. The coefficients then lift through the first \(q\) valuations.

For smoothness suppose \(B\) is infinite, so \(R>0\). In the final
step to \(B\) the coefficients of each equation may vary independently
by multiples of \(\pi^{m_a}\) in the valuation ring. These choices
are Zariski dense and meet the open set of smooth complete intersections
by successive Bertini when there are at most \(N\) equations.
For \(q>0\) this leaves the specialization unchanged. For \(q=0\)
we normalize a proposed solution to minimum value zero. A coordinate of value zero belongs
to a retained block of some equation of degree \(m\). In that
equation the minimum value of the displayed summands is at most
\((m-1)e\), strictly below the value of any perturbation.

The obstruction to generation by point norms is the surjective
composite
\[
   K_q(B)\xrightarrow{\ \partial_{q-1}\cdots\partial_0\ }
        K_0(B_q)=\Z\longrightarrow\Z/\ell ,
\]
where \(\partial_j\) is the residue from \(B_j\) to \(B_{j+1}\)
and the empty composite is the identity. Surjectivity follows by
lifting symbols and inserting uniformizers. For a transfer from a
finite point field, the residue formula expresses the iterated
residue as a sum over prolongations of the flag, each term a multiple
of the final residue degree. Along every such prolongation properness
of the projective systems over the valuation rings specializes the
point to a solution over the corresponding extension of \(B_q\).
By construction its degree is divisible by \(\ell\), so the composite
annihilates \(N_q(X/B)\).
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{diagonal} and sharpness over the other bases]
A regular closed point of an integral model over a finite field
supplies the required flag of length \(R=h\). Successive parameters
give regular local quotients whose fraction fields are the successive
residue fields. The valuation rings are localizations of rings of
finite type over a field, hence excellent. For \(q\le h\),
Lemma~\ref{flag} gives the examples at \(N=\sum_a m_a^{h+1-q}-1\).
If \(i+q<h+1\), the single degree \(m=\ell\) and \(N=m^i\) already
give \(N<m^{h+1-q}\), disproving \(C_i^q\). Together with the
positive assertion this proves Theorem~\ref{diagonal}.

For global or nonarchimedean local constants the same construction
gives a flag of length \(d\) ending in a finite extension of the
constants. Any finite place of that field supplies one further
excellent discrete valuation ring, so \(R=d+1\). At \(q=d+1\)
Lemma~\ref{flag} gives smooth counterexamples at \(N=m-1\) for
every prime power \(m\). For \(q\le d\) we can use \(m=N=2\).
Thus the flag excludes every degree below the critical one.
Corollary~\ref{hyp} gives the criterion in that degree and
Proposition~\ref{high} gives sufficiency above it. At an ordering
the conic of Example~\ref{exreal} excludes every positive degree,
and its point degrees are even. This completes the proof of
\eqref{eq:critC}, showing that \(C_1^q\) holds precisely for nonreal
\(F\) and \(q\ge d+1\).
\end{proof}

\subsection{Perfections and symbols over smaller fields}

Over finite constants the criterion of Theorem~\ref{diagonal} persists
over \(F^{\mathrm{perf}}\), in particular for the two-variable
perfection discussed in \cite[\S6.1]{GS}. The positive assertion
passes to any algebraic extension. The finitely many equations and
symbol entries over a finite extension of the enlarged field descend
to a finite extension of \(F\), and base change of norms accounts for
the lengths of nonreduced tensor products.
For the converse the obstruction of Lemma~\ref{flag} can be taken
modulo a prime \(\ell\ne p\), where \(p\) is the characteristic.
If the obstructed symbol became a sum of point norms
over the perfection, the point fields there would be separable and
the finite expression would descend to a finite purely inseparable
stage. Indeed the field presentations, point coordinates and Milnor
relations are finite data and separable norms commute with this base
change. Transferring back would put a \(p\)-power multiple of the
symbol in the point norms, contrary to the residue test.

Over the other bases the expansion still applies to individual
symbols whose entries lie in a sufficiently small field.
With \(k,B,d\) as in Theorem~\ref{main}, assume \(k\) nonreal.
Let \(1\le q\le d+1\) and let \(K\) be an intermediate field
with \(\trdeg_k K=q-1\) and \(B/K\) regular. For every system with common zero
scheme \(X\subset\mathbf P^N_B\) and \(\sum_a m_a^{d+2-q}\le N\) we have
\[
                  \res_{B/K}K_q(K)\subseteq N_q(X/B)
\]
by Theorem~\ref{main} and Lemma~\ref{expand}. Here \(K\) is finite
over the rational field on a transcendence basis, since \(B\) is
finitely generated over that field.
In characteristic zero this covers every symbol whose entries generate
a field of transcendence degree at most \(q-1\) over \(k\). Indeed,
we may complete a transcendence basis to that size in \(B\) and
take the relative algebraic closure. In particular for \(q=2\)
over a \(p\)-adic field there is no hypothesis of a degree-one
zero-cycle over the maximal unramified extension on the intermediate
curve, cf.\ \cite[Proposition~6.8]{GS}.

\section*{Scope of the finite calculations}
The accompanying program tests the two boundary operations of
\S\ref{s8} on finite examples through dimension six, including the
augmentation correction. For the selection in \S\ref{s4.1} it
compares the two orders of selection and pushforward and checks
that opposite coefficients survive on distinct copies. It also
tests a monomial Koszul contraction for the logarithmic differentials
of \S\ref{s3.2} and the Cartier transpose of \S\ref{s11.2} on
truncated Laurent expansions.
The geometric constructions, comparison theorems, descent in
arbitrary dimension and the Koszul argument for projective systems
in Sections~\ref{s1} and~\ref{s15} are proved in the text.

\begin{samepage}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{samepage}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2.5pt plus 1pt}
\setlength{\parskip}{0pt}
\bibitem{Ber}
P.~Berthelot,
\doi{10.1007/s002220050143}{Finitude et pureté cohomologique en cohomologie rigide},
\emph{Invent. Math.} \textbf{128} (1997), no.~2, 329--377.

\bibitem{BBE}
P.~Berthelot, S.~Bloch and H.~Esnault,
\doi{10.1112/S0010437X06002533}{On Witt vector cohomology for singular varieties},
\emph{Compos. Math.} \textbf{143} (2007), no.~2, 363--392.

\bibitem{BK}
S.~Bloch and K.~Kato, \doi{10.1007/BF02831624}{$p$-adic \'etale cohomology},
\emph{Publ. Math. IH\'ES} \textbf{63} (1986), 107--152.

\bibitem{CL}
B.~Chiarellotto and C.~Lazda,
\doi{10.1112/S0010437X17007527}{Around \(\ell\)-independence},
\emph{Compos. Math.} \textbf{154} (2018), no.~1, 223--248.
\doi{10.1112/S0010437X20007228}{Corrigendum},
\emph{ibid.} \textbf{156} (2020), no.~6, 1262--1274.

\bibitem{WeilII}
P.~Deligne,
\doi{10.1007/BF02684780}{La conjecture de Weil. II},
\emph{Publ. Math. Inst. Hautes Études Sci.} \textbf{52} (1980), 137--252.

\bibitem{ELW}
H.~Esnault, M.~Levine and O.~Wittenberg,
\doi{10.1090/jag/639}{Index of varieties over Henselian fields and Euler characteristic of coherent sheaves},
\emph{J. Algebraic Geom.} \textbf{24} (2015), no.~4, 693--718.

\bibitem{FJ}
M.~D. Fried and M.~Jarden,
\doi{10.1007/978-3-540-77270-5}{\emph{Field Arithmetic}}, 3rd ed.,
Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~11,
Springer, Berlin, 2008.

\bibitem{Gam}
F.~Gambardella,
\doi{10.1007/s00209-025-03921-5}{Kato--Kuzumaki's properties for function fields over higher local fields},
\emph{Math. Z.} \textbf{312} (2026), no.~1, Paper No.~34.

\bibitem{GK}
F.~Gambardella and K.~Kartas,
Transfer principles and the Kato--Kuzumaki conjecture,
\href{https://arxiv.org/abs/2603.01815}{arXiv:2603.01815} (2026).

\bibitem{GS}
F.~Gambardella and H.~C. Shaw,
Stability of the Kato--Kuzumaki's properties under field extensions,
\href{https://arxiv.org/abs/2511.05201}{arXiv:2511.05201} (2025, revised 2026).

\bibitem{GL}
T.~Geisser and M.~Levine, The \(K\)-theory of fields in characteristic \(p\),
\emph{Invent. Math.} \textbf{139} (2000), no.~3, 459--493.

\bibitem{SGA}
A.~Grothendieck, M.~Artin and J.-L. Verdier (eds.),
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas}
(SGA~4), Lecture Notes in Math. \textbf{269}, \textbf{270}, \textbf{305},
Springer, Berlin, 1972--1973.

\bibitem{HW}
C.~Haesemeyer and C.~A. Weibel,
\emph{The Norm Residue Theorem in Motivic Cohomology},
Annals of Mathematics Studies, vol.~200,
Princeton University Press, Princeton, NJ, 2019.

\bibitem{Ill}
L.~Illusie, \href{https://www.numdam.org/item/ASENS_1979_4_12_4_501_0/}{Complexe de de
Rham--Witt et cohomologie cristalline},
\emph{Ann. Sci. École Norm. Sup.} (4) \textbf{12} (1979), no.~4, 501--661.

\bibitem{ILO}
L.~Illusie and M.~Temkin,
\href{https://www.numdam.org/book-part/AST_2014__363-364__167_0/}{Gabber's
modification theorem (log smooth case)}, in \emph{Travaux de Gabber sur
l'uniformisation locale et la cohomologie étale des schémas quasi-excellents},
Astérisque \textbf{363--364} (2014), Exposé~X, 167--212.

\bibitem{Ito}
T.~Ito, Weight-monodromy conjecture over equal characteristic local fields,
\emph{Amer. J. Math.} \textbf{127} (2005), no.~3, 647--658.

\bibitem{Izh}
O.~Izhboldin,
\href{https://doi.org/10.1090/advsov/004/08}{On \(p\)-torsion in \(K_*^M\)
for fields of characteristic \(p\)}, in \emph{Algebraic \(K\)-Theory},
Advances in Soviet Mathematics, vol.~4, American Mathematical Society,
Providence, RI, 1991, 129--144.

\bibitem{Izq}
D.~Izquierdo, \doi{10.2140/ant.2018.12.429}{On a conjecture of Kato and Kuzumaki},
\emph{Algebra Number Theory} \textbf{12} (2018), no.~2, 429--454.

\bibitem{ILA}
D.~Izquierdo and G.~Lucchini Arteche,
\doi{10.2140/ant.2024.18.815}{On Kato and Kuzumaki's properties for the Milnor $K_2$ of function fields of $p$-adic curves},
\emph{Algebra Number Theory} \textbf{18} (2024), no.~4, 815--846.

\bibitem{Transfer}
D.~Izquierdo and G.~Lucchini Arteche,
\doi{10.1016/j.aim.2025.110532}{Transfer principles for Galois cohomology and Serre's conjecture II},
\emph{Adv. Math.} \textbf{480} (2025), Paper No.~110532.
See also the corrigendum to the proof of Proposition~3.6 in
\href{https://arxiv.org/abs/2308.00903v4}{arXiv:2308.00903v4}, Appendix~A.

\bibitem{Jannsen}
U.~Jannsen, \doi{10.4007/annals.2016.183.1.1}{Hasse principles for higher-dimensional fields},
\emph{Ann. of Math.} (2) \textbf{183} (2016), no.~1, 1--71.

\bibitem{Kahn}
B.~Kahn, \doi{10.2140/ant.2012.6.1369}{Classes de cycles motiviques étales},
\emph{Algebra Number Theory} \textbf{6} (2012), no.~7, 1369--1407.

\bibitem{KK}
K.~Kato and T.~Kuzumaki,
\doi{10.1016/0022-314X(86)90105-8}{The dimension of fields and algebraic $K$-theory},
\emph{J. Number Theory} \textbf{24} (1986), no.~2, 229--244.

\bibitem{KM}
N.~M. Katz and W.~Messing,
\doi{10.1007/BF01405203}{Some consequences of the Riemann hypothesis
for varieties over finite fields},
\emph{Invent. Math.} \textbf{23} (1974), no.~1, 73--77.

\bibitem{Ked}
K.~S. Kedlaya, Full faithfulness for overconvergent \(F\)-isocrystals,
in \emph{Geometric Aspects of Dwork Theory}, vol.~II,
Walter de Gruyter, Berlin, 2004, 819--835.

\bibitem{KKMS}
G.~Kempf, F.~Knudsen, D.~Mumford and B.~Saint-Donat,
\emph{Toroidal Embeddings I}, Lecture Notes in Math., vol.~339,
Springer, Berlin, 1973.

\bibitem{Kuh}
F.-V.~Kuhlmann,
\doi{10.1515/crelle-2014-0029}{The algebra and model theory of tame valued fields},
\emph{J. Reine Angew. Math.} \textbf{719} (2016), 1--43.

\bibitem{Lam}
T.~Y. Lam, \emph{Introduction to Quadratic Forms over Fields},
Graduate Studies in Math. \textbf{67}, Amer. Math. Soc., Providence, RI, 2005.

\bibitem{LW}
S.~Lang and A.~Weil,
\doi{10.2307/2372655}{Number of points of varieties in finite fields},
\emph{Amer. J. Math.} \textbf{76} (1954), no.~4, 819--827.

\bibitem{LP}
C.~Lazda and A.~Pál,
\doi{10.1007/978-3-319-30951-4}{\emph{Rigid Cohomology over Laurent Series Fields}},
Algebra and Applications, vol.~21, Springer, Cham, 2016.

\bibitem{LP2}
C.~Lazda and A.~Pál,
\doi{10.1112/S0010437X19007164}{Cycle classes in overconvergent rigid cohomology and a semistable Lefschetz \((1,1)\) theorem},
\emph{Compos. Math.} \textbf{155} (2019), no.~5, 1025--1045.

\bibitem{Mar}
A.~Marmora,
\doi{10.1112/S0010437X07002990}{Facteurs epsilon \(p\)-adiques},
\emph{Compos. Math.} \textbf{144} (2008), no.~2, 439--483.

\bibitem{ADT}
J.~S. Milne,
\emph{Arithmetic Duality Theorems},
2nd ed., BookSurge, Charleston, SC, 2006.

\bibitem{Mok}
A.~Mokrane,
\doi{10.1215/S0012-7094-93-07211-0}{La suite spectrale des poids en
cohomologie de Hyodo--Kato},
\emph{Duke Math. J.} \textbf{72} (1993), no.~2, 301--337.

\bibitem{NSW}
J.~Neukirch, A.~Schmidt and K.~Wingberg, \emph{Cohomology of Number
Fields}, 2nd ed., Grundlehren der mathematischen Wissenschaften
\textbf{323}, Springer, Berlin, 2008.

\bibitem{OVV}
D.~Orlov, A.~Vishik and V.~Voevodsky,
\doi{10.4007/annals.2007.165.1}{An exact sequence for $K^M_*/2$ with applications to quadratic forms},
\emph{Ann. of Math.} (2) \textbf{165} (2007), no.~1, 1--13.

\bibitem{PW}
Q.~Peng and P.~Wu,
\doi{10.5281/zenodo.25704830}{The strong Kato--Kuzumaki property
\(C_1^2\) for function fields of \(p\)-adic curves},
preprint (2026).

\bibitem{PWcurve}
Q.~Peng and P.~Wu,
\doi{10.5281/zenodo.25704887}{Kato--Kuzumaki properties for curves over higher
local fields and totally imaginary number fields}, preprint (2026).

\bibitem{Eq}
Q.~Peng and P.~Wu,
\doi{10.5281/zenodo.25710291}{Euler
characteristics and Milnor norms in equal positive characteristic},
preprint (2026).

\bibitem{PWfinite}
Q.~Peng and P.~Wu,
\doi{10.5281/zenodo.25718842}{Milnor norms over finite fields of constants.
Ordered flags, the threefold obstruction and cyclic descent}, preprint (2026).

\bibitem{PWsurf}
Q.~Peng and P.~Wu,
\doi{10.5281/zenodo.25719103}{Coherent Euler characteristics and third Milnor
norms over $p$-adic surfaces}, preprint (2026).

\bibitem{PWlocal}
Q.~Peng and P.~Wu,
\doi{10.5281/zenodo.25724587}{Milnor point norms over number fields of constants.
Local-global comparison and Euler multipliers}, preprint (2026).

\bibitem{Poonen}
B.~Poonen, \doi{10.4007/annals.2004.160.1099}{Bertini theorems over finite fields},
\emph{Ann. of Math.} (2) \textbf{160} (2004), no.~3, 1099--1127.

\bibitem{RZ}
M.~Rapoport and T.~Zink,
\doi{10.1007/BF01394268}{Über die lokale Zetafunktion von Shi\-mu\-ra\-va\-rie\-tä\-ten.
Mono\-dro\-mie\-fil\-tra\-tion und ver\-schwin\-den\-de Zyklen in ungleicher Charakteristik},
\emph{Invent. Math.} \textbf{68} (1982), no.~1, 21--101.

\bibitem{Rost}
M.~Rost,
\doi{10.4171/DM/16}{Chow groups with coefficients},
\emph{Doc. Math.} \textbf{1} (1996), no.~16, 319--393.

\bibitem{SS}
S.~Saito and K.~Sato,
\doi{10.2140/tunis.2020.2.309}{On \(p\)-adic vanishing cycles of log smooth families},
\emph{Tunis. J. Math.} \textbf{2} (2020), no.~2, 309--335.

\bibitem{Serre}
J.-P. Serre, \emph{Galois Cohomology}, translated by P.~Ion,
Springer Monographs in Mathematics, Springer, Berlin, 1997.

\bibitem{Shiho}
A.~Shiho, On logarithmic Hodge--Witt cohomology of regular schemes,
\emph{J. Math. Sci. Univ. Tokyo} \textbf{14} (2007), no.~4, 567--635.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/07MU}{Tag 07MU}
and \href{https://stacks.math.columbia.edu/tag/07MY}{Tag 07MY}.

\bibitem{Tower}
P.~Wu and Q.~Peng,
\doi{10.5281/zenodo.25706238}{The strong Kato--Kuzumaki property
\(C_1^{d+1}\) for curves over complete mixed-characteristic
\(d\)-local towers with imperfect residue fields}, preprint (2026).

\bibitem{Tsuji}
T.~Tsuji,
\doi{10.1007/s002220050330}{\(p\)-adic étale cohomology and crystalline cohomology
in the semi-stable reduction case},
\emph{Invent. Math.} \textbf{137} (1999), no.~2, 233--411.

\bibitem{Tsu}
N.~Tsuzuki, Cohomological descent of rigid cohomology for proper coverings,
\emph{Invent. Math.} \textbf{151} (2003), no.~1, 101--133.

\bibitem{Tsu2}
N.~Tsuzuki, Cohomological descent in rigid cohomology,
in \emph{Geometric Aspects of Dwork Theory}, vol.~II,
Walter de Gruyter, Berlin, 2004, 931--981.

\bibitem{Voe}
V.~Voevodsky,
\doi{10.4007/annals.2011.174.1.11}{On motivic cohomology with
\(\Z/\ell\)-coefficients},
\emph{Ann. of Math.} (2) \textbf{174} (2011), no.~1, 401--438.

\bibitem{Weibel}
C.~A. Weibel, \emph{The $K$-book. An Introduction to Algebraic
$K$-theory}, Graduate Studies in Math. \textbf{145},
Amer. Math. Soc., Providence, RI, 2013.

\bibitem{Wit}
O.~Wittenberg,
\doi{10.1215/00127094-3129488}{Sur une conjecture de Kato et Kuzumaki concernant les hypersurfaces de Fano},
\emph{Duke Math. J.} \textbf{164} (2015), no.~11, 2185--2211.

\bibitem{WPReal}
P.~Wu and Q.~Peng,
\href{https://github.com/zxcipo753/kato-kuzumaki-real-place-criterion-number-field-curves}{Real places and Milnor norms for curves over number fields},
preprint (2026).
\end{thebibliography}
\end{document}